\documentclass[12pt]{amsart}
\usepackage[a4paper,hmargin=28mm,vmargin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{mainthm}{Theorem}
\hypersetup{pdftitle={The sharp boundary exponent for Holder extension of biholomorphisms in two complex variables},pdfauthor={Armen Edigarian}}
\title[H\"older extension of biholomorphisms]{The sharp boundary exponent for H\"older extension of biholomorphisms in two complex variables}
\author{Armen Edigarian}
\address{Institute of Mathematics, Jagiellonian University,\newline
Prof.~St.~\L{}ojasiewicza~6, 30-348 Krak\'ow, Poland}
\email{\href{mailto:armen.edigarian@uj.edu.pl}{armen.edigarian@uj.edu.pl}}

\urladdr{\href{https://orcid.org/0000-0003-1789-1287}{0000-0003-1789-1287}}
\date{Research draft, December 30, 2026}
\subjclass[2020]{Primary 32H40. Secondary 32T25, 32F45}
\keywords{Biholomorphism, H\"older extension, pseudoconvex domain, analytic disc}
\begin{document}
\begin{abstract}
Let $D$ and $G$ be bounded pseudoconvex domains in $\C^2$ with
$C^{1,\alpha}$ boundaries. If $\alpha>(\sqrt5-1)/2$, every
biholomorphism of $D$ onto $G$ extends to a homeomorphism of the
closures which is H\"older continuous in both directions. The
boundary distances are comparable under the mapping. At equality
we construct two conjugate domains and a biholomorphism for which
the cluster sets of the mapping and its inverse at the same
boundary point are closed annuli.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}
For which $\alpha\in(0,1]$ does every biholomorphism between bounded
pseudoconvex domains in $\C^2$ with $C^{1,\alpha}$ boundaries
extend continuously to the boundary? We shall see that, whenever
the answer is affirmative, the extension and its inverse are
H\"older continuous. Put
\[
 q^\ast=\frac{\sqrt5-1}{2},\qquad q^\ast(1+q^\ast)=1,
 \qquad \delta_\Omega(x)=\dist(x,\partial\Omega).
\]

\begin{mainthm}\label{main}
Let $D,G\Subset\C^2$ be pseudoconvex domains with $C^{1,\alpha}$
boundaries, where $q^\ast<\alpha\le1$. Every biholomorphism
$F:D\to G$ extends to a homeomorphism of $\overline D$ onto
$\overline G$ which is H\"older continuous in both directions.
Moreover, for some $C\ge1$,
\begin{equation}\label{comparison}
   C^{-1}\delta_D(x)\le\delta_G(F(x))\le C\delta_D(x)
                          \qquad(x\in D).
\end{equation}
\end{mainthm}

For $a\in\partial D$ denote by $C(F,a)$ the set of all limits of
$F(x_j)$ for sequences $x_j\in D$ tending to $a$.

\begin{mainthm}\label{nonextension}
There exist bounded pseudoconvex domains $D,G\subset\C^2$ with
$C^{1,q^\ast}$ boundaries, conjugate to each other, and a
biholomorphism $F:D\to G$ such that
\[
 C(F,(0,1))=C(F^{-1},(0,1))
       =\{(0,w): e^{-\pi/4}\le |w|\le e^{\pi/4}\}.
\]
\end{mainthm}

Thus the same pair of domains gives failure of continuous
extension for every $0<\alpha\le q^\ast$. The number $q^\ast$ concerns
the regularity of the boundaries. The H\"older exponent of the
extension in Theorem~\ref{main} may depend on the mapping and
the domains.

Fefferman \cite{Fefferman} proved smooth extension for smoothly
bounded strictly pseudoconvex domains. For the relation with the
Bergman projection see Bell and Ligocka \cite{BellLigocka} and
Bell and Catlin \cite{BellCatlin}. For the smooth boundary problem
see also \cite{Ed,Li,Sarkar}. The H\"older extension theorem for
proper holomorphic mappings between smoothly bounded pseudoconvex
domains in $\C^2$ is stated in \cite[Theorem~1.1]{Proper}.
Fridman \cite{Fridman} gave an example of nonextension for
domains with piecewise smooth boundaries.

\subsection*{Outline of the proofs}
We begin with Theorem~\ref{nonextension}. As in the
Diederich--Forn\ae ss worm \cite{DF}, the normal rotates along
an annulus in the boundary. In our example the normal rotates in
opposite directions on the two domains. A logarithmic change of the
second coordinate interchanges two terms in the defining inequality.
This symmetry gives the same regularity on both sides. A cutoff
of order $p$ gives the exponent $p-1$ on differentiation and the
exponent $1/p$ on solving the boundary equation. We take
$p-1=1/p=q^\ast$.

The proof of Theorem~\ref{main} starts in Section~\ref{reduction}.
The difficulty arises when the boundary contains analytic discs.
The distance to the boundary gives little information about the
motion of the image along such a disc. We explain how we use this
motion in a proof by contradiction.

Write $h=F^{-1}$ and suppose that the H\"older assertion fails.
After interchanging $D$ and $G$ if necessary, we find a nonconstant
holomorphic disc in $\partial G$ and a regular point $p$ of the
disc such that, for the inward unit normal $n_p$,
\[
       \limsup_{t\downarrow0}
       \frac{\log\delta_D(h(p+tn_p))}{\log t}\le1 .
\]
On the same disc a weighted conormal applied to $F'\circ h$ has
zero trace. To obtain these two properties simultaneously, we
measure the variation of the complex conormal along holomorphic
maps of a strip into either boundary. Maximizing over the two
boundaries gives a single strip on which to compare the distances.
A second comparison controls the weight in
Proposition~\ref{tr:rates}.

The opposite inequality comes from a local argument. On transverse
complex lines a determinant has zero boundary values and a scalar
has nonnegative real boundary values. We reflect both functions.
To obtain the required order of vanishing we first integrate in
the complex tangential variable. This permits an integration by
parts which would be lost on taking absolute values on the
individual lines. On a suitable line the inverse differential
identity then gives, along a sequence $t\downarrow0$,
\[
              v_t^{1/(1+\alpha)}\le C_\epsilon t^{\alpha-\epsilon}
\]
for every small $\epsilon>0$, where $v_t$ denotes the distance of
the inverse image to $\partial D$. Passage between this line and
the normal preserves the logarithmic exponents. Thus
$\alpha(1+\alpha)\le1$, a contradiction.

The same threshold occurs earlier. In Section~\ref{movlayers} we
estimate the antiholomorphic derivative of an extension of the
conormal ratio, multiplied by the maximal velocity of a holomorphic
disc. Comparing an integral over a whole layer with one near a
given disc yields the positive power in \eqref{movN} precisely
when $\alpha>1/(1+\alpha)$.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents

\clearpage
\part{The example at the critical exponent}
\section{A biholomorphism with an annular cluster set}\label{logexample}

For Theorem~\ref{nonextension} we use the principal logarithm
on $\mathcal P=\C\setminus(-\infty,0]$. Put
\[
 F(z,w)=\bigl(z,w\exp(\tfrac i2\operatorname{Log}z)\bigr)=(z,v),
 \qquad (z,w)\in\mathcal P\times\C^* .
\]
Writing $r=|z|$, $\theta=\arg z$ and $s=\log|w|^2$, we have
\[
 v=w e^{-\theta/2}e^{(i/2)\log r},\qquad S:=\log|v|^2=s-\theta .
\]
The argument of $v$ winds indefinitely as $r\downarrow0$ on a
ray with $w$ fixed. To give both boundaries the same regularity
we choose a defining inequality symmetric in $s,S$.

Write $q=q^\ast$ and $p=1+q$, so $1/p=q$. Set
$L=\pi/2$ and $\eta(u)=4(|u|-L)_+^p$, where $t_+=\max(t,0)$.
Let
\[
 \begin{aligned}
 \rho(z,w)&=\eta(s)+\eta(S)+2r^2-2r(\cos s+\cos S),\\
 D&=\{(z,w)\in\mathcal P\times\C^*:\rho(z,w)<0\},\qquad G=F(D).
 \end{aligned}
\]
On $D$ we have
\[
 0<r<\cos s+\cos S\le2\cos(\theta/2),\qquad
 \eta(s)+\eta(S)<2r(2-r)\le2 .
\]
Thus $|s|,|S|<L+2^{-1/p}<\pi$, both $w$ and $v$ stay
in a compact subset of $\C^*$, and no point of the cut with
$z\ne0$ belongs to $\overline D$. Contracting $(s,S)$ linearly
to $(0,0)$ at fixed $r,\arg w$ does not increase $\rho$ and joins
each point to the connected set $\{(r,w):0<r<2,\ |w|=1\}$.
For complex conjugation $\mathcal C$ the involution
$\mathcal C\circ F$ interchanges $s,S$ and preserves $\rho$.
Thus $D$ and $G=\mathcal C(D)$ are bounded domains and
$F:D\to G$ is biholomorphic with inverse
$\mathcal C\circ F\circ\mathcal C$.

Since $\eta(s)+\eta(S)<4r$, and $(re^{is},w)\in D$ for
$|s|\le L$ and small $r>0$, we have
\begin{equation}\label{cxannuli}
 \overline D\cap\{z=0\}=\overline G\cap\{z=0\}
 =E:=\{(0,w):w\in\C^*,\ |\log|w|^2|\le L\}.
\end{equation}
For $(0,v_0)\in E$ write $v_0=e^{S_0/2+i\varphi}$. Take
$r_j=e^{2\varphi-4\pi j}$ and $z_j=r_j e^{-iS_0}$.
Then $(z_j,1)\in D$ for large $j$, since both cutoffs vanish
and $r_j<1+\cos S_0$. As $F(z_j,1)=(z_j,v_0)$,
\eqref{cxannuli} and conjugation give both cluster sets.

\subsection*{Pseudoconvexity}
We show that $-\log(-\rho)$ is a plurisubharmonic exhaustion
of $D$. It tends to infinity at the boundary since
$0<-\rho\le4r$ near $E$. As $\log r$ is pluriharmonic,
it suffices to prove plurisubharmonicity of $-\log(-u)$ for
\[
 u=\rho/(2r)=r-\cos s-\cos S+\frac{\eta(s)+\eta(S)}{2r}.
\]
Work first off the levels $|s|=L$, $|S|=L$. If both cutoffs
vanish, $u$ is plurisubharmonic since $\log r,s,S$ are
pluriharmonic and the cosines are nonnegative. At most one
cutoff can be positive since $\cos s+\cos S>0$. By the
involution it remains to consider $|S|=L+t$, $t>0$. Put
\[
 d=-u,\quad \kappa=\frac{\eta(S)}{2r},\quad
 \lambda=\frac{\eta'(S)}{2r},\quad \mu=\frac{\eta''(S)}{2r},
 \quad M=r+\kappa,\quad R=r-\kappa ,
\]
and $c=\cos s$, $k=\sin S+\lambda$, $\ell=\sin s+k$.
Since $t<1$, $r<2$ and $pq=1$, we have
\[
 c=M+d+\sin t,\qquad |k|\ge|\lambda|,\qquad
 \mu=2t^{q-1}/r\ge1 .
\]
For a complex vector $V$ put $A=(\partial\log r)(V)$,
$B=(\partial s)(V)$. Then $(\partial S)(V)=B+iA$ and
\[
 \begin{aligned}
 d\,\mathcal L_{-\log(-u)}(V)
   ={}& M|A|^2+c|B|^2-2\lambda\re(A\overline B)\\
     &+(\cos S+\mu)|B+iA|^2+
                       d^{-1}|(R+ik)A+\ell B|^2 .
 \end{aligned}
\]
Omit the nonnegative term with $\cos S+\mu$. The remaining
Hermitian form has positive diagonal entries and its determinant
multiplied by $d$ is
\[
 Mcd+M\ell^2+2R\ell\lambda+c(R^2+k^2)-d\lambda^2
       \ge M(|\ell|-|\lambda|)^2 ,
\]
since $|R|\le M$ and $ck^2\ge(M+d)\lambda^2$.
Finally $\eta'$ is locally absolutely continuous and $s,S$
are smooth submersions. Thus $-\log(-\rho)$ belongs to
$C^1\cap W^{2,1}_{\rm loc}(D)$ and the calculation gives its
distributional Levi form almost everywhere. Local convolution
proves plurisubharmonicity. Hence both domains are pseudoconvex.

\section{Boundary regularity at the annulus}\label{exregularity}

Off $E$ the boundary of $D$ is $C^{1,q}$ by the implicit
function theorem. Indeed if both cutoffs vanish then $\rho_r=2r$
on $\rho=0$ at fixed $s,\theta$. If $|S|=L+t$ with $t>0$,
then $|\rho_\theta|=4p t^q+2r\cos t>0$. The involution covers
the case $|s|>L$.

Near $E$ use smooth real coordinates
$x+iy=e^{-is}z$, $s=\log|w|^2$ and a local argument of $w$.
For $r=(x^2+y^2)^{1/2}>0$ put
\[
 t=\arcsin\frac{(-x)_+}{r},\qquad
 \Phi=x+r\cos s-r^2-\tfrac12\eta(s)-2t^p .
\]
Then $D$ is given by $\Phi>0$. Indeed, for
$\gamma=\arg(x+iy)\in(-\pi,\pi]$ we have $t=(|\gamma|-L)_+$.
If $\Phi\ge0$, then $\cos s+\cos\gamma\ge r>0$, whence
$|s|+|\gamma|<\pi$ since $|s|<\pi$. Thus $\theta=s+\gamma$
is the principal argument, $S=-\gamma$ and $\rho=-2\Phi$.
Conversely in $D$ we already know $|S|<\pi$, so the same
identities hold.

Fix $s_0\in[-L,L]$. Near $(0,0,s_0)$ the boundary is a
continuous graph $x=\phi(y,s)$ with $D$ on the side $x>\phi$.
Indeed for $y\ne0$,
\[
 \Phi_x=1+\frac{x}{r}\cos s-2x+
                       2p\,t^q\,\frac{|y|}{r^2}>0.
\]
For $x<0$ the first two terms have positive sum, and for
$x\ge0$ use $\cos s\ge-1/2$ and take $x$ small. When $y=0$
the negative half-axis is exterior since $t=L$ there.
On the positive half-axis $\Phi=x(1+\cos s)-x^2-\eta(s)/2$.
Its small nonnegative root is zero precisely for $|s|\le L$,
in agreement with \eqref{cxannuli}. Choose small end values
$x=\pm\eps$ with opposite strict signs of $\Phi$ at $(0,s_0)$.
The signs persist for nearby $(y,s)$, giving a unique crossing
on each line. Bracketing the crossing by two nonzero values of
$x$ with opposite strict signs proves continuity even at a zero root.

For $r>0$ on the graph write $\nabla\phi=(\phi_y,\phi_s)$.
If $x\ge0$, set $C_0=\cos s-2r$. Then
\begin{equation}\label{cxright}
 \nabla\phi=\frac{1}{1+C_0 x/r}
       \left(-C_0\,\frac{y}{r},\,r\sin s+\tfrac12\eta'(s)\right),
 \qquad |\cos s|\le C r^q .
\end{equation}
Indeed, for $|s|\le L$ the boundary equation gives
$0\le\cos s\le r$, and otherwise $(|s|-L)^p\le r$.

For $x<0$ we have $|s|<L$ and
\begin{equation}\label{cxcap}
 x=-r\sin t,\quad |y|=r\cos t,\quad
       \cos s=r+\sin t+\frac{2t^p}{r},\quad t\le C r^q .
\end{equation}
Regard $t$ as a function of $r,s$ and put
\[
 D_0=r\cos t+2p t^q,\qquad
 a=\frac{r^2-2t^p}{D_0},\qquad B=\frac{r^2}{D_0}.
\]
Thus $rt_r=-a$, $rt_s=-B\sin s$,
$|a|\le C(r+t)$ and $B\le Cr$. Since
$\partial_r|y|=\cos t+a\sin t$ is bounded away from zero,
changing variables to $y,s$ gives
\begin{equation}\label{cxleft}
 \nabla\phi=\frac{1}{\cos t+a\sin t}
     \left(\operatorname{sgn}(y)(a\cos t-\sin t),\,B\sin s\right).
\end{equation}
The formulas agree at $x=0$, $r>0$, where $t=0$ and $r=\cos s$.
In both regions
\begin{equation}\label{cxref}
             \nabla\phi=(0,\tfrac12\eta'(s))+O(r^q).
\end{equation}
This extends the gradient continuously by zero to $r=0$.
Integrating on segments crossing $y=0$ at most once and
approximating segments contained in that line by parallel ones
shows that this extension is the gradient of $\phi$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{nonextension}]
Let $h$ be the distance between two base points $(y_j,s_j)$,
$\Delta$ a difference of values, and $R=\max(r_1,r_2)$.
Since $\phi$ is locally Lipschitz, $|\Delta r|\le Ch$. For
$R\le C_1h$ with $C_1$ fixed and large, \eqref{cxref} and
$\eta'\in C^{0,q}$ give $|\Delta\nabla\phi|\le Ch^q$.
Otherwise $r\asymp R$ over the whole joining segment.
For two points with $x\ge0$, the changes of $x/r$ and $y/r$
are $O(h/R)$. In \eqref{cxright} they are multiplied by
$C_0=O(R^q)$ and hence cost $O(hR^{q-1})=O(h^q)$.
The remaining differences are $O(h^q)$ as well.

Suppose both points satisfy \eqref{cxcap}, allowing $t=0$.
Then $|y|\asymp R$ with the same sign of $y$ at both points.
Order them so that $t_1\le t_2$. Subtract the equations for
$\cos s$ using $r_2$ in both denominators and estimating the
change of denominator at $t_1$. Since $\cos t$ is separated
from zero and $t_2^p-t_1^p\ge p t_1^q(t_2-t_1)$, we obtain
\[
 (1+t_1^q/R)(t_2-t_1)\le C h(1+t_1^p/R^2).
\]
Consequently, using $p=1+q$ and $t_1\le CR^q$,
\[
 t_2-t_1\le Ch(1+t_1/R)\le Ch^q,\qquad
 t_2^q-t_1^q\le C\big(h^q+(h/R)t_1^q\big).
\]
For the second inequality raise $t_2\le(1+Ch/R)t_1+Ch$ to
the power $q$ and use concavity. Both denominators $D_0$ are
at least $c(R+t_1^q)$, so
\[
 |\Delta B|\le Ch+
 C\frac{R^2}{(R+t_1^q)^2}
       \big(R|\Delta t|+|\Delta(t^q)|\big)\le Ch^q .
\]
Here $R t_1^q/(R+t_1^q)^2\le1/4$. The quotient $t^p/D_0$
is Lipschitz in $r,t$. Its $r$ derivative is bounded by
$Ct^{1-q}$, and its $t$ derivative by a constant since
$D_0\ge 2p t^q$, $|\partial_t D_0|\le Ct^{q-1}$ and $p=1+q$.
Thus $|\Delta a|\le Ch^q$,
and \eqref{cxleft} gives $|\Delta\nabla\phi|\le Ch^q$.

For opposite signs of $x$ insert a point with $\phi=0$ on
the base segment and apply the two estimates. This proves
$C^{1,q^\ast}$ regularity on the entire annulus, including both
endpoint circles. Conjugation gives the same conclusion for $G$.
\end{proof}

The regularity of the example is exact. Indeed on the section
$s=0$ the graph lies on the side $x<0$ for small $y\ne0$.
By \eqref{cxcap}, $t\sim(r/2)^q$ and $r\sim |y|$. Hence
\[
           \phi(y,0)=-2^{-q}|y|^{1+q}(1+o(1)).
\]
Since $\phi_y(0,0)=0$, the boundary is of no higher class
$C^{1,\alpha}$ at $(0,1)$.

\clearpage
\part{The weighted differential}

\section{Reduction to the growth of two functions}\label{reduction}

For the rest of the paper fix a biholomorphism $F:D\to G$
as in Theorem~\ref{main} and put $h=F^{-1}$. We may suppose
$q^\ast<\alpha<1$, since for Lipschitz normals we can choose any
exponent in this interval. Write
\[
       \beta=\frac1{1+\alpha},\qquad \sigma=1-\beta .
\]
With this notation the hypothesis $\alpha>q^\ast$ is equivalent
to $\alpha>\beta$. All constants may depend on the mapping,
the domains and the exponent. We write $A\lesssim B$ for
$A\le CB$ and $A\asymp B$ when both inequalities hold.

Consider the variation of the complex conormal along the image
of an inward normal segment. We measure this variation by a real
function $B$ on $D$ for $F$, and by $b$ on $G$ for $h$. We shall
define them by summing increments on successive dyadic intervals
in Section~\ref{weights} and make them smooth in the interior in
Section~\ref{rowpatch}. To explain the choice of these functions
we first give the estimates needed in the proof.

\begin{proposition}\label{weighted}
For $y=F(x)$ put $s=\delta_D(x)$, $d=\delta_G(y)$ and
\[
         U_D(x)=\frac{s e^{-B(x)}}{d},\qquad
         U_G(y)=\frac{d e^{-b(y)}}{s}.
\]
There are positive constants $c,C,\eta,M,\epsilon_0$ such
that near the boundaries
\begin{gather}
 c s^M\le d\le C s^\eta,\qquad
 U_D(x)\le C,\quad U_G(y)\le C,\label{init:depth}\\
 s\|F'(x)\|\le C d^{\epsilon_0}/U_G(y),\qquad
 d\|h'(y)\|\le C s^{\epsilon_0}/U_D(x).\label{tr:wg}
\end{gather}
\end{proposition}

The proof will be completed in Section~\ref{disc_lifts}. The
two powers in \eqref{init:depth} are independent of the weights.
Indeed, by Harrington's theorem~\cite[Theorem~1.1]{Harrington}
there is a positive function $A\asymp\delta_G^\theta$ on $G$,
$\theta>0$, with $-A$ plurisubharmonic. The superharmonic
function $A\circ F$ dominates a positive power of $\delta_D$.
To see this, in a Lipschitz graph follow the inward vertical
line from a fixed height down to $x$ at heights in geometric
progression with ratio close to one. Centre a ball at each step
with radius a small fixed fraction of the height. Any point
of the next ball is the centre of an interior ball of three
times the preceding radius containing the preceding ball.
The mean inequality propagates a lower bound with a fixed factor
at each of $O(1+|\log s|)$ steps. The initial bound is uniform
by compactness. This proves $d\ge c s^M$ for some $M>0$.
Interchanging the domains gives $d\le C s^\eta$ and, in
particular, $s\le C d^{\eta_0}$ with $\eta_0=1/M$.

\begin{lemma}\label{criterion}
If the H\"older assertion of Theorem~\ref{main} fails, then,
after interchanging the domains if necessary,
\begin{equation}\label{largerate}
          \limsup_{x\to\partial D}\frac{B(x)}{|\log\delta_D(x)|}>0 .
\end{equation}
Once the H\"older assertion holds, \eqref{comparison} follows.
\end{lemma}

\begin{proof}
Suppose neither weight has a positive upper limit in
\eqref{largerate} on its domain. For each $\tau>0$ we have
$e^{B(x)}\le C_\tau s^{-\tau}$ and $e^{b(y)}\le C_\tau d^{-\tau}$.
Since $U_D(x)U_G(y)=e^{-B(x)-b(y)}$, Proposition~\ref{weighted}
gives
\[
 s\|F'(x)\|\le C e^{B(x)+b(y)}d^{\epsilon_0}
       \le C_\tau s^{\eta(\epsilon_0-\tau)-\tau}
             \qquad(0<\tau<\epsilon_0).
\]
Choose $\tau$ sufficiently small and use the same argument
for $h$. Thus for some $0<\lambda<1$ we have
$\|F'(x)\|\le C s^{\lambda-1}$ and
$\|h'(y)\|\le C d^{\lambda-1}$.
In a Lipschitz graph chart move two points at distance $r$
vertically inward by $Ar$, join their translates by a segment,
and integrate on the three segments. For $A$ sufficiently large
the middle segment is at distance at least $cr$ from the boundary.
On each vertical segment the distance is at least a constant
times the length already travelled from its original endpoint.
The variation is bounded by
$C(r^\lambda+\int_0^{Ar}t^{\lambda-1}\,dt)$. A finite cover
and interior estimates give the global H\"older bounds.
The two extensions are inverse by continuity.

Finally suppose both maps are H\"older continuous of some
order $\lambda>0$. On a complex neighbourhood of each
dyadic segment of length $u$ in Section~\ref{weights}, the
oscillation of the corresponding mapping is $O(u^\lambda)$.
The conormal and its local argument therefore have oscillation
$O(u^{\alpha\lambda})$. The same bound holds for differences of
the harmonic conjugate on the smaller segment by the interior
gradient estimate. Thus each increment defining the weights is
$O(u^{\alpha\lambda})$. The two series converge uniformly and
both weights are bounded. The two upper bounds in
\eqref{init:depth} for $U_D,U_G$ now give \eqref{comparison}.
\end{proof}

\subsection*{Defining functions and conormals}
For $\Omega=D,G$ take a positive inner defining function
$d_\Omega$ of class $C^{1,\alpha}$ with $|\nabla d_\Omega|=1$
on $\partial\Omega$. One may prescribe zero values and the
inward unit normals as first derivatives in Whitney's extension
theorem. The compatibility estimates follow from Taylor's
formula in a graph. Comparing at a nearest boundary point gives
\[
 d_\Omega=\delta_\Omega+O(\delta_\Omega^{1+\alpha}),\qquad
 L_\Omega=\frac{2\partial d_\Omega}{|\nabla d_\Omega|},\qquad
 2\partial d_\Omega=L_\Omega+O(d_\Omega^\alpha).
\]
The row $L_\Omega$ is used only near the boundary. The functions
$d_\Omega$ are extended positively to the interior. Until
Section~\ref{te:section} put
\[
 \begin{gathered}
 d=d_G,\qquad v=d_D\circ h,\qquad Y=F'\circ h,\\
 L=L_G,\qquad N=L_D\circ h,\qquad E=N^*,\qquad \Pi=I-EN .
 \end{gathered}
\]
In this notation the first inequality of \eqref{tr:wg} is
equivalent, up to constants, to
\begin{equation}\label{goal}
             \sup_{d=t} t e^{-b}\|Y\|\le C t^\epsilon
\end{equation}
for some $\epsilon>0$. We first deduce \eqref{goal} from
four properties of the weight and the conormals. The proof
in Section~\ref{flow} uses a holomorphic differential equation,
an idea due to Li \cite{Li}. We then verify the four properties
in Sections~\ref{weights}--\ref{disc_lifts}.

\section{The conormal on a parameter disc}\label{phase}

We first recover the phase of a transverse component of the
conormal from its values on the parameter circle. Varying the
transverse direction will then give a holomorphic approximation
of the conormal ratio. Smaller discs always have fixed interior
margins unless otherwise indicated.

\begin{lemma}\label{phaseapprox}
Let $g$ be holomorphic on $\D$ with values in a neighbourhood
of $\partial G$ where $|d(g)|\le Ct$, $0\le t\ll1$.
Suppose in unitary coordinates $|L_2(g)|\ge c>0$.
Put $\ell=L_1(g)/L_2(g)$ and choose a continuous argument
$\theta=\arg L_2(g)$. On each smaller concentric disc there
are holomorphic functions $p,Q$ with
\[
 |p-\ell|+|\theta+\arg Q|\le C' t^\sigma,\qquad
 |p|+|Q|+|1/Q|+|Q'|\le C'.
\]
Here the argument of $Q$ is chosen continuously. In particular
one can take $|Q'|\le C'((\operatorname{diam} g(\D))^\alpha+t^\sigma)$.
\end{lemma}

\begin{proof}
On a closed parameter disc, rescaled to $\overline\D$, suppose
$g$ and a holomorphic column $P$ have bounded H\"older norms and
$|L(g)P|\ge c_0>0$. Put $\vartheta=\arg(L(g)P)$ and let
$\mathcal P\vartheta$ be the Poisson extension of its boundary
values. We claim
\begin{equation}\label{meanphase}
          \|\vartheta-\mathcal P\vartheta\|_\infty\le Ct^\sigma .
\end{equation}
The constant can be taken uniform under the bounds just stated.
Indeed, a continuous choice of argument has bounded H\"older
seminorm, by first considering pairs sufficiently close that
the image of their joining segment lies in a fixed sector and
then subdividing longer segments.

For $0\le r\le1$ let $H_r$ be holomorphic on $\D$ with
$\im H_r(\zeta)=-\vartheta(r\zeta)$ for $|\zeta|=1$ and
$\re H_r(0)=0$. If $\vartheta$ has exponent $0<\mu<1$, then
$[H_r]_{C^\mu}\le C_\mu[\vartheta]_{C^\mu}$ uniformly. In fact,
differentiating the Schwarz integral after subtracting the value
at the nearest point of the circle gives
\[
 |H_r'(\lambda)|\le C[\vartheta]_{C^\mu}
        \int_0^\pi \frac{u^\mu\,du}{(1-|\lambda|+u)^2}
       \le C_\mu[\vartheta]_{C^\mu}(1-|\lambda|)^{\mu-1}.
\]
For two points of distance $h$ move radially inwards to depth
at least $h$ before joining them by a segment, or integrate to
the centre if $h\ge1/2$. This gives the asserted bound. Compactness
and uniqueness give continuity in $r$ in the uniform topology.

For $t>0$ and each choice $a=\pm(\pi/2-C_1t^\sigma)$ consider
the discs
\[
          g(r\zeta)+t^\beta e^{H_r(\zeta)+ia} P(r\zeta).
\]
On the circle the increment of $d$ is
\[
       t^\beta e^{\re H_r}|\nabla d(g)|\,|L(g)P|\cos a+O(t),
\]
with $g,P$ evaluated at $r\zeta$. Since
$\beta(1+\alpha)=\beta+\sigma=1$, all the circles lie in $G$
for $C_1$ large and $t$ small. The disc at $r=0$ is constant.
A continuous plurisubharmonic exhaustion of $G$ is bounded on
the compact union of these circles. By the maximum principle the
same bound holds on the discs as long as they remain in $G$.
Continuity in $r$ now gives inclusion up to $r=1$.
At every point of the last disc Taylor's formula for the two
signs gives
\[
 \cos(\vartheta+\im H_1\pm(\pi/2-C_1t^\sigma))\ge-Ct^\sigma,
 \qquad |\sin(\vartheta+\im H_1)|\le Ct^\sigma .
\]
The continuous phase $\vartheta+\im H_1$ vanishes on the circle.
This proves \eqref{meanphase}. If $t=0$, let the positive upper
bound on the depth tend to zero.

Take an intermediate disc, again rescaled to $\D$. The derivative
of $g$ is uniformly bounded there. For $P=(0,1)^{\mathrm t}$
we obtain $Q=e^{H_1}$. On smaller discs the derivative estimate
for $Q$ follows from the interior gradient bound for $\im H_1$,
since the oscillation of $\theta$ is $O((\operatorname{diam}g(\D))^\alpha)$
when the diameter is small and uniformly bounded otherwise.

Next take $P=(a\psi,1)^{\mathrm t}$ with $\psi=1$ or $\zeta$,
$a=a_0e^{iv}$ and $a_0\|\ell\|_\infty<1/2$ for a fixed $a_0>0$.
The change of argument is $\im\log(1+a\psi\ell)$. Its first
Fourier coefficient in $v$ is $a_0\psi\ell/(2i)$. Subtracting
the two estimates \eqref{meanphase} and taking this coefficient
shows that $\ell,\zeta\ell$ differ by $O(t^\sigma)$ from their
respective Poisson extensions $u,v_1$. Write
$u=h_1+\overline{k_1}$ with $h_1,k_1$ holomorphic and $k_1(0)=0$.
These functions extend continuously to the circle by the Schwarz
estimate above. Since $\zeta\overline{k_1}=\overline{k_1/\zeta}$
on the circle, we have
\[
   \zeta u-v_1=(|\zeta|^2-1)\overline{k_1(\zeta)/\zeta}.
\]
Thus $k_1=O(t^\sigma)$ on each smaller disc and we can take
$p=h_1$.
\end{proof}

\begin{corollary}\label{primitive}
Let $k:\D\to\partial G$ be holomorphic, $|k'|\le B$, $B\ge2$.
There is a unique real $A_k$, $A_k(0)=0$, for which
\[
                     R_k=e^{-A_k}L(k)
                     \quad\text{is holomorphic}.
\]
Both $A_k$ and $R_k$ belong to $C^\alpha(\overline{\D})$
with norms bounded for fixed $B$, and depend continuously
on $k$ in the uniform topology. With $C$ independent of $B$,
\begin{equation}\label{primbounds}
 \|A_k\|_\infty\le C(1+\log B),\qquad
 \av_{\partial\D}|A_k|\le C(1+\log B)^{1-\alpha/2}.
\end{equation}
\end{corollary}

\begin{proof}
Locally choose a nonvanishing second component as above.
Lemma~\ref{phaseapprox} with $t=0$ shows that
$A=\log|L_2(k)Q|$ has the required property, since
$e^{-A}L(k)=Q^{-1}(\ell,1)$. Two such real functions differ
by a constant on connected overlaps, by the holomorphicity
of their exponentiated difference. They therefore give a
global primitive on the simply connected disc, uniquely
determined after normalization at zero.

For $s=1-|\lambda|$ take the disc of centre $\lambda$ and
radius $cs$, where $c$ is small and absolute. On the double
disc one component in suitable coordinates is bounded away
from zero by the Cauchy estimate for $k$. The local formula
and the interior estimate for the conjugate of the harmonic
angle show that
\[
 \operatorname{osc}_{D(\lambda,cs)} A_k
       \le C\big(\operatorname{diam} k(D(\lambda,2cs))\big)^\alpha
       \le C\min(1,(Bs)^\alpha).
\]
The same argument works with every smaller radius. This gives
the $C^\alpha$ bound for fixed $B$ up to the circle by summing
over dyadic distances along radii and joining nearby points
at depth at least their separation. Indeed each dyadic interval
requires only a bounded number of discs, and for points
already deeper than their separation one uses discs of radius
comparable to that separation. Summing from zero to the circle
gives the first bound of \eqref{primbounds}.

For the second, cover the part of a radius at angle $\theta$
where $s\le 1-|\lambda|\le2s$, $s=2^{-j}$, $j\ge1$, by the
same bounded number of discs. Let $D_s(\theta)$ be the largest
diameter of the images of their doubles. By the submean
inequality for $|k'|^2$, $D_s(\theta)^2$ is bounded by $C$
times its area integral on the union of the corresponding
triple discs. Each point in this union counts for angular
length $O(s)$ and has depth comparable to $s$. Hence
\begin{equation}\label{radialsum}
 \sum_s\int_0^{2\pi}D_s(\theta)^2\,d\theta
 \le C\int_\D(1-|\lambda|)|k'|^2\,dA\le C.
\end{equation}
The last inequality follows by integrating the power series
and using boundedness of $k$. In particular \eqref{radialsum}
holds for any uniformly bounded holomorphic map of $\D$.
For $s\ge B^{-1}$ apply
H\"older's inequality to the sum and integral of
$D_s(\theta)^\alpha$ over $O(1+\log B)$ scales. For smaller
$s$ use $D_s(\theta)\le CBs$. This proves \eqref{primbounds}.
The assertion for $R_k$ now follows from its formula.
Uniform compactness and uniqueness of the normalized primitive
give continuous dependence.
\end{proof}

\begin{lemma}\label{transverse}
Fix $B\ge2$ and consider trial discs $f$ holomorphic on $\D$
and $C^1$ up to the circle with
\[
 f(0)=z_0,\qquad |f'|\le B,\qquad c_Bt\le d(f)\le C_Bt .
\]
For all sufficiently small $t>0$ one can choose a holomorphic
column $P$ and a real function $A_f$ on the disc satisfying
\[
 P(0)=L(z_0)^*,\qquad A_f(0)=0,\qquad
       L(f)P=e^{A_f}(1+O_B(t^\sigma)).
\]
Both choices are uniformly bounded in
$C^\alpha(\overline{\D})$ for fixed $B$ and depend continuously
on the trial in the uniform topology for fixed $t$. Whenever
$t\to0$ and $f\to k$ uniformly, $A_f\to A_k$ uniformly.
\end{lemma}

\begin{proof}
First solve $R_k P_k=1$ for each boundary disc of
Corollary~\ref{primitive}, with $P_k(0)=L(k(0))^*$ and a
uniform $C^\alpha$ bound for fixed $B$. Here are details of
the elementary division. Write $R_k=(r_1,r_2)$.
Since $|R_k|$ has a uniform positive lower bound and $R_k$
has a uniform H\"older bound, a finite smooth partition of
unity on $\overline{\D}$ subordinate to small discs gives
a column $U$ by combining local inverses $(1/r_1,0)^{\mathrm t}$
or $(0,1/r_2)^{\mathrm t}$, using a component bounded away
from zero on each support. Then $R_kU=1$, the $C^\alpha$
norm of $U$ is bounded, and $\partial_{\bar\lambda}U$
is bounded since only the partition is differentiated.
Put $T=(-r_2,r_1)^{\mathrm t}$. We have
$\partial_{\bar\lambda}U=a T$ with $a$ uniformly bounded.
The Cauchy transform $v$ of $a$ on $\D$ has a uniform
$C^\alpha$ bound on the closed disc, since its oscillation
at distance $h<1/2$ is $O(h(1+|\log h|))$ by splitting
the integral at distance $2h$ from the pole. Thus $U-vT$
is a holomorphic inverse. Add a bounded constant multiple
of $T$ to prescribe its value at zero.

The family of these boundary discs is compact in the
uniform topology. All trials approach this family uniformly
in distance as $t\to0$, by compactness. Cover the trials for
each $t$ by finitely many uniform balls centred at boundary
discs, of radii tending to zero. Combine the columns $P_k$
at these centres by a continuous partition of unity in the
uniform norm. Adjust the centre by a constant column, tending
uniformly to zero, to get $P_0(0)=L(z_0)^*$. This gives
$\|P_0\|_{C^\alpha}\le C_B$ and, for every sequence
$f\to k$ as in the lemma,
\[
                     L(f)P_0\longrightarrow e^{A_k}
                     \quad\text{uniformly}.
\]
Indeed all contributing boundary discs approach $k$, and
their normalized primitives approach $A_k$ uniformly.
In particular $|L(f)P_0|$ is bounded below for fixed $B$,
and $\vartheta=\arg(L(f)P_0)$, with $\vartheta(0)=0$,
has uniformly bounded $C^\alpha$ norm and tends uniformly
to zero.

Apply \eqref{meanphase} on the full disc to $f,P_0$. With
$\im H=-\mathcal P\vartheta$ and $\re H(0)=0$, put
\[
         P=e^{H-H(0)}P_0,\qquad A_f=\log|L(f)P|.
\]
The remaining angle is
$\vartheta-\mathcal P\vartheta+\mathcal P\vartheta(0)=O_B(t^\sigma)$
since $\vartheta(0)=0$. The Schwarz integral estimate in the proof
of Lemma~\ref{phaseapprox} gives the uniform $C^\alpha$ bound
for $H$. Thus it depends continuously on the trial in the uniform
norm by compactness and uniqueness. In particular $H\to0$
uniformly as $t\to0$, proving the last assertion.
\end{proof}

\section{Transverse errors along discs of prescribed depth}\label{movlayers}

In fixed unitary coordinates the domain is $u>r(z,s)$,
$w=u+is$ and the conormal ratio is $\ell=-2r_z/(1+i r_s)$.
Use the extension of Appendix~\ref{lhsection},
\[
 c_z(x)=r(z,-x)-ix,\qquad
 w=\mathcal E c_z(x+iy),\qquad
 \widehat\ell=\mathcal E[\ell(z,-\cdot)],\qquad
 E_1=\partial_{\bar w}\widehat\ell.
\]
We need estimates for $E_1$ on intervals whose centres move
along a holomorphic disc $f=(Z,H)$. Two estimates enter.
Pulling the graph back by $f$ controls the layers close to
the depth of the disc. To reach the boundary we combine this
with an integral over the whole graph chart.

\subsection*{Pulling back a graph}

Let $f$ be defined on the unit disc in a smaller graph chart.
Here we require only
\[
           |\re H-r(Z,\im H)|\le C D,\qquad \rho=D^\beta ,
\]
where $D>0$ is small. Derivatives and norms refer to the
parameter $\lambda$ on a fixed smaller concentric disc $K$,
also when we first restrict and rescale the initial disc.
On fixed small discs covering $K$, Lemma~\ref{phaseapprox}
gives a holomorphic $Q$ with
\[
 |Q|+|1/Q|+|Q'|\le C,\qquad
 |\arg Q+\arg(1+i r_s(Z,\im H))|\le C D^\sigma .
\]
Indeed, at the vertical projection the second component of
the inward conormal is a positive multiple of $1+i r_s$,
and its change to $f$ is $O(D^\alpha)$.

Use the holomorphic map
\[
       (\lambda,W)\longmapsto
           (Z(\lambda),H(\lambda)+Q(\lambda)W).
\]
The graph in these coordinates is $\re W=q(\lambda,S)$,
$S=\im W$. At $W=0$ the derivative of $u-r$ with respect to
$\re W$ is $\re((1+i r_s)Q)\ge c>0$ and its $S$ derivative
is $O(\rho^\alpha)$. Thus on $|S|\le A\rho$ Taylor's formula
and implicit differentiation give
$|q|\le C_A D$, $|q_S|\le C_A\rho^\alpha$. Its first derivatives
are bounded and $q_S$ is uniformly $C^\alpha$ in $S$.
The Levi inequality of Lemma~\ref{lhflux} applies even when
$Z'$ vanishes. Pull back the smooth plurisubharmonic approximants
in its proof before taking the level graphs. The transverse
derivative stays separated from zero after normalization,
so the $C^1$ convergence of their graphs is preserved.

The conormal ratio $\ell_q=-2q_\lambda/(1+i q_S)$ satisfies
on the boundary
\begin{equation}\label{movframe}
             Z'\ell=Q\ell_q-H'-Q'W .
\end{equation}
For fixed $\lambda$, $W$ is affine in $w$, so the last two
terms have zero antiholomorphic derivative after extension.
The change between the boundary parameters $x$ and $S$ is
uniformly bi-Lipschitz. For $|x+\im H|\le A\rho$ and
$s<y<2s$, $s\le\rho$, all arguments used by the extension
have $|S|\le C_A\rho$. By \eqref{lhpoint},
\[
 |Z'E_1|^2\le
 Cs^{-3}\int_{|S'-S|\le Cs}
     |\ell_q(\lambda,S')-\ell_q(\lambda,S)|^2\,dS'.
\]
Here $E_1$ is evaluated at $(Z,\mathcal E c_Z(x+iy))$.
Integration and \eqref{lhdiff} give
\begin{equation}\label{mov:pull}
 \int_K\int_{\substack{|x+\im H|\le A\rho\\s<y<2s}}
       |Z'E_1|^2\,dx\,dy\,dA_\lambda
       \le C_A \rho D\,s^\alpha .
\end{equation}
These arguments also apply in any fixed smaller biholomorphic
chart. The proof of Lemma~\ref{phaseapprox} uses only the local
defining function there and the plurisubharmonic exhaustion
composed with the chart. The translating discs stay in its
larger chart. The approximating levels in Lemma~\ref{lhflux}
can be pulled back in the same way.

We also need the following maximal estimate on each disc of
the covering. For $0<h\le C\rho$,
\begin{equation}\label{movvalue}
 \left\|\sup_{|S|,|S'|\le h}|\ell_q(\lambda,S)-\ell_q(\lambda,S')|
       \right\|_2
       \le C(\rho D h^\alpha)^{1/2},\qquad
 \left\|\sup_{|S|\le C\rho}|\ell_q(\lambda,S)|\right\|_2\le C'D .
\end{equation}
Indeed, partition $[-h,h]$ dyadically, and bound the maximum
of child-to-parent average differences by the square root
of their sum of squares. On a level of interval length $l$
the squared norm of this maximum is bounded by
$Cl^{-2}\int_{|u|\le l} \rho D |u|^{1+\alpha}\,du
\le C'\rho D l^\alpha$ by \eqref{lhdiff}.
Sum the norms and use continuity. At $h=C\rho$ include the
initial mean, bounded in $L^2$ by \eqref{lhmass}, and use
$\rho^{1+\alpha}=D$.

\subsection*{The estimate on all layers}

Let $V$ be the supremum of disc velocities as in
Appendix~\ref{lhvelocity} and set $J=|E_1|V$.
We have $V\le C$ and $J\le C y^{\alpha-1}$.
The next estimate uses
\[
 \mu=\alpha-\frac1{1+\beta}=\frac{\alpha-\beta}{1+\beta}>0,
\]
where the positivity is precisely the condition $\alpha>q^\ast$.

\begin{proposition}\label{movL}
Assume that $f=(Z,H)$ takes values in $G$ at depth at most
$Ct$ and put $x_f=-\im H$. For $t\le X\le X_0$, $0<s\le X$,
let
\[
 N^2=\frac{1}{Xs}\int_K |Z'|^2
  \int_{|x-x_f|\le C_0 X,\ s<y<2s}
           J(Z(\lambda),x,y)^2\,dx\,dy\,dA_\lambda .
\]
For every $\epsilon>0$ one has
\begin{equation}\label{movN}
 N^2\le C_\epsilon\min\{s^{\alpha-\epsilon}/X,\ X^\beta s^{\alpha-1}\}
     \le C'_\epsilon s^{\mu-\epsilon}.
\end{equation}
In particular the sum of $N$ over dyadic $s\le X$ is
$O(X^\kappa)$ for every $\kappa<\mu/2$.
\end{proposition}

\begin{proof}
For the first bound discard $|Z'|\le s^2$, at cost
$O(s^{2+2\alpha})$ in $N^2$. The remaining multiplicity over
each point $a$ of the $z$ plane is at most $C(1+|\log s|)$.
Indeed if $Z-a$ has a zero in $K$ at which $|Z'|>s^2$, divide
by the finite Blaschke product of its zeros in $K$, counted
with multiplicity. The quotient is uniformly bounded.
Every other factor at the chosen zero has modulus bounded
by a fixed number less than one. Differentiating there gives
the stated multiplicity bound. Extend the inner integral to
the entire layer of the chart. The area formula and
Proposition~\ref{lhglobal} give the first bound, using a
smaller $\epsilon$ there.

For the other bound apply \eqref{mov:pull} with $D=X$.
Since $\rho=X^\beta\ge X$ and $V$ is bounded, division by $Xs$
gives $C X^\beta s^{\alpha-1}$. The final estimate follows
by using the first bound for $X\ge s^{1/(1+\beta)}$ and the
second for smaller $X$.
\end{proof}

\subsection*{Differentiating a normalized depth}

\begin{lemma}\label{depthid}
Suppose $f_i=(Z_i,H_i)$,
$i=0,1$, are discs at depths comparable to $t$ in a smaller chart and
$f_1=f_0+16tP$, where $P$ is holomorphic and bounded. Assume
\[
        L(f_0)P=e^A+O(t^\theta)
\]
for a bounded real $A$ and some $\theta>0$.
On a smaller parameter disc there exist a common $Q$ as above,
a real constant $c$ bounded above and away from zero and
real $C^1$ functions $p_i$ such that, for some $\gamma>0$,
\begin{align}
  p_i&=-c e^{-A}d(f_i)/t+O(t^\gamma),&
   p_1-p_0&=-16c+O(t^\gamma),\label{realp}\\
 \|\nabla p_i\|_2&\le C,&
 \left\|\frac{\widehat\ell(f_i) Z_i'+H_i'}t
                 +2Q\partial_\lambda p_i\right\|_2&\le Ct^\gamma .
                                                        \label{pairp}
\end{align}
If the oscillation of $f_0$ on the larger disc is at most
$\omega$, then on smaller discs
\begin{equation}\label{fieldder}
 |(\widehat\ell(f_i),1)P'|\le C(\omega^\alpha+t^\gamma).
\end{equation}
All estimates refer to the rescaled parameters.
\end{lemma}

\begin{proof}
Take $Q$ for $f_0$ by Lemma~\ref{phaseapprox}.
As $f_1-f_0=O(t)$ the same phase estimate applies to $f_1$.
Let $a$ be a holomorphic approximation to $L_1(f_0)/L_2(f_0)$
with error $O(t^\sigma)$. Then
\[
      (a P_1+P_2)/Q=e^A/(Q L_2(f_0))+O(t^\gamma),
                 \quad \gamma=\min(\theta,\sigma).
\]
Here $P_1,P_2$ are the components of $P$. The imaginary part
of the holomorphic left hand side is $O(t^\gamma)$, so on
smaller discs its derivative is $O(t^\gamma)$ and its value
differs from some real constant $c\asymp1$ by $O(t^\gamma)$.
We may take $|Q'|\le C(\omega^\alpha+t^\sigma)$ by the
argument estimate. Also $|a'|$ satisfies the same bound by
Cauchy's estimate after subtraction of a constant.
Differentiation gives \eqref{fieldder}.

For each $i$ use the pulled back graph $q_i$ above with
$\rho=t^\beta$ and set $p_i=q_i(\lambda,0)/t$.
Taylor's formula at $f_i$ gives
\[
      0=d(f_i)+t p_i\re(L_2(f_i)Q)+O(t^{1+\alpha}).
\]
This proves \eqref{realp}, including the second assertion
by Taylor's formula for the translation. By \eqref{movvalue},
$\|\ell_{q_i}(\cdot,0)\|_2\le Ct$, and on $|S|\le Ct$ its
oscillation in $L^2$ is $O(t^{1+(\beta+\alpha-1)/2})$.
Apply the extension to \eqref{movframe} at $w=H_i$.
The extended value of $W=(w-H_i)/Q$ there is exactly zero.
The integral has uniformly bounded total variation.
Since $\ell_{q_i}(\lambda,0)=-2t\partial_\lambda p_i/
(1+i(q_i)_S(\lambda,0))$ and $(q_i)_S=O(t^\sigma)$,
this proves \eqref{pairp}, decreasing $\gamma$.
\end{proof}

\section{Reflection in fixed directions}\label{reflect}

We compare a weighted differential on two nearby discs. The
boundary information used here concerns individual transverse
lines. On a line the determinant of two rows will have zero trace
and the coefficient of one row along the other will have real
trace. We shall extend the determinant by zero and reflect the
coefficient by conjugation.

In each of finitely many unitary graph charts covering the
boundary of $G$ put
\[
  \widehat L=\widehat L_2(\widehat\ell,1),\qquad
  \widehat L_2=\mathcal E[L_2(z,c_z(\cdot))].
\]
The extensions are evaluated at $w=\mathcal E c_z(x+iy)$.
Thus $\widehat L$ is $C^\alpha$ in all variables,
$|\widehat L-L|\le C y^\alpha$ and
$|\nabla_w\widehat L_2|\le C y^{\alpha-1}$. These follow
from the bi-Lipschitz change of coordinates and the kernel,
by subtracting constants for the derivatives.

\subsection*{Assumptions on the lines}
We make the following hypotheses on slightly larger
rectangles than those used for the estimates.

\begin{enumerate}
\item[(i)] $b$ is real and $C^1$ in the interior, and
\[
       U=de^{-b}/v\le C,\qquad |\nabla b|\le C/d,\qquad
                       |b|\le C(1+|\log d|).
\]
\item[(ii)] On almost every fixed line $z=\mathrm{const}$ there
are a nonvanishing holomorphic function $g$ of the physical
variable $w$ and a $C^1$ row $R$ above the boundary such that,
with uniform constants and $0<\eta<1$,
\begin{align*}
 |g|&\asymp e^{-b},\qquad R=g e^b N+O(y^\eta),\\
 |\nabla_w R|&\le C/y,\qquad
                   |\partial_{\bar w}R|\le C y^{-1+\eta}.
\end{align*}
\item[(iii)] With $T=e^{-b}\widehat L Y$, on almost every such
line, along heights $y_j\downarrow0$ that may depend on the
line, one has on compact bottom intervals $I$
\[
        \int_I\dist\big(T,[0,C]N\big)(x+i y_j)\,dx\to0 .
\]
\end{enumerate}
We verify (i)--(iii) in Sections~\ref{te:section}--\ref{lowertrace}.
The scalar $m=TE$ depends on the chart. We require no compatibility
of its traces in different charts.

\begin{proposition}\label{movingtrace}
Under (i)--(iii), for discs $f_i$ of depths comparable to $t$
in a smaller chart with $|f_1-f_0|\le Ct$, there is
$\gamma>0$ such that
\begin{align}
 \|Z_0' T(f_i)\|_2&\le C,\qquad
 \|Z_0' (T\Pi)(f_i)\|_2\le C t^\gamma,\label{movlinea}\\
 \|Z_0'(m(f_1)-m(f_0))\|_2&\le Ct^\gamma .\label{movlineb}
\end{align}
The norms are on any fixed smaller parameter disc.
\end{proposition}

\begin{proof}
Every disc velocity $a$ at depth $y$ satisfies
$|La|\le C y^\sigma$. Indeed on the half disc the positive
function $d$ composed with the disc has bounded $C^{1,\alpha}$
norm. Taylor's estimate in the direction of steepest decrease
at radius $y^\beta$ gives the assertion.
Using linear discs of radius $c v$ at $h$ and composing with
$F$ gives
\[
             v\|Y\|\le CV,\quad v\|LY\|\le C y^\sigma,
             \qquad |T|\le C y^{-\beta}.
\]
Put $K=g(\widehat\ell,1)Y$, $W=\det\binom{K}{R}$,
$m_0=\widehat L_2 KR^*/|R|^2$. Thus
\[
 |K|\asymp |T|,\quad |m_0-m|\le Cy^\eta|K|,\quad
              |T\Pi|\le C(|W|+y^\eta|K|).
\]
On each line pass to the conformal coordinate $\zeta=x+iy$
constructed at the start of the proof of
Lemma~\ref{angularcriterion}, independently of the angular
limits. On fixed smaller arcs the charts are uniformly
bi-Lipschitz and $C^1$ up to the boundary.
In this coordinate, with $J=|E_1|V$ and $\eta$ decreased to at most $\alpha$, we have
\begin{align}
 |\bar\partial K|&\le C G_0,\qquad
             G_0=J/y+y^{-1+\eta},\notag\\
 |\bar\partial W|&\le C G_1,\qquad
             G_1=G_0+y^{-1+\eta}|K|,\label{eqW}\\
 |\bar\partial m_0|&\le C G_2,\qquad
             G_2=G_1+|W|/y .\label{eqm}
\end{align}
Indeed only $\widehat\ell$ contributes to $\bar\partial K$,
and $|g|\|Y\|\le CV/y$. The conformal change multiplies the
antiholomorphic derivative by a bounded factor. In the last
inequality the derivative of $\widehat L_2$ contributes at most
$C y^{-1+\alpha}|K|$. For the term with $\bar\partial R^*$
use $|K-(KR^*/|R|^2)R|\le C|W|$.

\subsection*{Integrals over rectangles}
For a disc $f=(Z,H)$ as above let $x_f$ be the real
coordinate of the boundary point $c_Z(-\im H)$ in the
conformal chart. Put
$Q_X=\{|x-x_f|<X,\ 0<y<X\}$, $t\le X\le X_0$.
Fixed enlargements are allowed. Use the notation
\[
 \mathcal N(B)=\big\||Z'|B\big\|_{L^2(K_{\rm par})}
\]
for a fixed smaller parameter disc $K_{\rm par}$. If $Z$ is
constant the estimates with this weight are void. Otherwise
exceptional lines have null preimage by the area formula.
For a sufficiently small $a>0$, Proposition~\ref{movL} gives
\begin{equation}\label{boxmass}
       \mathcal N\left(\int_{Q_X} y^{-a} G_0\,dA\right)
                    \le C X^{1+a}.
\end{equation}
Indeed conformal boxes and layers are contained in fixed
enlargements of the original ones by the uniform bi-Lipschitz
bounds. On a layer of height $s$ the contribution of $J/y$
is at most $C Xs^{-a}N(s,X)$ by Cauchy--Schwarz, allowing
these enlargements. Summing by \eqref{movN} suffices when
$4a+\epsilon<\mu$. Take $2a<\eta$.
On a fixed larger rectangle the same norm is bounded,
by \eqref{movN} with fixed width.
The integral on almost every individual line is finite
even with $y^{-a}$ by Proposition~\ref{lhglobal} and Fubini,
after decreasing $a$.

We show that \eqref{boxmass} continues to hold for $G_1,G_2$
on successively smaller rectangles. All upper bounds below
can be used with measurable majorants obtained by starting
with $G_0$ and taking the indicated integrals. The conformal
coordinates are measurable in $z$ by the construction in
Lemma~\ref{angularcriterion}.

The curves of height $y_j$ in (iii) become curves $\Gamma_j$
in the conformal chart. On smaller intervals these are graphs
whose heights tend to zero in $C^1$, with the new real coordinate
uniformly bi-Lipschitz in the old one, by the boundary regularity
of the two coordinate changes.
Apply Cauchy--Green above $\Gamma_j$ with a cutoff and
subtract the formula at the reflected pole below the axis.
Since $|K|\asymp|T|$ and $|N|=1$, the integral of
$(|K|-C')_+$ on $\Gamma_j$ tends to zero by (iii) for a
sufficiently large $C'$. For any fixed interior point $\xi$
the absolute boundary kernel on these curves tends uniformly
to a constant multiple of the Poisson kernel on the interval.
Its limiting integral is bounded by an absolute constant
independent of $\xi$. Passing to the limit gives
\begin{equation}\label{potK}
      |K(\xi)|\le C+C\int\frac{G_0(\zeta)}{|\zeta-\xi|}\,dA_\zeta .
\end{equation}
The cutoff error on a smaller rectangle is bounded by the
crude integrable growth $O(y^{-\beta})$.
For any $0<p<1$,
\[
 \int_{Q_X}\frac{(\im\xi)^{-1+p}}{|\xi-\zeta|}\,dA_\xi
       \le C_p X^p .
\]
This follows by scaling and summing over annuli about $\zeta$,
since the integral of the weight over any radius $r$ ball
is $O(r^{1+p})$. Apply this with $p=\eta-a$ for $\zeta\in Q_{4X}$.
For the farther annuli of radii $S\ge 2X$ the bound is
$C X^{1+\eta-a}/S$. The mass of $G_0$ on $Q_{C S}$ in the
norm $\mathcal N$ is $O(S^{1+2a})$. Summation proves
\eqref{boxmass} for $G_1$, and the fixed-rectangle argument
also gives integrability on almost every line.

By (iii) and $R=g e^b N+O(y^\eta)$ the bottom integrals
of $|W|+|\im m_0|$ tend to zero along the same sequence.
The zero extension of $W$ therefore satisfies \eqref{eqW}
distributionally with zero right side below. For an upper
pole $\xi$ subtract its value at $\bar\xi$. Thus
\begin{equation}\label{potW}
 |W(\xi)|\le C\im\xi+
 C\int G_1(\zeta)\,
   \left|\frac1{\zeta-\xi}-\frac1{\zeta-\bar\xi}\right|dA_\zeta .
\end{equation}
On the upper half-plane the integral of this difference
kernel in $\xi$ against $(\im\xi)^{-1-a}$ is bounded by
$C_a(\im\zeta)^{-a}$. Translate and dilate to $\zeta=i$.
The pole is integrable, the numerator contains $\im\xi$
near the real axis, and the radial integral at infinity is
bounded by $C\int_2^\infty r^{-1-a}dr$.
For $\zeta$ at distance $S\ge4X$ from the centre of $Q_X$
the integral on $Q_X$ is at most $C X^{2-a}/S^2$.
For the near part use \eqref{boxmass} for $G_1$. The
far sum is bounded by $C\sum_{S\ge 2X}X^{2-a}S^{-1+2a}
\le C'X^{1+a}$. This proves \eqref{boxmass} for $G_2$,
again with integrability on almost every line. Conjugate
reflection of $m_0$ is now legitimate by integration by
parts above $\Gamma_j$ and below its conjugate. As the
slopes and heights tend uniformly to zero the two boundary
terms cancel in the limit since $\int|\im m_0|\to0$ and
$\int |m_0|$ stays bounded.

\subsection*{Evaluation at a moving point}
Let $t\le H_*\le X_0$ and let $\xi,\xi'$ be variable upper
poles above $Z$, with imaginary parts comparable to $H_*$
and real parts within $C H_*$ of $x_f$. Write $l=H_*$.
We claim that
\begin{equation}\label{poles}
 \mathcal N(|K(\xi)|)\le C,\quad
 \mathcal N(|W(\xi)|)+
 \mathcal N(|m_0(\xi)-m_0(\xi')|)\le C l^\gamma .
\end{equation}
For the latter difference use the reflected Cauchy formula
with \eqref{eqm}. On dyadic annuli $S\ge C_1 l$ use $C/S$
for a single kernel and $Cl/S^2$ for a difference. The masses
are $O(S^{1+2a})$ by \eqref{boxmass}. In the box of size
$C_1l$, the part below half the smaller pole height costs
$O(l^{2a})$ even for a single kernel. The same applies to
the lower half by reflection for upper poles. Cutoff terms
in differences cost $O(l)$.

Here are details at the singularities. Write
$\mathcal B_l$ for boxes $|x-x_f|<C_2l$, $c_2 l<y<C_2l$,
with any fixed constants. In the following norms take
$L^2$ in $x,y$ without division by area, followed by
$\mathcal N$ in the parameter. By \eqref{movN} at $s\asymp l$
the norm of $G_0$ in $\mathcal B_l$ is $O(l^{a})$ after
decreasing $a$. Equations \eqref{potK} and \eqref{potW}
give in this same norm
\[
           \|K\|_{\mathcal B_l}\le C l,\qquad
           \|W\|_{\mathcal B_l}\le C l^{1+a}.
\]
Indeed the far part has the preceding point bounds with an
extra factor $Cl$ for the square root of the area. For the
near part truncate the Cauchy kernel at distance $l^M$,
with $M$ fixed large. Its $L^2$ norm between $l^M$ and $Cl$
is $O(\sqrt{1+|\log l|})$. Minkowski's inequality on each
line multiplies this by the mass of $G_0$ or $G_1$ in the
larger box, whose $\mathcal N$ norm is $O(l^{1+2a})$.
The discarded part costs $O(l^{M-3})$ pointwise since
$G_j=O(l^{-3})$ near the pole by the crude estimates.
These bounds also allow measurable majorants by taking the
minimum with the crude bound at each step.
It follows from \eqref{eqW} and \eqref{eqm} that both
$G_1$ and $G_2$ have norm $O(l^a)$ on $\mathcal B_l$.
Applying Cauchy--Schwarz to the same truncated kernel at
the variable pole now costs $O(l^a\sqrt{1+|\log l|})$.
This proves \eqref{poles}. The comparison with $T,m$ gives
the same bounds for $T,T\Pi$ and the difference of $m$.

\subsection*{Changing the first coordinate}
Apply these bounds first to $f_0$ and $f_1$ individually.
Since $Z_1'-Z_0'=O(t)$ and $T=O(t^{-\beta})$, either
derivative may be used in \eqref{movlinea}. To compare the
scalars choose a small fixed $p>0$ and move both evaluations
in the positive real $w$ direction by $l_*=t^p$. Along each
line use the successive increments from $0$ to $t$, from
$t$ to $2t$, and so on up to $l_*$. Each pair meets the
conditions of \eqref{poles} at the corresponding height since
the line is uniformly transverse and the coordinate change
is bi-Lipschitz. The sum costs $O(l_*^\gamma)$ with the
respective weights $|Z_i'|$. Changing the weight to $|Z_0'|$
in the total difference costs $O(t^{1-\beta})$.

At depth comparable to $l_*$ both displaced points are
$O(t)$ apart. There the oscillation of $m$ between them
is bounded by $C t^\alpha l_*^{-M_0}$ for some fixed $M_0$.
Indeed the two powers of the distance in Section~\ref{reduction}
give polynomial growth of $Y$ by Cauchy's inequality for $F$.
Apply it again to $Y,h$ near the two points and use (i) and
the $C^\alpha$ bounds of $\widehat L,L_D$.
Choosing $pM_0<\alpha$ proves \eqref{movlineb}.
\end{proof}

\section{The weighted differential}\label{flow}

Suppose the weighted differential in \eqref{goal} decays more
slowly than every positive power along a sequence. We shall use
the difference of its values at two nearby depths to construct
holomorphic discs in $G$ with arbitrarily large derivative at
the centre. The main difficulty is to keep the discs at the
prescribed depth. For this we use the reflection estimates and
a correction in the transverse direction.

In this section $B$ denotes a bound on the derivative of a disc.
For $B\ge2$ fixed, a point $z_0$ with $d(z_0)=t$, and a
fixed sufficiently large $K_0$, take the closed trial set
of holomorphic discs of class $C^1$ up to the boundary with
\[
 f(0)=z_0,\qquad \|f'\|_\infty\le B,\qquad
                  B^{-K_0}t\le d(f)\le B^{K_0}t.
\]
Use Lemma~\ref{transverse} for $P,A=A_f$ and put
$f_0=f,\ f_1=f+16tP$. Both depths are comparable to $t$
for fixed $B$ by Taylor's formula. We use the following
additional hypothesis. Subscripts on $N,E,Y,b$ denote
evaluation at $f_i$.

\begin{enumerate}
\item[(iv)] For these choices there are a continuous real
function $\chi$ on the closed disc, $\chi(0)=0$, and two
columns $D_i$ holomorphic in the disc and continuous on the
closure, such that
\begin{align}
  &\|\chi\|_\infty\le C_B,\qquad
     \limsup_{t\downarrow0}\sup_{\rm trials}
        \av_{\partial\D}|\chi|=o(\log B)
                        \quad(B\to\infty),\label{chimean}\\
  & N_i D_i=e^{\chi-b_i}(1+O_B(t^\theta)),\qquad
                  |D_i|\le C e^{\chi-b_i} .\label{lift}
\end{align}
Here $\theta>0$ is independent of $B$ and $C$ in the last
bound is independent of $B$. The functions can be chosen
continuously in the trial, with relatively compact range
in the uniform norm for fixed $B,t,z_0$.
\end{enumerate}
The same scalar $\chi$ must occur for both columns. This is
the point of Lemma~\ref{commonlifts} below.

\begin{proposition}\label{gain}
Suppose (i)--(iv) hold, with (iv) for all sufficiently large
fixed $B$ and $K_0$ as above. Then \eqref{goal} holds.
\end{proposition}

\begin{proof}
Put $M(t)=\max_{d=t}t e^{-b}\|Y\|$. It is bounded by (i)
and the bound $v\|Y\|\le C$, and continuous for small $t>0$
by the implicit function theorem. If the assertion fails there are
$t=t_j\downarrow0$, $m_*=M(t)=t^{o(1)}$ and $\epsilon_j\to0$
such that on every fixed range $c_1t\le s\le c_2t$,
\begin{equation}\label{record}
                   M(s)\le (1+o(1))m_* .
\end{equation}
Indeed, for positive upper limit take a sequence approaching it.
Otherwise extend $M$ by zero and maximize
$M(s)/\max(s,a_j)^{\epsilon_j}$ on a fixed closed interval
starting at zero, with $\epsilon_j>0$ tending to zero and
$a_j$ small enough to make the maximum exceed $j$.
At a maximizer $t$ one has $M(t)\ge j t^{\epsilon_j}$ and
$M(s)/M(t)\le\max(1,s/t)^{\epsilon_j}$.

Choose $z_0$ attaining the maximum and put
$z_1=z_0+16t L(z_0)^*$. Set $X=e^{-b}YE$ in this section.
A complex tangential linear disc at $h$ of radius $c v^\beta$
is in $D$ by Taylor's estimate. Consequently
\[
           d e^{-b}\|Y\Pi\|\le C v^\sigma=O(d^{\eta_0\sigma}).
\]
Decomposing $Y=YEN+Y\Pi$ gives $t|X(z_0)|\ge(1-o(1))m_*$.
Since $d(z_1)=(17+o(1))t$, \eqref{record} gives
$t|X(z_1)|\le(1/17+o(1))m_*$. Choose a unit row $\xi$ with
$|\xi(X(z_0)-X(z_1))|\ge m_*/(2t)$.

For each trial write
\[
 V_i=\frac{t}{m_*}Y_iD_i,\qquad H=V_0-V_1,\qquad u=\xi H .
\]
These functions are holomorphic, and for fixed $B$
\begin{equation}\label{Vbounds}
 |V_i|\le C_B,\quad |L(f)V_i|\le C_B t^\sigma/m_*,
       \qquad |u(0)|\ge 1/3 .
\end{equation}
Indeed use \eqref{record}, \eqref{lift} and the normal velocity
bound, with the $O_B(t^\alpha)$ change of $L$. At zero use
$\chi(0)=0$ and the tangential estimate just proved.
For later use put $\ell_i=\widehat\ell(f_i)$ and
$B_i=(\ell_i,1)$ in a fixed chart. On any smaller rescaled
parameter disc with image there, Proposition~\ref{movingtrace}
implies
\begin{equation}\label{vpaired}
 \left\|Z_0'\frac{B_0 V_0-B_1 V_1}{t}\right\|_2
                     \le C_B t^\gamma .
\end{equation}
Indeed $e^{b_i-\chi}D_i=E_i(1+O_B(t^\theta))+\Pi_i O(1)$.
Apply \eqref{movlinea}--\eqref{movlineb}, divide the two
pairings by the respective $\widehat L_2(f_i)$, whose
difference is $O_B(t^\alpha)$, and use $1/m_*=t^{-o(1)}$.
The common factor $e^\chi$ is taken outside the difference.
We also have $|B_i V_i|/t\le C_B t^{-\beta}/m_*$ pointwise.

\subsection*{The equation}
Use an integer $k$ so large that $\alpha(k+1)>2$ and
$k\ge2$. The choice will be made more precise below. It may depend on
the exponent in (iv) and is independent of $B$. Take a nonvanishing
holomorphic function
$M_f$ continuous on the closed disc with $|M_f|\le1$,
boundary modulus at most $\exp(-(k+1)(|\chi|+|A|))$ and
\begin{equation}\label{outer}
        M_f(0)\ge\exp(-o(\log B))>0 .
\end{equation}
The latter notation holds for large $B$ followed by sufficiently
small $t$. Approximate $-(k+1)(|\chi|+|A|)$ on the circle by a
common Fej\'er mean to error at most $1/2$ and subtract
$1/2$. Exponentiate its harmonic extension plus $i$ times the
harmonic conjugate normalized at zero. This proves \eqref{outer}
by \eqref{chimean}, \eqref{primbounds} and Lemma~\ref{transverse} and gives continuous choices with relatively
compact range for fixed $t,B$.

For $0\le s\le1$ consider
\begin{equation}\label{ode}
 f'=a u^k H-t C_f P,\qquad
          a=s\sqrt B M_f,\qquad f(0)=z_0 .
\end{equation}
We specify below the holomorphic scalar $C_f$, which may
depend on $s$. We need
\begin{equation}\label{correct}
 |C_f(\lambda)|\le C_B(1-|\lambda|)^{\alpha-1},\qquad
                    \|C_f\|_\infty\le C_B t^{-\epsilon_0},
       \quad 0<\epsilon_0<\sigma/2 .
\end{equation}
For a limiting solution use subscript $\infty$ for compact
convergence in the open disc and write $f\to g$ uniformly
on the closed disc. Thus $g$ takes values in $\partial G$,
$g'=a_\infty u_\infty^k H_\infty$, and
\[
 R_g P_\infty=1,\quad R_g V_{i,\infty}=0,\quad
                       R_g=e^{-A_g}L(g).
\]
The required limiting value is
\begin{equation}\label{limitC}
       C_\infty=-16\frac{\xi V_{1,\infty}}{u_\infty}
                                      R_g P_\infty' .
\end{equation}

We construct $C_f$ with this limit and with $C_f=0$ at $s=0$.
Let $\mathcal L$ consist of all subsequential limits of
$(f,P,V_0,V_1,\xi,a)$ along $t_j$ which satisfy the limiting
equation for $g'$. Use the uniform
topology on $f$ and compact convergence on the holomorphic
factors. The set is compact by the uniform bounds, normality and
the closed limiting equation. At a point with $|u_\infty|=U_0>0$ and
$r=1-|\lambda|$ take a ball of radius $c_B r U_0$.
On a fixed enlargement $|u_\infty|\asymp U_0$ by Cauchy's
estimate. The oscillation of $g$ there is $O_B(r U_0^{k+1})$.
The local oscillation bound in Corollary~\ref{primitive}
and Cauchy's inequality give
\[
 |R_g'|\le C_B r^{\alpha-1} U_0^{\alpha(k+1)-1}.
\]
As $R_g P_\infty'=-R_g'P_\infty$, the right hand side of
\eqref{limitC} is bounded by $C_B r^{\alpha-1}
U_0^{\alpha(k+1)-2}$. Its singularities are removable since
$|u_\infty(0)|\ge1/3$. For constant $g$ the value is zero.
It depends continuously in compact convergence on the
limiting tuples by normality and uniqueness off the zeros.

For the resulting compact set $\mathcal L$ choose a finite
$\delta_j$-net $p_\nu$, $\delta_j\downarrow0$, with respect to a
metric for the stated topology. For an actual tuple $p$ normalize
the numbers
\[
  \big(2\dist(p,\mathcal L)+2\delta_j-\dist(p,p_\nu)\big)_+
\]
by their sum to get continuous weights $\chi_\nu(p)$. Put
\[
 C_f(\lambda)=\frac{s}{s+t}\sum_\nu\chi_\nu(p)
       C_{\infty,p_\nu}\big((1-t^{\epsilon_0})\lambda\big),
\]
where $C_{\infty,p_\nu}$ is given by \eqref{limitC} at $p_\nu$.
Use zero if the set is empty. This gives \eqref{correct} and
relatively compact ranges for fixed $j$. Along any sequence of
solutions, every limiting tuple belongs to $\mathcal L$ since
$t C_f P\to0$. On a convergent subsequence the contributing net
points approach the same tuple. If $s$ has a positive limit then
$s/(s+t)\to1$. If $s\to0$, then $a_\infty=0$ and $g$ is constant,
so the sum already tends to zero on compact sets. Thus the
correction has the required limit in either case.

\subsection*{The normalized depth}
For solutions in the closed trial set we prove
\begin{equation}\label{sol}
                     D_t=e^{-A}d(f)/t\longrightarrow 1
                      \quad\text{uniformly on }\overline\D.
\end{equation}
All exponents in the following local estimates can be taken
independent of $B$ and of $k$. Constants may depend on both.
In particular the exponent of \eqref{vpaired} is obtained
before the choice of $k$.

For a parameter disc of radius $r$ with its tenfold
enlargement inside $\D$, use its rescaled coordinate
$\lambda$ and tests of $C^1$ norm at most one supported
in the unit disc. We claim
\begin{equation}\label{testgrad}
       |\langle\partial_\lambda D_t,\varphi\rangle|
                       \le C_B(r^\alpha+t^\delta)
\end{equation}
for some $\delta>0$. We give the local calculation first.
At $|u|=U_0\ge t^\kappa$ use a ball of radius $c_B r U_0$,
with $c_B$ sufficiently small for $|u|\asymp U_0$ on a
fixed enlargement by Cauchy's estimate. Work in a single
graph chart there, reducing $c_B$ if necessary. In the new
unit parameter, with primes denoting its derivative,
the equation is
\[
 f'=b_* H-t C_*P,\qquad
 b_*=c_B r U_0 a u^k,\qquad C_*=c_B r U_0 C_f .
\]
Thus $|C_*|\le C_B r^\alpha U_0$ and the oscillation of $f$
on the enlarged ball is at most
\[
                 \omega=C_B(r U_0^{k+1}+t).
\]
Here and below constants absorb fixed changes in the radii.
The first component $H_z$ in these coordinates satisfies
$|H_z|\ge c'_B U_0$, since $|H|\ge|u|$ and the conormal
component is $O_B(t^\sigma/m_*)$ by \eqref{Vbounds}.
We take $\kappa<\sigma/4$. Put $h_*=(V_1)_z/H_z$.
On a smaller ball $|h_*|+|h_*'|\le C_B/U_0$.

Since $b_*H_z=Z_0'+t C_*P_1$, \eqref{vpaired} gives
\[
 \left\| b_*\frac{B_0V_0-B_1V_1}{t}\right\|_2
                    \le C_B t^{\gamma}/U_0
\]
after decreasing $\gamma$. The term containing $t C_*P_1$
uses the crude bound following \eqref{vpaired}.
For $D_i^*=(\ell_i Z_i'+H_i')/t$, where $H_i$ now denotes
the second coordinate of $f_i$, the algebraic identities are
\begin{align*}
 D_0^*&= b_*(B_0V_0-B_1V_1)/t
       - b_*(\ell_0-\ell_1)(V_1)_z/t-C_* B_0P,\\
 b_*(\ell_0-\ell_1)(V_1)_z/t
   &=h_*\{ D_0^*-D_1^*+16B_1P'
                       + C_*P_1(\ell_0-\ell_1)\}.
\end{align*}
Use $|\ell_0-\ell_1|\le C_Bt^\alpha$ and
Lemma~\ref{depthid}. We obtain
\begin{equation}\label{pde}
 2\partial p_0=C_* B_0P/Q+16h_* B_1P'/Q
        -2h_*\partial(p_0-p_1)+O_{L^2}(C_Bt^\gamma/U_0).
\end{equation}
In particular the derivative of the difference costs
$C_B t^\gamma/U_0$ against tests of unit $C^1$ norm, by
\eqref{realp} and integration by parts. The term involving
$P'$ is bounded by $C_B(\omega^\alpha+t^\gamma)/U_0$
by \eqref{fieldder}. Applying \eqref{realp} once more gives
on this rescaled ball
\[
 |\langle\partial D_t,\varphi\rangle|\le
 C_B\left(r^\alpha U_0+
          r^\alpha U_0^{\alpha(k+1)-1}+t^\gamma/U_0\right),
\]
where $\gamma$ may be decreased to at most $\alpha$.
Fix $0<\kappa<\min(\sigma,\gamma)/4$ and take $k$ so large
that $k\kappa>2$ and $\alpha(k+1)>2$. This order is possible
because the powers in \eqref{vpaired}, Lemma~\ref{depthid}
and the estimate for $t C_*P_1$ are independent of $k$ and $B$.

At points with $|u|<t^\kappa$ use balls of radius
$c_B r t^\kappa$. There $|u|\le C_B t^\kappa$ and
\eqref{ode} bounds the derivative of $d(f)/t$ in the new
unit parameter by
$C_B t^\kappa(r t^{k\kappa-1}+r^\alpha)$.
To include $e^{-A}$ freeze $d(f)/t$ at the centre.
The constant part times $e^{-A}$ is tested using its
oscillation. In fact on such a ball
\[
       \operatorname{osc} A\le C_B\big(
              (\operatorname{osc}_{\rm enlarged} f)^\alpha
                              +t^\gamma\big).
\]
To verify this, use the proof of Lemma~\ref{depthid} to write
$e^A=c\,\re(Q L_2(f))+O_B(t^\gamma)$. The oscillation
of $Q$ is at most $C_B((\operatorname{osc} f)^\alpha+
t^\sigma)$. On the small ball
$\operatorname{osc} f\le C_B t$ by the equation. Thus on
this ball the test bound is $C_B(r^\alpha t^\kappa+t^\gamma)$.
This avoids differentiating $A$.

To sum these bounds in the original unit parameter use balls
of radii comparable to $c_B\max(|u|,t^\kappa)$ there. The
radius function is Lipschitz with small Lipschitz constant
by Cauchy's inequality and the choice of $c_B$.
A disjoint selection of balls of one tenth these radii
covers the support after fixed enlargement, with bounded
overlap and comparable radii at intersections. Smooth
cutoffs on the enlarged balls divided by their sum give
a partition with uniformly bounded $C^1$ norms after rescaling
each ball. In summing a derivative estimate on a ball of
radius $l'$ in the unit parameter its multiplier is $l'$,
that is, the area factor times $1/l'$. The sum of the areas
is bounded. Since $\alpha(k+1)>2$, the estimates yield
\eqref{testgrad} with, for example,
$\delta<\gamma-2\kappa$. The same holds for the real
gradient since $D_t$ is real.

\subsection*{Compactness up to the circle}
Convolve $D_t$ with a fixed smooth probability kernel at
radius $r$ where $10r$ is less than the distance to the
circle. Both the spatial derivatives and the derivative
in the radius of the convolution are bounded by
$C_B(r^\alpha+t^\delta)/r$ by \eqref{testgrad}.
For the radius derivative differentiate
$\int D_t(x-rz)\varphi(z)\,dA_z$ distributionally, using
the tests $z_j\varphi(z)$. Since $|f'|\le B$ and $A$ is
uniformly $C^\alpha$,
\[
       |D_t(x)-D_t(y)|\le C_B(|x-y|/t+|x-y|^\alpha).
\]
Start at radius $t^3$, pushing a point radially inward by
$20t^3$ times its modulus, at a uniform cost $o(1)$.
For two points of separation $l\in[t^3,1/40]$ follow the
paths $(1-20r)x,(1-20r)y$ while increasing the radius
to $l$, then join at that radius by a segment. Their
distances from the circle are at least $20r$. Integrating
the bounds just obtained gives
\[
             |D_t(x)-D_t(y)|
       \le C_B(l^\alpha+t^\delta|\log t|)+o(1).
\]
Shorter distances are covered by the crude estimate.
This gives a uniformly convergent subsequence along every
sequence $t_j\to0$, by the finite net criterion.

Let the limit be $D_*$ and pass to limits of the holomorphic
data as above. Work near any point where $u_\infty\ne0$.
There $H_z$ stays bounded away from zero in a suitable
fixed chart. On a fixed small parameter disc use
\eqref{pde}, extracting a limit of $Q$ and of $c$ in
\eqref{realp}. In the limit
\[
 h_*\longrightarrow \frac{\xi V_{1,\infty}}{u_\infty},
 \qquad B_i/Q\longrightarrow c_\infty R_g.
\]
The first identity uses the one-dimensional tangent space
containing $H_\infty,V_{1,\infty}$. The second follows from
the proof of \eqref{realp}. With the common parameter
rescaling on $P'$ and $C_*$, the first two terms of
\eqref{pde} cancel by \eqref{limitC}. The third tends to
zero in distributions. Thus $\partial D_*=0$ there because
$p_0\to-c_\infty D_*$. This argument includes constant $g$.
The zeros of $u_\infty$ are isolated, so by reality and
continuity $D_*$ is constant on the closed disc. Its central
value is one. This proves \eqref{sol}.

\subsection*{Existence and contradiction}
By Corollary~\ref{primitive} and Lemma~\ref{transverse}
take $K_0$ so large, independently of $B$, that
\eqref{sol} puts the depths strictly inside the trial
bounds for all large fixed $B$ and sufficiently large $j$.
On the circle \eqref{record}, \eqref{lift} and \eqref{sol}
give $|V_i|\le C e^{\chi-A}$ with $C$ independent of $B$
for solutions. By the boundary bound on $M_f$ we have $|f'|\le C^{k+1}\sqrt B+o_B(1)< B$ for large $B$
followed by large $j$, using the maximum principle and
\eqref{correct}. Here $o_B(1)$ tends to zero as $j\to\infty$
for fixed $B$.

Integration of the right side of \eqref{ode} gives a continuous
compact map $\mathcal K_s$ of the closed trial set, translated
by $-z_0$, into the Banach space of $C^1$ holomorphic discs
vanishing at zero. Compactness is joint with $s$, by the
relative compactness of the data for fixed $j$, Arzel\`a--Ascoli
for $f$ in the uniform topology and continuity of integration
from the disc algebra to $C^1$. We have $\mathcal K_0=0$ by
construction.

Let $\mathcal U$ be the open set given by strict trial inequalities
in the translated space. For large $j$ the union of the fixed
point sets of $\mathcal K_s$, $0\le s\le1$, in $\overline{\mathcal U}$
is compact and contained in $\mathcal U$ by the preceding estimates.
Choose a continuous cutoff $\lambda$ equal to one on this union
and zero near the complement of $\mathcal U$. Extend
$x\mapsto\mathcal K_{\lambda(x)}(x)$ by zero to a closed ball
containing the trial set and the range. Schauder's theorem gives
a fixed point. Since $0\in\mathcal U$ it must lie in $\mathcal U$,
so its cutoff is one and it yields a solution for $s=1$.
At the centre \eqref{Vbounds} and \eqref{outer} now give
\[
          |f'(0)|\ge 3^{-k-1}\sqrt B\exp(-o(\log B))-o_B(1),
\]
contradicting Cauchy's estimate for discs in the bounded
domain $G$. This proves Proposition~\ref{gain}.
\end{proof}

\section{Construction by successive inward translations}\label{weights}

We now verify the hypotheses of Proposition~\ref{gain}, using
only the unweighted distance bounds of Section~\ref{reduction}.
We construct $b$ on $G$ for $h:G\to D$. Interchanging the
domains gives $B$ on $D$ for $F$.

\subsection*{Local primitives}
Suppose $Y_0$ maps a parameter ball holomorphically to $D$
at depth $\le q$, with image of sufficiently small diameter.
A local primitive means a bounded real function $A$ such that
$e^{-A}L_D(Y_0)$ differs by $O(q^\sigma)$ from a holomorphic
row on a smaller ball. We normalize at a reference point by
adding a constant. The following facts will be used with
fixed margins and in bounded parameter dimensions.

First, such a primitive exists on a smaller ball.
For completeness, use coordinates with second conormal
component separated from zero and with small variation of
its argument $\theta$. The estimates of Lemma~\ref{phaseapprox}
hold on every complex line, with uniform constants on
smaller balls. Convolve $\theta$ with a fixed smooth radial
probability density. The error is $O(q^\sigma)$ by the
circular mean estimate averaged over directions and radii.
The complex Hessian of the convolution is $O(q^\sigma)$.
Indeed for the Laplacian in a given complex direction slice
the kernel in that direction at fixed orthogonal variable.
Its directional Laplacian is radial in the slice with zero
integral, so the same circular estimate applies.
The conjugate differential of the smoothed angle, with
sign chosen for a holomorphic function of imaginary part
$-\theta_{\rm sm}$, is closed up to $O(q^\sigma)$.
Integration along segments from the centre gives a real
part with this differential up to $O(q^\sigma)$, by the
radial homotopy formula. Thus we get a bounded function with
imaginary part $-\theta+O(q^\sigma)$ and $\bar\partial$
of size $O(q^\sigma)$. On a smaller polydisc the iterated
boundary Cauchy integral differs from it by $O(q^\sigma)$,
by the one-variable Cauchy--Green formula in each variable
and fixed margins. Exponentiating gives a holomorphic $Q$
bounded above and away from zero. The conormal ratio admits
a holomorphic approximation to the same accuracy by the
iterated Cauchy integral directly, since on each coordinate
slice it is already within that error of a holomorphic
function on a larger disc. Now take
$A=\log|Q (L_D)_2(Y_0)|$ as in Corollary~\ref{primitive}.
The same assertions on any fixed compact convex subset of
a convex parameter region follow by finite overlapping balls.
In using this observation only increments of $A$ are needed.

More explicitly, on overlaps two bounded primitives differ
by a real constant up to the sum of their errors on smaller
balls. Take the quotient of the corresponding holomorphic
components separated from zero. Its logarithm has imaginary
part of the order of the errors, so its real part has that
oscillation on smaller balls. The same proof for two maps
within $\epsilon$ adds $O(\epsilon^\alpha)$ to the errors.
For a path in a fixed convex compact set add the local
increments on finitely many short pieces. Two polygonal
paths of boundedly many segments give the same answer up to
the errors, by triangulating the intervening triangles into
a bounded number of small triangles with uniform margins.
This also compares restrictions to holomorphic slices.
For images of small diameter $\omega$ the oscillation of
each primitive on smaller balls is $O(\omega^\alpha+q^\sigma)$
by comparison with a constant row.

\subsection*{Definition of the weight}
Let $n(x)=L_G(x)^*$ be the $C^\alpha$ inward field near the boundary, and put $x_u=x+u n(x)$.
For simplicity take $u$ successively equal to $u_0 2^{-j}$
for $j\ge0$, with $u_0$ small and fixed. We define a real
increment $g_u(x)$ between $x_u$ and $x_{2u}$.
It is useful that very short translations give small increments
even for a point at a fixed positive depth.

For this purpose consider the holomorphic map of $a$ near
$[1,2]$ given by $h(x+ua n(x))$. Its argument has depth
comparable to $d(x)+u$ uniformly on a fixed complex neighbourhood
of this interval, by transversality. Divide the interval into
a fixed number of short segments. On an enlarged disc about
each segment the image has small diameter by Cauchy's
inequality. On that disc use finitely many fixed unit
columns $e_j$ and a smooth partition on the target evaluated
at the image of the midpoint, so that
$\re L_D(h(x+ua n(x)))e_j>1/2$ whenever the corresponding
weight is positive. For each such column take the primitive
\[
  \log |L_D(h(x+ua n(x)))e_j|+\re H_j(a)
\]
where $\im H_j$ is harmonic with boundary values
$-\arg(L_D(h(x+ua n(x)))e_j)$ on a slightly smaller disc
still containing the segment with a fixed margin. This is
a primitive to error $O((d(x)+u)^{c_0})$, for an absolute
$c_0>0$. Indeed the depth of the image is at most a
positive power of $d(x)+u$, up to constants, so this follows
from \eqref{meanphase} with $P=e_j$ and Lemma~\ref{phaseapprox}
for the ratio in the corresponding unitary coordinates. Combine
the endpoint increments with the indicated weights and
sum over segments, in order of increasing $a$. Denote the
result by $g_u(x)$. By the preceding comparison this agrees
with the increment of any available local primitives along
the path to the indicated accuracy.

For $d_0=d(x)$ and $|x-x'|\le c(d_0+u)$ we have
\begin{align}
 |g_u(x)|&\le C\min(1,(u/d_0)^\alpha),\label{gu}\\
 |g_u(x)-g_u(x')|&\le C(|x-x'|/(d_0+u))^{\alpha^2} .\label{gudiff}
\end{align}
Indeed the variation of the maps on each disc is $O(u/(d_0+u))$,
and their mutual distance is $O((|x-x'|/(d_0+u))^\alpha)$ using the field regularity and Cauchy's
inequality. The real parts of the conjugate integrals, up to
constants, are bounded on the segments by the uniform norm
of the angular data and satisfy the corresponding difference
bound. The partition has fixed margins in its supports.
This proves both estimates without an additive error.
Set
\[
                         b^*(x)=\sum_{u}g_u(x).
\]
The sum is locally uniformly convergent and
$|b^*|\le C(1+|\log d|)$.

\begin{lemma}\label{transport}
Let $f$ be a holomorphic map of a parameter ball to $G$
with $d(f)\asymp_B t$. On a sufficiently small fixed
concentric ball let $A_0$ be a normalized local primitive
for $h\circ f$. Then for some absolute $\tau,c>0$,
\begin{equation}\label{transpow}
 \operatorname{osc}(b^*\circ f+A_0)
       \le C(\operatorname{diam}f)^\tau+C_B t^c ,
\end{equation}
where the diameter is taken on the original ball.
For two such maps within $C_B t$ the increments of the
two functions on the left agree up to $O_B(t^c)$.
The constant multiplying the diameter is independent of
the comparability constants in the depth assumption.
\end{lemma}

\begin{proof}
For sufficiently small fixed concentric parameter balls
all the following constructions have uniform interior margins.
Consider
\[
             (\lambda,W)\longmapsto h(f(\lambda)+uW),
\]
with $W$ in a convex neighbourhood of the segments from
$n(f(\lambda))$ to $2n(f(\lambda))$. Here one can use a
fixed small thickening of a single segment by first restricting
the parameter ball by Cauchy's estimate for $f$. Depth in
$G$ is comparable to $d(f)+u$, so the error of the local
primitives is at most $C(d_{\max}+u)^{c_0}$, where
$d_{\max}=\sup d(f)$. Uniform local image diameters on
small parameter balls follow from boundedness and Cauchy's
inequality for the displayed holomorphic map. Use the
polygonal path comparisons above on this product region.

Fix two parameter points and write $\Delta$ for their
difference of values. Denote by $I_u$ the increment of a
primitive of the displayed map between their lifts
$(\lambda,n(f(\lambda)))$, along the straight segment.
The endpoint paths in the $W$ variable give, by comparison
around a quadrilateral,
\[
   \Delta(g_u\circ f)= I_{2u}-I_u+O((d_{\max}+u)^{c_0}).
\]
In this formula $I_{2u}$ can be computed using $2W$ in
the map at scale $u$, since this is a holomorphic change
of parameters. The occurrence of a H\"older field $n$ causes
no differentiation, as only its endpoint values are used.

Take a dyadic $r$ with $t\le r\le u_0$ and sum from
$u\asymp t^2$ to $r/2$. The omitted lower tail is $O_B(t^\alpha)$
by \eqref{gu}. At the lowest scale one can let $W$ go to
zero through a fixed bounded set, since $t^2\ll d(f)$.
There the change of the map is $O_B(t)$ by Cauchy's inequality.
The two short end increments are $O_B(t^c)$ by comparison
with constants. Consequently
\begin{equation}\label{tele}
 \Delta(b^*\circ f + A_0)
       = I_r+\sum_{u\ge r}\Delta(g_u\circ f)
                       +O(r^{c_0}+C_Bt^c).
\end{equation}
Here and below $c$ may be decreased to absorb $|\log t|$.
The errors were summed using
$(d_{\max}+u)^{c_0}\le C(u^{c_0}+C_B t^{c_0})$.

Write $\omega=\operatorname{diam} f$. For $\omega/r$ small,
$|I_r|\le C((\omega/r)^{\alpha^2}+r^{c_0})+C_Bt^c$.
Indeed along the lifted segment the arguments of $h$
vary by $O(\omega+r\omega^\alpha)$ and are at depth at least $cr$.
Restrict the local primitives to this segment using its
complex affine parametrization on fixed small neighbourhoods
of its pieces. Cauchy's inequality gives the same variation
bound $O((\omega/r)^\alpha)$ there for the values of $h$ since the
parameter variation in $f$ is bounded by $\omega$ on the
original ball and the affine $W$ variation by $C\omega^\alpha$.
Now compare with constant rows. The sum in \eqref{tele}
costs $C(\omega/r)^{\alpha^2}$ by \eqref{gudiff}.
Choose $r$ comparable to $\max(t,\sqrt\omega)$ for small
$\omega$. For $\omega$ bounded below use $r=u_0$ and
bounded increments. This gives \eqref{transpow}.

For two maps take $r\asymp\sqrt t$. The coarse sums differ
by $O_B((t/r)^{\alpha^2})$ by \eqref{gudiff}. In $I_r$ the
two maps on common parameter neighbourhoods differ by
$O_B((t/r)^\alpha)$, including the endpoint variations of $W$.
Use the comparison of primitive increments, on the lifted
affine segments parametrized on identical small complex
discs, to get an error $O_B((t/r)^{\alpha^2}+r^{c_0})$.
This proves the lemma.
\end{proof}

In particular on a sufficiently small ball about $x$ of
radius $a d(x)$ apply the lemma to the affine parametrization
of a larger concentric ball. The diameter there is $O(d(x))$.
Thus $b^*-b^*(x)$ differs by a power error from the negative
of a normalized primitive for $h$. There is a holomorphic
row on the smaller ball approximating
$e^{b^*-b^*(x)}L_D(h)$ to a power of $d(x)$, and
$|b^*-b^*(x)|\le C$. These are exactly the local assumptions
of the next section in the inverse direction. All conclusions
remain valid if the weight is changed by $O(d^c)$.

\section{Two energy estimates from local holomorphic rows}\label{te:section}

We need two estimates for the variation of the distance under $F$.
The first measures the error in replacing the logarithmic derivative
of the image distance by that of the source distance. The second
bounds the mean square of the former in the image. The Jacobian in
the change of variables will be important when we compare the two
measures in Section~\ref{lowertrace}.

In this and the next three sections we use the Euclidean distances
\[
 s=\delta_D(x),\qquad d=\delta_G(y),\qquad
 u=d\circ F,\qquad v=s\circ h,\qquad W_0=d|\det h'|^2/v.
\]
We use Lebesgue volume and real gradients. Write $N=L_G$ for
the unit conormal near $\partial G$ and $B$ for the weight on $D$.

We shall use the following hypotheses.
\begin{itemize}
\item For some $\eta>0$ and $M>0$,
\begin{equation}\label{te:powers}
 c s^M\le u\le C s^\eta .
\end{equation}
There is a positive locally bounded $A$ on $G$ with $-A$
plurisubharmonic and $A\asymp d^\theta$ for some $\theta>0$.
\item Near $\partial D$ in $D$ there is a real continuous
function $B$. For $t=s(x_0)$ small, on the ball
$\mathcal B=B(x_0,at)$, with $0<a<1/4$ fixed, there is a
holomorphic row $R$ such that, for $B_0=B(x_0)$ and fixed
$\kappa>0$,
\begin{equation}\label{te:rows}
 |B-B_0|\le C,\qquad
 |R-e^{B-B_0}N(F)|\le C t^\kappa.
\end{equation}
\end{itemize}

\begin{proposition}\label{te:main}
Put $U=s e^{-B}/u$ and
$T=s(|\nabla\log u|+\|F'\|)$. Then $U\le C$ and, for
fixed sufficiently small $s_0,d_0$ and large $L$,
\begin{align}
 \int_{0<s<s_0}s\left(U|\nabla\log(u/s)|^2+\|F'\|^2\right)dV
       &\le C,\label{te:energy}\\
 \int_{e^{-L}<d<d_0}\left(W_0+(T\circ h)^2\right)\frac{dV}{d}
       &\le C L.\label{te:average}
\end{align}
The estimate \eqref{te:average} uses only the first hypothesis.

There is also a local version. Let $e$ be a holomorphic column
on a neighbourhood of a boundary point of $G$, with $|Ne|\ge c_0>0$.
Put
\[
 d_e(y)=\inf\{|\zeta|: y+\zeta e(y)\notin G\},\qquad u_e=d_e\circ F .
\]
On a smaller neighbourhood and its inverse image, both estimates
hold with $\nabla\log u_e$ in place of $\nabla\log u$. The weights
and the depth cutoffs remain unchanged.
\end{proposition}

\subsection*{Depth and local variation}

We use a smooth positive function $S$ in the source neighbourhood
satisfying
\begin{equation}\label{te:reg}
 |S-s|\le C s^{1+\alpha},\qquad
 |\nabla(S-s)|\le C s^\alpha\quad\text{a.e.},\qquad
 |\nabla^2S|\le C s^{-1+\alpha}.
\end{equation}
For details, cover each dyadic layer $t\le s<2t$ by balls of
radius $bt$ with centres separated by $bt/2$, using $b$ small.
The fourfold enlargements have bounded overlap, and there are
$O(t^{-3})$ balls in a layer since its fixed relative enlargement
has volume $O(t)$ by boundary charts. Smooth bumps on the
double balls, normalized by their sum, give a partition with
derivatives of orders $j\le2$ bounded by $Ct^{-j}$.
At the centre of each ball choose a nearest boundary point
$p$ and take the affine inward height based at $p$.
On the fourfold ball this differs from $s$ by $O(t^{1+\alpha})$,
by comparison with the affine height at a nearest point to the
argument. Indeed the latter height equals $s$, the two boundary
points are $O(t)$ apart and the normal is $\alpha$-H\"older.
At differentiability points of $s$ its gradient is the normal
at any nearest point, by the upper support given by distance
to that point. The gradient error is therefore $O(t^\alpha)$.
Combining the affine heights by the partition proves
\eqref{te:reg}, including the second derivative estimate by
subtracting a common affine height before differentiating.
We can always decrease $b$ to place the enlarged balls inside
the balls of \eqref{te:rows}.

We use the following form of the radius theorem. If $k,P$ are holomorphic on a ball,
$k$ takes values in $G$, and $P$ is a nonvanishing column, then
\[
 r(x)=\inf\{|\zeta|: k(x)+\zeta P(x)\notin G\}
\]
has $-\log r$ plurisubharmonic. The radius is lower semicontinuous
by compactness. On the boundary of a closed affine analytic disc
$X$ in the ball approximate $\log r\circ X$ from below by smooth
minorants with means tending to its mean. This follows by continuous
approximation from below of a bounded lower semicontinuous
function and uniform smooth approximation. For a strict minorant
take a zero-free holomorphic $q$ on the disc, smooth up to the
circle, with this boundary log modulus, by harmonic extension
and conjugation. For $|\lambda|\le1$ all discs
$k\circ X+\lambda q P\circ X$ have their circles in a common
compact subset of $G$. Starting at $\lambda=0$ the maximum
principle for a continuous plurisubharmonic exhaustion keeps the
whole discs in $G$ by continuity. Hence $r(X(0))\ge |q(0)|$.
This proves the assertion. In particular $-\log d_e$ is
plurisubharmonic where $e$ is defined. Taking the supremum over
constant unit columns and using continuity gives the same assertion
for $-\log d$. Furthermore, on a smaller neighbourhood,
\begin{equation}\label{te:trans}
 d_e(y)=d(y)|N(y)e(y)|^{-1}(1+O(d(y)^\alpha)).
\end{equation}
Indeed, for the defining function $d_G$ of Section~\ref{reduction},
\[
 d_G(y+\zeta e(y))=d(y)+\re(\zeta N(y)e(y))
                                  +O((d(y)+|\zeta|)^{1+\alpha}).
\]
Testing all arguments for the lower bound and the minimizing
argument for the upper bound proves \eqref{te:trans}. In the case
of a constant unit column we also have $d_e\ge d$.

On $\mathcal B$ one has, with $u_0=u(x_0)$,
\begin{equation}\label{te:osc}
 C^{-1}(1+|\log t|)^{-1/\theta}
 \le u/u_0\le C(1+|\log t|)^{1/\theta}.
\end{equation}
Indeed restrict $A\circ F$ to a complex line from the centre,
in coordinates scaled by $t$. This positive superharmonic
function dominates $c u(x)^\theta$ on a disc of radius $c'u(x)$
about any point $x$ of the scaled ball of radius $a$, by Cauchy's
estimate for the bounded map $F$ and the Lipschitz bound for $d$.
Compare on the annulus about $x$ of outer radius $1/2$ with
the logarithmic harmonic function taking this lower bound on
the inner circle and zero on the outer one. Evaluation at the
centre of the scaled ball yields
$C u_0^\theta\ge c u(x)^\theta/(1+|\log t|)$ by
\eqref{te:powers}. Interchanging the points proves the other
bound.

\subsection*{The logarithmic integral}

Set $p=-\theta^{-1}\log(A\circ F)$ and $J_F=\det F'$.
Take $w=-\log u$ in the global case and $w=-\log u_e$ on
the transverse neighbourhood in the local case. For $\ell=w,p$
put $H_\ell=|J_F|^2\exp(|F|^2+\ell)$. In both cases
$H_w\asymp H_p\asymp |J_F|^2/u$, by \eqref{te:trans} for the local
version. Since $\log |J_F|^2$ is harmonic, $\Delta w\ge0$ and
$\Delta p\ge\theta|\nabla p|^2$, we have
\begin{align*}
 \Delta H_w&\ge H_w\left(4\|F'\|_{\rm HS}^2
                         +|\nabla\log H_w|^2\right),\\
 \Delta H_p&\ge H_p\left(4\|F'\|_{\rm HS}^2+
             \theta|\nabla p|^2+|\nabla\log H_p|^2\right).
\end{align*}
Here $\|\cdot\|_{\rm HS}$ denotes the Hilbert--Schmidt norm.
The inequalities hold in distributions. Convolve $A\circ F$
locally before taking the negative logarithm, and convolve $w$
directly. The smooth inequalities tested against cutoffs bound
the local Dirichlet integrals of the square roots of the two
regularized densities, since $H|\nabla\log H|^2=4|\nabla\sqrt H|^2$.
All the positive factors are locally bounded above and away from
zero. Almost everywhere convergence and weak lower semicontinuity
give the assertions, including the term in $|\nabla p|^2$ by
weak convergence of $\sqrt{H_p}\nabla p$ in local $L^2$.
As $\nabla w=\nabla\log H_w-\nabla\log H_p+\nabla p$,
\[
 \Delta(H_w+H_p)\ge c\,\frac{|J_F|^2}{u}
             \left(\|F'\|^2+|\nabla w|^2\right).
\]

Take a smooth cutoff $0\le\chi_r(S)\le1$, equal to one for
$r\le S\le s_1$, supported in $r/2<S<2s_1$, with derivatives
in $S$ of orders $j\le2$ bounded by $CS^{-j}$. Here $s_1$
is fixed and small. By \eqref{te:powers}, for
$r=c e^{-L/\eta}$, $c$ small, the inverse image of
$e^{-L}<d<d_0$ lies where this cutoff is one.
In the local case choose the balls of \eqref{te:reg} so small
that every enlargement used for a ball meeting the inverse
image of the smaller neighbourhood is mapped into the larger
one. This is possible by Cauchy's inequality for $F$. Denote by
$\chi_i$ the partition just constructed. Test on each such ball
with $S^2\chi_r(S)\chi_i$ and sum, taking all balls in the global
case. The tests have bounded Laplacians by \eqref{te:reg} and
their supports have bounded overlap. The integral of $|J_F|^2/u$
over their union is $O(L)$ by change of variables, since
$u\ge c' r^M$ there and the volume of $\{d<\tau\}$ is $O(\tau)$.
This gives the term involving $T$ in \eqref{te:average}. The
term with $W_0$ transforms to the integral of $1/s$ on the
inverse image and is also $O(L)$.

\subsection*{A local positive superharmonic function}

Decrease $a$ if necessary. By Cauchy's estimate for $F$ and
uniform continuity of $N$, there is a unit column $e_0$ such
that $\re N(F)e_0\ge 1/2$ throughout $\mathcal B$. Thus
$P=e_0/(R e_0)$ is a bounded holomorphic column there, with
\[
 N(F)P=e^{-B+B_0}+O(t^\kappa).
\]
Choose $0<\eps<\min(\kappa/2,\eta\alpha/(2(1+\alpha)))$,
put $\lambda=u_0t^{-\eps}$ and set
\[
 \Phi(x,\zeta)=F(x)+\lambda(1-\zeta)P(x),\qquad
 r_*(x)=\inf\{|\zeta|:\Phi(x,\zeta)\notin G\}.
\]
For $|\zeta|\le2$, Taylor's formula for the normalized defining
function, together with \eqref{te:osc}, gives
\begin{align*}
 d_G(\Phi(x,\zeta))
 &=u(x)+\lambda e^{-B(x)+B_0}(1-\re\zeta)
           +O(\lambda t^\kappa+\lambda^{1+\alpha})\\
 &=u(x)+\lambda e^{-B(x)+B_0}(1-\re\zeta)
           +O(u_0 t^\delta)
\end{align*}
for some $\delta>0$. In particular $\Phi(x,0)\in G$ and
$1<r_*<2$ for small $t$. Testing all points of a circle
and then its positive real point gives
\[
 \lambda(r_*-1)=u e^{B-B_0}+O(u_0t^\delta).
\]
Replacing $r_*-1$ by $\log r_*$ costs
$O(u_0t^\eps(1+|\log t|)^{2/\theta})$ after multiplication
by $\lambda$. The radius argument now supplies a positive
plurisuperharmonic function
\begin{equation}\label{te:psi}
 \Psi_{\mathcal B}=e^{B_0}\lambda\log r_*
     =\psi(1+O(t^\gamma)),\qquad \psi=u e^B,
\end{equation}
with some $\gamma>0$ independent of the ball. We decrease
$\gamma$ below $\kappa$ when necessary.

This also proves the corrected Hopf estimate. On the circle
of radius $at/2$ in the complex normal line through $x_0$,
\eqref{te:psi} gives $\av\psi\le(1+Ct^\gamma)\psi(x_0)$.
Choose the complex direction to be the inward unit normal
to a nearest boundary point. Along the circle,
$s=t+(at/2)\cos\vartheta+O(t^{1+\alpha})$ by the affine
height estimate used in \eqref{te:reg}. For
$0<\nu<\min(\gamma,\alpha)$, strict convexity gives
$\av(s+s^{1+\nu})\ge t+t^{1+\nu}+ct^{1+\nu}$.
Choose a small $m>0$ with $\psi\ge m(s+s^{1+\nu})$ for
$s_*/2\le s\le s_*$ with $s_*$ fixed sufficiently small.
A negative minimum of the difference would be attained in
the remaining neighbourhood since $\psi>0$ and $s$ tends to zero.
At that minimum the two circle estimates imply
$mc t^{1+\nu}\le Ct^\gamma\psi(x_0)\le 2Cm t^{1+\gamma}$,
a contradiction. Hence $U\le C$.

\subsection*{Summing the local inequalities}

Use the partition $\chi_i$ from \eqref{te:reg}, with centres
$x_i$ and $t_i=s(x_i)$, and denote the corresponding local
objects by $R_i,\Psi_i,B_i=B(x_i)$. We will use the following
elementary observation. If $Z_i$ are uniformly bounded on the
supports of $\chi_i$ and $Z_i=Z+O(t_i^\gamma)$ there for a
common bounded $Z$, then
\begin{equation}\label{te:sum}
 \left|\sum_i\int Z_i\Delta(S\chi_r(S)\chi_i)\,dV\right|\le C.
\end{equation}
For $Z$ sum first and use
$\|\Delta(S\chi_r(S))\|_1\le C$ by \eqref{te:reg} and the two
cutoff layers. The errors have total cost $O(t^\gamma)$
on each dyadic layer of depth $t$, since each Laplacian
is $O(1/t)$ and the overlap is bounded. The same proof gives
\begin{equation}\label{te:sum2}
 \left|\sum_i\int S Z_i\Delta(\chi_r(S)\chi_i)\,dV\right|\le C.
\end{equation}
All cutoffs are supported where the partition sums to one.
Applying \eqref{te:sum} to $|F|^2$ and using
$\Delta|F|^2=4\|F'\|_{\rm HS}^2$ gives
$\int_{s<s_0}s\|F'\|^2dV<\infty$.

Put $U_i=S/\Psi_i$. Since $\Delta\Psi_i\le0$, differentiation
gives
\[
 \Delta(SU_i)\ge 2U_i\Delta S+
                         2 S U_i|\nabla\log U_i|^2 .
\]
This holds distributionally even for a discontinuous $\Psi_i$.
On each compact subball $\Psi_i$ is bounded above and bounded
away from zero by \eqref{te:psi}. Positive smooth convolutions
satisfy the inequality. Their negative logarithms have locally
bounded Dirichlet integral by testing
$\Delta(-\log\Psi_{i,\varepsilon})\ge
|\nabla\log\Psi_{i,\varepsilon}|^2$ with compact cutoffs.
Local almost everywhere convergence and weak lower
semicontinuity give the inequality, equivalently by writing
$U_i|\nabla\log U_i|^2=4|\nabla\sqrt{U_i}|^2$.
Now $U_i=(S/\psi)(1+O(t_i^\gamma))$ is uniformly bounded.
Test with $\chi_r(S)\chi_i$, sum, and apply \eqref{te:sum2}
and $\int|\Delta S|dV<\infty$ on the neighbourhood. Letting $r$
decrease to zero gives
\begin{equation}\label{te:proxyenergy}
 \sum_i\int_{s<s_0} \chi_i sU|\nabla\log(S/\Psi_i)|^2\,dV\le C.
\end{equation}

\subsection*{Recovering the actual distance}

We first control the derivatives of the holomorphic rows.
Choose finitely many unit columns $e_j$ and a smooth partition
$\omega_j$ on the target neighbourhood such that
$\re N(y)e_j>1/2$ near the support of $\omega_j$.
Take normalized squares of smooth bumps so that
$|\nabla\omega_j|^2\le C\omega_j$ and second derivatives are
bounded. On the corresponding inverse images put
\[
 P_{ij}=R_i/(R_i e_j),\qquad \vartheta_{ij}=\arg(R_i e_j),
 \qquad Q_{ij}=|P_{ij}|^2+\vartheta_{ij}^2 ,
\]
using the branch in the right half-plane. These functions are
bounded, $P_{ij}$ is holomorphic, and $\vartheta_{ij}$ is
harmonic. Thus
\[
 \Delta Q_{ij}=2|\nabla P_{ij}|^2+2|\nabla\vartheta_{ij}|^2
 \ge c|\nabla R_i|^2,\qquad
 |\nabla Q_{ij}|^2\le C\Delta Q_{ij}.
\]
Indeed differentiate $R_i=(R_i e_j)P_{ij}$ and use the
Cauchy--Riemann equations for $\log(R_i e_j)$. Its real and
imaginary parts have gradients of equal length.
By the product rule and Young's inequality
\[
 Q_i=\sum_j(\omega_j\circ F)Q_{ij},\qquad
 \Delta Q_i\ge c|\nabla R_i|^2-C\|F'\|^2 .
\]
Here the derivatives of the partition satisfy
$|\nabla(\omega_j\circ F)|^2\le C(\omega_j\circ F)\|F'\|^2$
and $|\Delta(\omega_j\circ F)|\le C\|F'\|^2$. By
\eqref{te:rows}, $Q_i$ differs by $O(t_i^\kappa)$ from the
common bounded function obtained by replacing $R_i$ by
$N(F)$, because both the quotient and the argument are
unchanged by positive real multiplication. Test with
$S\chi_r(S)\chi_i$, sum using \eqref{te:sum} and the preceding
integral of $s\|F'\|^2$, and let $r$ decrease to zero. This gives
\begin{equation}\label{fullrow}
              \sum_i\int_{s<s_0}\chi_i s|\nabla R_i|^2\,dV\le C.
\end{equation}

To pass from \eqref{te:proxyenergy} to the two versions of
\eqref{te:energy} set
\[
 (u_*,b_i)=
 \begin{cases}
 (u,\log|R_i|)&\text{on the whole neighbourhood},\\
 (u_e,\log|R_i e(F)|)&\text{on the balls of the local version}.
 \end{cases}
\]
On fixed enlargements of the supports of $\chi_i$ we have
\[
 E_i=\log\Psi_i-\log u_*-B_i-b_i=O(t_i^\gamma),
 \qquad |\nabla b_i|\le C(|\nabla R_i|+\|F'\|).
\]
Indeed use \eqref{te:rows}, \eqref{te:psi} and, in the second
case, \eqref{te:trans}. In particular $|R_i e(F)|$ is bounded
away from zero on the balls in question. We decrease $\gamma$
if necessary. The term in $\|F'\|$ is absent for a constant
column and in the global case.
The functions $-\log\Psi_i,-\log u_*,b_i$ are subharmonic and
their oscillations are $O(1+|\log t_i|)$. Testing their Laplacians
against cutoffs after subtracting constants gives
$\|\Delta E_i\|_{\rm TV}\le Ct_i^2(1+|\log t_i|)$ on a smaller
enlargement. For a cutoff $\xi_i$ supported there and equal to
one on $\operatorname{supp}\chi_i$, integration by parts gives
\[
 \int \xi_i^2 |\nabla E_i|^2\,dV
 \le C\|E_i\|_\infty\,\|\Delta E_i\|_{\rm TV}
       +C\|E_i\|_\infty^2\int|\nabla\xi_i|^2\,dV
 \le C t_i^{2+\gamma}(1+|\log t_i|).
\]
For nonsmooth data apply the first inequality to convolutions
and use the variation bound on a slightly larger set.
Multiplying by $t_i$ and summing over the $O(t^{-3})$ balls
per dyadic layer gives a finite integral. The terms with
$|\nabla b_i|^2$ are summable with weight $s\chi_i$ by
\eqref{fullrow} and the integral of $s\|F'\|^2$.
Finally $|\nabla\log(S/s)|\le Cs^{-1+\alpha}$ almost everywhere
by \eqref{te:reg}. Combining these estimates with
\eqref{te:proxyenergy} and $U\le C$ proves \eqref{te:energy}
in both cases and completes the proof of Proposition~\ref{te:main}.

\section{Smooth weights and a holomorphic factor on transverse lines}\label{rowpatch}

Assume \eqref{te:rows} for both $F$ and $h$, with respective
weights $B$ on $D$ and $b$ on $G$. Write $L_G=N$ and use $L_D$
for the analogous unit conormal on the source neighbourhood. We also
write
\[
 d\nu_L=\frac{dV}{Ls}\quad(e^{-L}<s<s_0),\qquad
 d\mu_L=\frac{dV}{Ld}\quad(e^{-L}<d<d_0).
\]
Choose $0<\gamma<1$ no larger than either exponent in
\eqref{te:rows}.

\begin{proposition}\label{rp:weights}
After changes of size $O(s^\gamma)$ and $O(d^\gamma)$,
respectively, $B,b$ are smooth inside their neighbourhoods and
still satisfy \eqref{te:rows}. For these representatives,
\begin{align}
 |B|&\le C(1+|\log s|),\qquad |\nabla B|\le C/s,
 \qquad
 \int_{s<s_0}s\left(|\nabla B|^2+|\Delta B|\right)dV\le C,
 \label{rp:energy}\\
 \int |B|\,d\nu_L&+\int |b|\,d\mu_L\le C.
 \label{rp:mass}
\end{align}
The analogue of \eqref{rp:energy} holds for $b$.
There is a smooth row $\mathcal R_F$ with
\begin{equation}\label{rp:row}
 |\mathcal R_F|=e^B,\quad
 e^{-B}\mathcal R_F=L_G(F)+O(s^\gamma),\quad
 |\nabla\mathcal R_F|+s^{-\gamma}|\bar\partial\mathcal R_F|
       \le C e^B/s,
\end{equation}
and likewise a row $\mathcal R_h$ for the inverse.
\end{proposition}

\begin{proof}
Denote the original weight by $B^o$ and use the partition
$\chi_i$ of Section~\ref{te:section} with supports well inside
the balls of \eqref{te:rows}. Put
\[
 B_i=B^o(x_i),\qquad A_i=e^{B_i}R_i,\qquad
 \mathcal R_F=\sum_i\chi_i A_i,\qquad B=\log|\mathcal R_F|.
\]
Indeed $e^{-B^o}\mathcal R_F=L_G(F)+O(s^\gamma)$, so the
logarithm is defined after decreasing the neighbourhood width and
$B-B^o=O(s^\gamma)$. This change preserves \eqref{te:rows}
with exponent $\gamma$ and all the estimates of
Proposition~\ref{te:main} up to fixed constants.

If $x\in\operatorname{supp}\chi_i\cap\operatorname{supp}\chi_j$,
both rows are defined on a ball of radius $cs(x)$ about $x$.
There $B^o-B_i$ and $B^o-B_j$ are bounded, and both $A_i$
and $A_j$ differ from $e^{B^o}L_G(F)$ by at most
$Ce^{B_i}s(x)^\gamma$. Thus Cauchy's estimate gives, at $x$,
\[
 |\nabla^k(A_i-A_j)|\le Ce^{B_i}s^{\gamma-k},\qquad
 |\nabla^k A_i|\le Ce^{B_i}s^{-k}\qquad(0\le k\le2).
\]
Differentiating $\mathcal R_F-A_i=\sum_j\chi_j(A_j-A_i)$
gives the same difference bounds for $\mathcal R_F-A_i$ on
$\operatorname{supp}\chi_i$. Holomorphy of $A_i$ gives
\eqref{rp:row}. With $b_i=\log|R_i|$, we have also
\begin{equation}\label{rp:close}
 |\nabla^k(B-B_i-b_i)|\le Cs^{\gamma-k}\qquad(0\le k\le2).
\end{equation}
In fact the two rows divided by $e^{B_i}$ stay in a compact
annulus and have bounded derivatives through order two in
coordinates scaled by $s$. Composition with $\log|\cdot|$
preserves the difference bound in these coordinates.

We obtain $|\nabla B|\le C/s$. Integrating along the vertical
segments of a finite family of boundary graph charts gives
the stated logarithmic growth, since height is comparable to
distance and the upper endpoints stay in a compact interior region.
For the integral of $s|\nabla B|^2$, multiply the squared
first derivative estimate in \eqref{rp:close} by $s\chi_i$
and use $|\nabla b_i|\le C|\nabla R_i|$ and \eqref{fullrow}. For the Laplacian,
$0\le\Delta b_i\le C|\nabla R_i|^2$ by holomorphy and
$|R_i|\asymp1$, so \eqref{fullrow} applies.
Use \eqref{rp:close} again, noting that $s^{-1+\gamma}$
is integrable. This proves \eqref{rp:energy}.

For \eqref{rp:mass} put $\Phi=(1+B^2)^{1/2}$, so that
$|\Delta\Phi|\le|\Delta B|+|\nabla B|^2$. The smooth depth $S$
from \eqref{te:reg} satisfies $1/2\le|\nabla S|\le2$ near the
boundary, since $|\nabla s|=1$ almost everywhere. Take a smooth
cutoff $\chi(S)$ equal to one for $S$ small and zero past a
fixed inner level. Pair $\Delta\Phi$ with $\chi(S)(S-t)_+$
for small $t>0$. By \eqref{rp:energy} the pairing is bounded
uniformly. Moving the Laplacian to the test function gives
\[
 \int_{\{S=t\}}\Phi|\nabla S|\,d\mathcal H^3
 +\int_{\{S>t\}}\Phi\chi(S)\Delta S\,dV+O(1).
\]
This follows by smoothing the positive part, or by integration
by parts on $\{S>t\}$. The second integral is bounded by
\eqref{te:reg} and logarithmic growth, since
$(1+|\log s|)s^{-1+\alpha}$ is integrable. The uniform level
bound gives $\int |B|\,d\nu_L\le C$ by coarea and $S\asymp s$.
Interchange $D,G$ to obtain the conclusions for $b$.
\end{proof}

\subsection*{A harmonic approximation on each line}

We shall use the following comparison here and in
Sections~\ref{disc_lifts} and~\ref{tr:triangle}.

\begin{lemma}\label{rp:harmonic}
Let $\Omega$ be a bounded plane domain, $k$ a holomorphic map
on $\Omega$ continuous on $\overline\Omega$ with values in
$\overline D$ sufficiently close to $\partial D$ for $L_D$ to be defined.
Suppose $u$ is continuous and real on $\overline\Omega$ and $T$
a $C^1$ row there satisfying
\[
 |e^{-u}T-L_D(k)|\le1/4,\qquad
 \sup_{p\in\Omega}\int_\Omega
      \frac{e^{-u}|\partial_{\bar w} T|}{|w-p|}\,dA_w\le C_1.
\]
If $H$ is harmonic in $\Omega$, continuous on the closure with
boundary values $u$, then $\sup_\Omega |u-H|\le C$, where $C$
depends only on $C_1$, $D$ and the modulus of continuity of $L_D$.
\end{lemma}

\begin{proof}
For $p\in\Omega$ let $V$ be the component containing $p$ of
$\{w\in\Omega: |k(w)-k(p)|<r_0\}$. Choose $r_0>0$ uniformly
small so that $\re L_D(k)e\ge 3/4$ on $\overline V$ for
$e=L_D(k(p))^*$. Hence $\ell=\log(Te)$ is defined there in the
right half-plane branch, with
\[
 |\re\ell-u|\le C,\qquad
 |\partial_{\bar w}\ell|\le 2 e^{-u}|\partial_{\bar w}T| .
\]
Subtract the Cauchy transform
$\pi^{-1}\int_V\partial_{\bar\zeta}\ell(\zeta)(w-\zeta)^{-1}
\,dA_\zeta$ from $\ell$. It is continuous on $\overline V$
by boundedness of the density for the given data, and bounded
by $2C_1/\pi$ there. Thus the real part $A_p$ of the resulting
holomorphic function satisfies $|A_p-u|\le C_0$ on $\overline V$
with a uniform constant.

For $\tau=\pm1$ maximize $\tau(u-H)+K|k|^2$ on
$\overline\Omega$, with maximum $M$, taking $Kr_0^2>2C_0$.
A boundary maximum is at most $K\sup_D|x|^2$. For an interior
maximizer $p$ use the harmonic function on $V$
\[
 \tau(A_p-H)+K\big(|k|^2-|k-k(p)|^2\big).
\]
Its value at $p$ is at least $M-C_0$. On $\partial V\cap\Omega$
it is at most $M+C_0-Kr_0^2$, and on the rest of $\partial V$
at most $C_0+K\sup_D|x|^2$. The maximum principle gives
$M\le2C_0+K\sup_D|x|^2$, proving the lemma.
\end{proof}

We shall use biholomorphic charts of the form
\begin{equation}\label{trace:chart}
        \Phi(z,w)=f(z)+P(z)w,\qquad w=u_1+i u_2 ,
\end{equation}
where $f,P$ are holomorphic, $|L_G(\Phi)P|\ge c>0$, and the
domain is given locally by $u_1>r(z,u_2)$. The identity chart in
unitary coordinates is included. We always take smaller boxes, so
the chart and its inverse have bounded derivatives. In formulas on
a box we suppress composition with $\Phi$ in $d,b,h,\mathcal R_h$.
Put
\[
 \Omega_z=\{w: |u_2|<a,\quad 0<u_1-r(z,u_2)<a\}.
\]
We work within a larger such chart so that
$d(z,w)\asymp u_1-r(z,u_2)$ throughout $\Omega_z$.

\begin{lemma}\label{rp:factor}
On each $\Omega_z$ there is a zero-free holomorphic function
$g=g_z$ with $|g|\asymp e^{-b}$, uniformly in $z$.
On a smaller box, with the same lower edge, $|g'|\le C|g|/d$.
The smooth row on the line given by $R=g\mathcal R_h$ satisfies
\begin{equation}\label{rp:line}
 R=g e^b L_D(h)+O(d^\gamma),\qquad |R|\asymp1,\qquad
 |\nabla_w R|\le C/d,\qquad
 |\partial_{\bar w}R|\le C d^{-1+\gamma}.
\end{equation}
In particular $d$ can be replaced in these bounds by any
comparable straightened height $y$. The functions can be chosen
measurably in $(z,w)$.
\end{lemma}

\begin{proof}
Fix $z$ and suppress it in the notation. Exhaust $\Omega_z$ by
the boxes $\Omega_{z,n}$ obtained by taking $|u_2|<a(1-1/n)$
and $a/n<u_1-r(z,u_2)<a(1-1/n)$, $n\ge4$. Let $H_n$ be the
harmonic function with boundary values $b$ there. The Dirichlet
problem is regular since these boxes satisfy an exterior cone
condition. We claim
\begin{equation}\label{rp:dir}
                  |H_n-b|\le C
\end{equation}
independently of $n,z$.

Apply Lemma~\ref{rp:harmonic} with $k=h(z,\cdot)$,
$u=b$, $T=\mathcal R_h$ and $\Omega=\Omega_{z,n}$.
The approximation of the conormal follows from \eqref{rp:row}.
Since $\Phi_w=P(z)$ is holomorphic and bounded, that estimate
also gives $e^{-b}|\partial_{\bar w}\mathcal R_h|\le C d^{-1+\gamma}$. The integral of $d^{-1+\gamma}$ on
the intersection of $\Omega_z$ with any disc of radius $\rho$
is at most $C\rho^{1+\gamma}$. Integrate first over the real
coordinate, where the interval length is at most $2\rho$ and
the weight is comparable to a power of the height above the
graph. Summation over dyadic annuli gives the required bound
uniformly in $z,n$, proving \eqref{rp:dir}.

By interior compactness a subsequence converges locally
uniformly to a harmonic $H$ with $|H-b|\le C$. Since
$\Omega_z$ is simply connected, take a harmonic conjugate
$H^*$ and put $g=\exp(-H-iH^*)$. On the smaller box each
point admits a disc of radius $cd$ in the larger box.
There $b$ has bounded oscillation by \eqref{rp:energy} for
$h$. Cauchy's estimate gives the derivative bound on $g$,
and \eqref{rp:line} follows from \eqref{rp:row} for $h$.

For completeness, a measurable choice can be made as follows.
For each fixed $n$, $H_n$ depends continuously on $(z,w)$
in the varying boxes. Indeed along $z_j\to z$ the boundary
data are uniformly bounded and uniformly continuous on a
common compact interior region. Interior compactness gives harmonic
limits on $\Omega_{z,n}$, and the common exterior cone condition
gives the prescribed boundary values uniformly. Explicitly,
at a boundary point put a smaller cone strictly inside the
exterior cone. In the complementary sector of opening
$\omega<2\pi$ the function
$\rho^{\pi/\omega}\sin(\pi\varphi/\omega)$ in polar coordinates
is a barrier. On a circle of fixed small radius its values
on the box are bounded below uniformly by a positive constant
because of the angular margin. Comparison there and on the
nearby boundary gives the uniform boundary assertion.
Uniqueness identifies every limit.

Transport a countable dense set of the fixed rectangle to
$\Omega_z$ by the graph coordinates. At each successive point
select a subsequence of the preceding indices converging in
value to their lower limit at that point. All indices can be
taken Borel by choosing the first eligible index above the
previous one with error less than $1/j$ at step $j$, ignoring
the finitely many undefined initial values. The diagonal
subsequence converges on the dense set, hence locally uniformly
by compactness and uniqueness. Its limit is Borel. Normalize
the conjugate to vanish at the image of the rectangle centre.
Integration of the conjugate differential along the images
of straight segments gives a Borel choice, since the partial
derivatives of $H$ are limits of difference quotients.
\end{proof}

\section{Angular limits of the two rows}\label{angles}

The derivative bound for the second row will be weaker than for
the first. It gives convergence of disc means near the edge.
The second row is a holomorphic scalar multiple of the first.
Where the first row has a nonzero angular limit, the mean value
property will give an angular limit for this scalar.

On a chart \eqref{trace:chart} write $x=u_2$,
$y=u_1-r(z,u_2)$, so $y$ is comparable to the boundary distance.
A bi-Lipschitz parametrization with comparable heights gives the
same hypotheses on smaller neighbourhoods. Derivatives below
refer to the complex coordinate $w$ on the line.

\begin{lemma}\label{angularcriterion}
On a fixed transverse line let $K$ be a $C^1$ row in the
interior of a rectangle $I\times(0,y_0)$ in the above coordinates.
Let $B$ be holomorphic and zero-free there and put $A=BK$.
Suppose that, for some $a,\gamma,M>0$,
\begin{align*}
 \int y^{-a}(|\bar\partial_w K|+|\bar\partial_w A|)\,dx\,dy
     &<\infty,\\
 \int_{t<y<2t}|\bar\partial_w K|^2\,dx\,dy&\le C_z t^{-1+\gamma},
       \qquad |\bar\partial_w K|\le C_z y^{-M}
\end{align*}
for small dyadic $t$. Assume also that $K,A$ are area integrable and
\begin{equation}\label{ang:logs}
 \liminf_{L\to\infty}\frac1L\int_{e^{-L}<y<y_0}
                     (|K|+|A|)\,\frac{dx\,dy}y<\infty .
\end{equation}
Then $K$ has a finite angular limit almost everywhere on the
base. At almost every point where this limit is nonzero, $B$
has a finite nonzero angular limit, and $A$ has a nonzero
angular limit there.
\end{lemma}

\begin{proof}
Fix a line satisfying the assumptions. We first construct a
local conformal chart, to keep the holomorphic factor unchanged
in the argument. Rotate the tangent to the real axis with
the domain above it. Translate and dilate so that the graph,
cut off on a larger interval and extended periodically, is
given by a function $P$ of arbitrarily small $C^{1,\gamma}$
norm, where $0<\gamma<\alpha$. Indeed before the cutoff the
rescaled graph is $P_0(\epsilon X)/\epsilon$ with
$P_0(0)=P_0'(0)=0$.

Let $\mathcal H$ denote the periodic Hilbert transform with
$\mathcal H\cos X=\sin X$. It is bounded on $C^\tau$ for
$0<\tau<1$. In the cotangent kernel subtract the central value.
At separation $r$ the near arcs of radius $2r$ cost $O(r^\tau)$,
and the far part costs $O(r\int_{2r}^\pi s^{\tau-2}\,ds)$
by the kernel difference, with the constant terms bounded by
oddness. Commutation with differentiation gives the corresponding
$C^{1,\tau}$ bound. On the closed unit ball of real periodic
$C^{1,\gamma}$ functions consider
\[
             q\longmapsto P(X-\mathcal H q(X)).
\]
Its image has $C^{1,\gamma}$ norm at most $C_\gamma\|P\|_{C^{1,\gamma}}$
by the chain rule. The ball is compact in $C^1$, hence closed in $L^2$.
As $\|P'\|_\infty<1$ and the Hilbert transform has $L^2$
norm one, this map is a strict contraction in $L^2$.
Its iterates from zero converge to a fixed point of small
$C^{1,\gamma}$ norm, also in $C^1$ by compactness.
All choices can be made measurably in the parameter $z$.
Indeed we may use the tangent at a common base parameter,
with scales and cutoffs fixed on a small chart by the uniform
graph bounds. Each iterate depends continuously in $L^2$
on the resulting $P$. The limit is therefore measurable,
also in $C^1$ on this compact ball.
The function $-\mathcal H q+iq$ has only
nonnegative frequencies. Add its holomorphic Poisson extension
to the identity. The resulting map $Z$ is $C^1$ up to the
base and its derivative is uniformly close to one, by the
bound on the boundary derivative. Hence $Z$ is bi-Lipschitz
and maps a small upper rectangle onto the inner side of the
arc locally.

In this chart write $\xi=X+iY$, and use the same letters for
the compositions with $Z$. All assumptions persist on a smaller
rectangle since $Y\asymp y$, the Jacobian is comparable to
one, and each transformed layer meets a bounded number of
original layers. For the lower limit in \eqref{ang:logs} take
the new lower cutoff to be a sufficiently large fixed multiple
of the original one along a realizing sequence. The chart
preserves nontangential approach and null sets on the base.

\smallskip\noindent
\emph{The Cauchy transforms.}
For a component of either row let $f$ be its
$\bar\partial_\xi$ derivative on this rectangle, extended by
zero outside, and put
\[
             T f(\xi)=\frac{1}{\pi}\int
                        \frac{f(\eta)}{\xi-\eta}\,dA_\eta .
\]
This is continuous in the interior, since $f$ is locally bounded.
For almost every $X_0$ on the base,
\begin{equation}\label{ang:point}
             \int\frac{|f(\eta)|}{|X_0-\eta|}\,dA_\eta<\infty .
\end{equation}
Indeed integration of the kernel over the base costs at most
$C(1+|\log\im\eta|)$, which is integrable against $|f|$ by
the first hypothesis. Let $\xi=X+iY$ tend to such an $X_0$
with $|X-X_0|\le cY$, for any fixed $c$. On the ball
$D_\xi=B(\xi,Y/4)$ we have
\[
          \av_{D_\xi}|Tf(\zeta)-Tf(X_0)|\,dA_\zeta\longrightarrow0 .
\]
For each fixed $\eta$ the averaged absolute kernel difference
tends to zero. It is dominated by $C_c/|\eta-X_0|$ since at
distance $O_c(Y)$ from $X_0$ the average of
$|\zeta-\eta|^{-1}$ is $O(1/Y)$, and farther away one uses
the triangle inequality. Apply \eqref{ang:point}.

For a component of $K$ we obtain the angular limit itself.
For dyadic $t$ the boxes
\[
      E_t(X_0)=\{\eta:\ |\re\eta-X_0|<(2c+2)t,\
                            t/2<\im\eta<3t\}
\]
satisfy
\[
 \int dX_0\int_{E_t(X_0)}|f|^2\,dA\le C_{c,z}t^\gamma .
\]
Thus for almost every $X_0$ the inner integral is at most
$t^{\gamma/2}$ for all sufficiently small dyadic $t$, by
Chebyshev's inequality and summability. If $t\le Y<2t$, the
ball $D_\xi$ lies in this box. The integral of
$|f(\eta)|/|\xi-\eta|$ over $D_\xi$ is bounded by
\[
 C_z t^{N-M}+C_{c,z}t^{\gamma/4}\sqrt{1+|\log t|}
\]
by cutting at radius $t^N$, $N>\max(1,M)$, and applying
Cauchy--Schwarz to the remainder. Outside $D_\xi$ the kernel
is bounded by $C_c/|\eta-X_0|$, so dominated convergence
gives $Tf(\xi)\to Tf(X_0)$. Take countably many integer
apertures.

\smallskip\noindent
\emph{The holomorphic remainders.}
For each component $U$ of either row, $U-Tf$ is holomorphic
in the rectangle. To find its boundary values fix a top edge and choose two
vertical sides enclosing a smaller interval with $\int |U|\,dY$
finite on each side, by Fubini.
By \eqref{ang:logs} there are heights $Y_j\downarrow0$ with
bounded horizontal integrals of $|U|$. After passage to a
subsequence, $U(X+iY_j)\,dX$ converges weakly as measures on
the closed base interval to a finite complex measure. Apply
Cauchy--Green above $Y_j$ and pass to the limit at a fixed
interior point. The integral of $f$ converges by integrability
and local boundedness. Thus near the smaller interval $U-Tf$
is the sum of a function holomorphic across it and a constant
multiple of the Cauchy integral of the limiting measure. The
contribution from outside the smaller rectangle is included in
the first term.

A finite complex measure is a linear combination of four positive
measures. For a nonzero positive measure $\mu$ on the real axis,
$\int (x-\xi)^{-1}\,d\mu(x)$ has positive imaginary part in the
upper half-plane. Its Cayley transform is bounded and holomorphic.
Fatou's theorem and boundary uniqueness applied to that transform
give a finite angular limit of the integral almost everywhere.
This proves the assertion for the holomorphic remainders.

\smallskip\noindent
\emph{The scalar factor.}
Consequently $K$ has a finite angular limit $k$ almost
everywhere and $A$ has a finite limit $a_0$ in the sense of
the mean absolute difference on $D_\xi$. At such a point
with $k_j\ne0$, $K_j$ is uniformly close to $k_j$ on $D_\xi$
as $\xi$ approaches in any fixed cone, since the balls are
contained in a larger cone. Thus
\[
 \av_{D_\xi}|B-(a_0)_j/k_j|\,dA
 \le C_{k,a_0}\left(\av_{D_\xi}|A-a_0|\,dA
                       +\sup_{D_\xi}|K-k|\right)\longrightarrow0 .
\]
The mean value property gives the angular limit of $B$.
It cannot vanish on a set of positive length, by the
boundary uniqueness theorem of Lusin and Priwaloff
\cite[\S\S14--16]{LP} on half-discs with diameter on the base.
Their conformal maps to the disc extend across the open diameter
with nonzero derivative.
The identity $A=BK$ finishes the proof.
\end{proof}

\section{The trace on transverse lines}\label{lowertrace}

We prove (iii) of Section~\ref{reflect} in the more general
coordinates \eqref{trace:chart}. This includes the charts along
a boundary disc needed later on. There are two issues. We must
compare the derivative in the direction of the extended conormal
with a logarithmic derivative of distance. We must then pass from
an estimate in the source to a trace on the target. For the latter
step we use the physical Jacobian of $h$.

Write $w=u_1+iS$, with $u_1>r(z,S)$ on the inside. In the
coordinates $w=\mathcal E c_z(x+iy)$ of Section~\ref{movlayers},
$c_z(x)=r(z,-x)-ix$, put
\[
 \begin{gathered}
 \ell(z,S)=-2r_z/(1+i r_S),\qquad
 \widehat\ell=\mathcal E[\ell(z,-\cdot)],\qquad
 E_1=\partial_{\bar w}\widehat\ell,\qquad J=|E_1|V,\\
 \widehat L_2=\mathcal E[L_G(\Phi(z,c_z(\cdot)))P(z)],
 \qquad \widehat L=\widehat L_2(\widehat\ell,1).
 \end{gathered}
\]
Here $V$ is the supremum of disc velocities at $\Phi(z,w)$ in
the original domain $G$. On the boundary $\ell$ is the ratio of
the two components of $L_G(\Phi)\Phi'$. Thus
$|\widehat L-L_G(\Phi)\Phi'|\le Cy^\alpha$,
$|\widehat L_2|\asymp1$ and
$|\nabla_w\widehat L_2|\le C y^{\alpha-1}$, by subtraction of
constants in the differentiated kernels.

Use physical source coordinates $X$, put $s=\delta_D(X)$,
$u=\delta_G(F(X))$, and let $k=(Z,H)=\Phi^{-1}\circ F$.
On the target chart put
\[
 \begin{gathered}
 d=\delta_G\circ\Phi,\quad v=\delta_D\circ h\circ\Phi,\quad
 N=L_D\circ h\circ\Phi,\quad Y=k'\circ h\circ\Phi,\\
 U=d e^{-b}/v,\qquad T=e^{-b}\widehat L Y,\qquad
 K^\circ=g(\widehat\ell,1)Y,\quad K=\widehat L_2 K^\circ,\quad
 \mathcal R=g\mathcal R_h .
 \end{gathered}
\]
Here $B,b$ are the smooth weights of Proposition~\ref{rp:weights},
and $g$ is chosen measurably as in Lemma~\ref{rp:factor}.
We suppress composition with $\Phi$ for scalar functions and for
the row $\mathcal R_h$.

\begin{proposition}\label{fm:trace}
On a smaller box, $U\le C$ and on each transverse line
\[
 |g|\asymp e^{-b},\quad \mathcal R=g e^bN+O(y^\gamma),\quad
 |\mathcal R|\asymp1,\quad
 y|\nabla_w\mathcal R|+y^{1-\gamma}|\partial_{\bar w}\mathcal R|
                      \le C
\]
for some $\gamma>0$. For almost every $z$ the rows $K,\mathcal R$
have finite angular limits at almost every point of the lower edge.
At these points, up to a further null set,
\[
 \det\binom{K}{\mathcal R}\longrightarrow0,\qquad
 \frac{K\mathcal R^*}{|\mathcal R|^2}\longrightarrow m_*\in[0,C]
\]
angularly. On each compact bottom interval $I$ there exist heights
$y_j\downarrow0$, possibly depending on the line, such that
\begin{equation}\label{trace:heights}
 \sup_j\int_I|K(z,x+i y_j)|^2\,dx<\infty,\qquad
 \int_I\dist(T,[0,C]N)(z,x+i y_j)\,dx\longrightarrow0.
\end{equation}
This holds in either the straightened coordinates or the conformal
coordinates of Lemma~\ref{angularcriterion}. In either case one can
also choose common heights for the corresponding assertions with
integration in both $x$ and $z$ on a compact parameter subdisc.
\end{proposition}

\begin{proof}
The first assertions follow from Proposition~\ref{te:main} applied
to $h$ and Lemma~\ref{rp:factor}. For the rest put
\[
 T_1=\frac{s}{u}\widehat L(k) k',\qquad U_F=s e^{-B}/u .
\]
Thus $T=U(T_1\circ h\circ\Phi)$. In the integrals below the
measures $dV,\mu_L,\nu_L$ refer to the original coordinates.
We restrict the integrals to the target box or its inverse image.

\smallskip\noindent
\emph{The two logarithmic integrals.}
We claim that
\begin{align}
 \int_{e^{-L}<\delta_G<d_0}|T_1\circ h|^2\,\frac{dV}{\delta_G}
                &\le C L,\label{TTa}\\
 \int_{s<s_0}U_F|T_1-L_D|^2\,\frac{dV}{s}
                &\le C .\label{TTb}
\end{align}
In the local version of Proposition~\ref{te:main} use the column
$e(\Phi(z,w))=P(z)$. Thus $u_e$ is the distance of $H$ to the
boundary of the vertical section over $Z$. If $p=(Z,H+\eta)$
is a nearest point there and $L_2(p)=L_G(\Phi(p))P(Z)$, then
at almost every $X$,
\[
       2\partial u_e=\frac{L_2(p)}{|L_2(p)|}\,(\ell(p),1)\,k' .
\]
Indeed fix the argument of $\eta$ and solve for its length
by the implicit function theorem. The displacement points in
the negative normal direction of the slice, so the resulting
upper support has this derivative. Transversality gives a common
neighbourhood and uniformly bounded slopes locally for all
minimizers. Comparison at two points gives local Lipschitz
continuity, and the formula follows at differentiability points.
In this calculation the first column of $\Phi'$ is evaluated
at $p$, thus including the term $\eta P'(Z)$.

By \eqref{te:trans} we have
\[
 T_1=(1+O(u^\alpha))\,2s\partial\log u_e+E_0,\qquad
 E_0=\frac su\widehat L_2(k)(\widehat\ell(k)-\ell(p))Z' .
\]
Take the source balls of Section~\ref{te:section} with relative
radii small enough for all the enlargements in use. In coordinates
$\lambda$ scaled by the centre depth $t=t_i$, with $R_i$ as in
\eqref{te:rows}, we have on a smaller ball
\begin{equation}\label{errorball}
 \begin{gathered}
 |E_0|\le C(t^\gamma+|\nabla_\lambda R_i|+|\nabla_\lambda F|)+E_i^*,
 \qquad \|E_i^*\|_{L^2(dV_\lambda)}\le Ct^\gamma .
 \end{gathered}
\end{equation}
For constant $P$ the term $|\nabla_\lambda F|$ can be omitted.

To see this put $u_0=u(X_i)$ and
$\Lambda=C(1+|\log t|)^M$, so that
$u_0/\Lambda\le u\le D_0=u_0\Lambda$ by \eqref{te:osc}.
On each coordinate slice of the rescaled ball use the graph
change of Section~\ref{movlayers} with $\rho=D_0^\beta$,
\[
       (\lambda,W)\longmapsto
          (Z(\lambda),H(\lambda)+Q(\lambda)W).
\]
Here $\lambda$ denotes the coordinate on the slice. To obtain
$Q$ in this chart, apply \eqref{meanphase} to the original map
$F$ on the slice with the holomorphic column $P(Z(\lambda))$.
This column is uniformly transverse and has bounded derivative
on smaller discs by Cauchy's estimate. At the vertical projection
the argument of the conormal applied to this column is precisely
$\arg(1+i r_S)$.
On the boundary \eqref{movframe} gives
$Z_\lambda\ell=Q\ell_q-H_\lambda-Q_\lambda W$.
Both $p$ and the boundary points entering the extension have
$|W|\le Cu$. The term $H_\lambda$ cancels since the kernel
has integral one. For the term $Q\ell_q$, use \eqref{movvalue}
on $|\im W|\le C D_0$ to bound the $L^2$ norm of the
difference by $C(\rho D_0 D_0^\alpha)^{1/2}$ before division by
$u$. After division this is bounded by
$C\Lambda^2D_0^{(\beta+\alpha-1)/2}$, a positive power of $t$ by
\eqref{te:powers}. The remaining term costs at most $C|Q_\lambda|$.
The holomorphic product $Q(R_iP(Z))$ is bounded above and away
from zero and has argument $O(D_0^\sigma+t^\kappa)$.
Indeed the phase in Section~\ref{movlayers} is that of the second
component of the pulled back conormal, and $R_i$ approximates
a positive multiple of $L_G(F)$. Interior estimates for the
logarithm give
\[
 |Q_\lambda|\le C(t^\gamma+
                |\nabla_\lambda R_i|+|\nabla_\lambda F|)
\]
with some $\gamma>0$. The last derivative comes only from $P(Z)$.
This proves \eqref{errorball} by Fubini on smaller product balls.
Take $E_i^*$ to be the positive part of the excess over the first
bound, so no measurability of the slice choices is needed.

For \eqref{TTa} use the directional version of
\eqref{te:average}. The error has bounded mean square on each
ball by \eqref{errorball} and Cauchy's estimate. The density
$|\det F'|^2/u$ is plurisubharmonic since its logarithm is.
Its supremum on each ball is bounded by a constant times its
mean on a fixed enlargement. The enlargements for balls meeting
$\{u>e^{-L}\}$ lie in $\{u\ge c e^{-C'L}\}$ by the depth powers.
Bounded overlap and change of variables thus give a total cost of
$O(L)$ for the squared error against this density.
For \eqref{TTb} apply \eqref{te:energy} to the term
$s\partial\log(u_e/s)$, using $2\partial s=L_D+O(s^\alpha)$
almost everywhere. Sum the squared errors with the partition
$\chi_i$, using $U_F\le C$, \eqref{fullrow} and the integral
of $s\|F'\|^2$. The terms with a positive power of $s$ or $u$
are summable by \eqref{te:powers} and the volume bound on each
dyadic layer. This proves \eqref{TTb}.

\smallskip\noindent
\emph{The determinant.}
Write $W_0=d|\det h'|^2/v$ as before, and put
\[
 B_{\rm det}=(\det h')/\sqrt{g},\qquad A_*=B_{\rm det} K^\circ .
\]
The determinant is taken in physical coordinates at $\Phi(z,w)$.
The square root is given by the exponential in the construction
of $g$. Then
\begin{equation}\label{detK}
 |K^\circ|\asymp U|T_1\circ h|,\qquad
 |B_{\rm det}|^2\asymp W_0/U,\qquad
 |A_*|\le C\sqrt{W_0U}|T_1\circ h|.
\end{equation}
Composition with $\Phi$ is understood in these pointwise formulas.
Testing affine discs of radius $cv$ in $D$ gives $v\|Y\|\le CV$
and $v|\widehat L Y|\le Cd^\sigma$. Indeed a disc in $G$ moves by
$O(|\lambda|)$ in the chart on a uniform smaller parameter disc.
The real part of its displacement paired with $L_G(\Phi)\Phi'$
is at least $-C(d+|\lambda|^{1+\alpha})$ by Taylor's formula.
Adding $C'd$ on $|\lambda|<d^\beta$ and applying the harmonic
gradient estimate at zero bounds the normal component of the
velocity by $Cd^{1-\beta}$. Apply this to the images under $F$
of the affine discs and use the $O(d^\alpha)$ error in $\widehat L$.
Thus
\begin{equation}\label{jk:point}
                 |K^\circ|\le C U y^{-\beta}.
\end{equation}
In $\partial_{\bar w}K^\circ$ only the conormal ratio is
differentiated. Since $|g|/v\asymp U/d$, we obtain
\[
 |\partial_{\bar w}K^\circ|\le C UJ/d,\qquad
 |\partial_{\bar w}A_*|\le C\sqrt{W_0U}\,J/d .
\]
The second inequality explains the square root in $B_{\rm det}$.
On $t<y<2t$ the integral of $J^2$ is $O(t^{1+c})$ for some
$c>0$ by Proposition~\ref{lhglobal}, which allows a fixed
biholomorphic chart. That of $W_0$ is $O(t(1+|\log t|))$ by
\eqref{te:average}. The coordinate changes have bounded volume
distortion. Cauchy--Schwarz and dyadic summation give the weighted
first derivative integrals of Lemma~\ref{angularcriterion} on
almost every line for $0<a<c/2$. For the square integral of
$\partial_{\bar w}K^\circ$ the bound integrated in $z$ is
$O(t^{-1+c})$. Chebyshev and summation give the required bound
on almost every line with exponent $c/2$. The pointwise bound
follows from $J\le Cy^{\alpha-1}$.

Finally \eqref{TTa}, \eqref{te:average} and \eqref{detK} yield
\[
          \int (|K^\circ|^2+|A_*|)\,d\mu_L\le C .
\]
This gives area integrability on almost every line, since the
volume integral on $t<y<2t$ is $O(t(1+|\log t|))$. Fatou's lemma
gives \eqref{ang:logs} on almost every line, with comparable
heights. Thus $K^\circ$ has finite angular limits almost everywhere,
and $B_{\rm det}$ has finite nonzero angular limits almost
everywhere on the set where the limit of $K^\circ$ is nonzero.
The same assertions hold with $K$ in place of $K^\circ$ since
$\widehat L_2$ is continuous up to the edge and nonvanishing.

\smallskip\noindent
\emph{Transfer between the two measures.}
Extend the set of zero limits of $K$ along the rays of constant
$z,x$ in the straightened coordinates. The set is measurable by
taking limits along these rays, which are nontangential. On this
set $|T|\to0$ in $\mu_L$-measure by logarithmic averaging.
On the complement, after discarding arbitrarily small limiting
$\mu_L$-mass, assume $|K|\ge c$ and $|B_{\rm det}|\ge c$ by
the same averaging, first with fixed cutoffs and then letting
them decrease to zero. Also assume $|T_1\circ h|\le C$ and
$|b|\le C$ by \eqref{TTa} and \eqref{rp:mass}, at arbitrarily
small further cost. All constants here may depend on the discarded
mass. Now \eqref{detK} gives $U,W_0\ge c'$ and $v/d$ is bounded
above and below by positive constants.

The change of variables gives $h_*(W_0\,d\mu_L)\le C d\nu_{C'L}$
after adjusting the fixed upper cutoffs. Hence on the remaining
set we may assume $|B\circ h|\le C$ by \eqref{rp:mass}, after
a further loss of arbitrarily small measure. Now $U_F\circ h$
is bounded below, so \eqref{TTb} and the same change of variables
give $T_1\circ h-N\to0$ in $\mu_L$-measure there. Since
$T=U(T_1\circ h)$ and $\int |T|^2\,d\mu_L\le C$, we obtain
\[
       \int\dist(T,[0,C]N)\,d\mu_L\longrightarrow0
                      \qquad(C\ge\sup U)
\]
by Cauchy--Schwarz on the discarded sets.

\smallskip\noindent
\emph{Choice of heights.}
In either coordinate system let $D_1=\dist(T,[0,C]N)$ and
average $|K|^2+2^jD_1$ on $I$ and $e^{-L_j}<y<e^{-L_j/2}$
with measure $dx\,dy/(L_j y)$. By bounded distortion and
comparability of heights, $L_j\to\infty$ can be chosen so that
these averages have bounded integrals in $z$. In fact, the
averages of $|K|^2$ have this property for all large lengths,
whereas the integrals of the averages of $D_1$ tend to zero.
Choosing one height in each range after integration in $z$ gives
the joint assertion. By Fatou the averages have bounded lower
limit on almost every line. Choosing heights on a corresponding
subsequence on that line proves \eqref{trace:heights}.

The row $\mathcal R$ also has angular limits almost everywhere.
The Cauchy transform of its $\partial_{\bar w}$ derivative on
a smaller box is continuous up to the edge, by the bound
$O(r^{1+\gamma})$ for the mass on a disc of radius $r$ in
Lemma~\ref{rp:factor}. Subtract it and apply Fatou's theorem
to the bounded holomorphic remainder. The limit has norm bounded
below. Along a subsequence in \eqref{trace:heights}, $D_1\to0$
almost everywhere. Since $K=g e^bT$ and
$\mathcal R=g e^bN+O(y^\gamma)$, the angular limits are
proportional with ratio in $[0,C]$, as asserted.
\end{proof}

For the identity chart \eqref{trace:heights} gives (iii) of
Section~\ref{reflect}. Replacing the Euclidean distances in
$U$ by the normalized defining functions changes it by a factor
$1+O(d^\gamma)$ for some $\gamma>0$ by the two depth powers.

\section{A common scalar for two transverse lifts}\label{disc_lifts}

We now construct the columns required in Section~\ref{flow}.
Their normal components have to agree after multiplication by the
respective weights. We first give a division lemma, which we shall
also use on long rectangles.

\begin{lemma}\label{division}
Let $E\subset\C$ be a bounded simply connected domain regular for
the Dirichlet problem. Take $k,u,T$ as in Lemma~\ref{rp:harmonic}
on $E$, and put $N=L_D(k)$. If
\[
  \|e^{-u}T-N\|_\infty+
  \sup_{p\in E}\int_E\frac{e^{-u(w)}|\partial_{\bar w}T(w)|}
                       {|w-p|}\,dA_w\le\epsilon
\]
for sufficiently small $\epsilon\ge0$, there is a holomorphic
column $P$ on $E$ such that
\[
         |P|\le C e^{-u},\qquad NP=e^{-u}(1+O(\epsilon)).
\]
The constants are independent of $E$. If $\epsilon=0$ and $u(p)=0$
at a prescribed point $p\in E$, one may require $P(p)=N(p)^*$.
The same assertions hold with $G$ in place of $D$.
\end{lemma}

\begin{proof}
Let $H$ have boundary values $u$ and be harmonic in $E$. By
Lemma~\ref{rp:harmonic}, $|H-u|\le C$. Choose $J$ holomorphic
with $\re J=-H$. Subtracting the Cauchy transform on $E$ of
$\partial_{\bar w}(e^JT)$ from $e^JT$ gives a holomorphic row
\[
              Q=e^{J+u}N+O(\epsilon),\qquad c\le |Q|\le C .
\]
By Carleson's corona theorem \cite{Carleson}, applied after a
conformal change to the unit disc, there is a holomorphic column
$V$ with $QV=1$ and $|V|\le C'$. The bound depends only on the two
bounds for the norm of the row, see \cite[\S1, (1.3)--(1.4)]{ST}.
Then $P=e^JV$ has the required properties. In the exact case
$e^{-J(p)}N(p)^*$ and $V(p)$ solve the same equation at $p$.
Their difference is a bounded multiple of $(-Q_2(p),Q_1(p))^{\rm t}$.
Add the same multiple of $(-Q_2,Q_1)^{\rm t}$ to $V$.
\end{proof}

Return to the notation of Section~\ref{flow}. In particular
$B$ is again the bound on the derivative of a trial disc.
Use Lemma~\ref{transverse} and write
\[
 f_0=f,\qquad f_1=f+16tP,\qquad
 h_i=h\circ f_i,\qquad b_i=b\circ f_i,\qquad
 N_i=N\circ f_i=L_D(h_i),
\]
where $h=F^{-1}$ and $b$ is the smooth weight of
Proposition~\ref{rp:weights}. The estimates of Lemma~\ref{transport}
still hold for $b$ after decreasing the exponent of the error,
since $b-b^*=O(d^\gamma)$. Taylor's formula gives
$d(f_1)=d(f)+16te^{A_f}(1+o_B(1))$, since $|\nabla d|=1$
on $\partial G$. Thus $d(f_i)\asymp_B t$ and
$\|f_1-f_0\|_\infty\le C_Bt$. Both discs are uniformly
$C^\alpha$ on $\overline{\D}$ for fixed $B$.

\begin{lemma}\label{commonlifts}
For all small $t$ depending on $B$ there are a continuous real
function $\chi$ on $\overline{\D}$ and holomorphic columns
$D_0,D_1$ continuous up to the circle such that
\begin{align}
 &\chi(0)=0,\qquad \|\chi\|_\infty\le C_B,\qquad
 \av_{\partial\D}|\chi|\le C(1+\log B)^{1-\tau/2}+o_B(1),
                      \label{dl:mean}\\
 &N_iD_i=e^{\chi-b_i}(1+O_B(t^\theta)),\qquad
 |D_i|\le C e^{\chi-b_i}\quad(i=0,1).
                      \label{dl:columns}
\end{align}
Here $\tau,\theta>0$ and $C$ are independent of $B$ and
$o_B(1)$ tends to zero as $t\to0$ for fixed $B$. The functions
can be chosen continuously in the uniform topology on trials,
with relatively compact range for fixed $t,B$.
\end{lemma}

\begin{proof}
Put $s(z)=1-|z|$. We use discs $U$ centred at $z$ of radius
$a s(z)$, where $a>0$ is a sufficiently small fixed constant.
By Lemma~\ref{transport}, after rescaling the parameter on
a fixed enlargement $U^*$ still at depth comparable to $s(z)$,
there are bounded real $A_{i,U}$ and holomorphic rows $R_{i,U}$
on $4U$ satisfying
\begin{align}
 |R_{i,U}-e^{-A_{i,U}}N_i|&\le C_Bt^c,\qquad |A_{i,U}|\le C,
                                      \label{dl:row}\\
 \operatorname{osc}_{4U}(b_i+A_{i,U})
    &\le C(\operatorname{diam}f_i(U^*))^\tau+C_Bt^c,
                                      \label{dl:osc}\\
 \operatorname{osc}_{4U}(b_0+A_{0,U}-b_1-A_{1,U})
    &\le C_Bt^c.                     \label{dl:two}
\end{align}
We decrease $c>0$ and $0<\tau<1$ as necessary, independently
of $B$. All implicit bounds below hold for sufficiently small
$t$ depending on $B$. In particular $|R_{i,U}|\asymp1$ with
absolute constants. We may replace $A_{i,U}$ by the smooth
function $a_{i,U}=-\log|R_{i,U}|$ at cost $O_B(t^c)$.

\smallskip\noindent
\emph{A differential on the disc.}
On $2U$ we have $|d a_{i,U}|\le C/s$ by Cauchy's estimate.
On $2U\cap 2V$,
\begin{equation}\label{dl:overlap}
             |d a_{i,U}-d a_{i,V}|\le C_Bt^c/s .
\end{equation}
To see this take a disc of radius comparable to $s$ about
the point of comparison, inside $4U\cap4V$. A common component
of the two rows is bounded away from zero there, by
\eqref{dl:row} at the centre and the derivative bounds after
reducing the radius by a fixed factor. Denote the two rows
by $R,S$ and take this component to be the second one.
The holomorphic ratio $R_2/S_2$ has imaginary part $O_B(t^c)$.
The interior gradient bound for its imaginary part and the
Cauchy--Riemann equations give
$|d\log|R_2/S_2||\le C_Bt^c/s$ at the centre.
The holomorphic functions $R_1/R_2$ and $S_1/S_2$ differ
by $O_B(t^c)$, so their derivatives differ by $O_B(t^c/s)$.
Using $\log|R|=\log|R_2|+\tfrac12\log(1+|R_1/R_2|^2)$
gives \eqref{dl:overlap}. The proof also compares rows from
two different trials whose $N_i$ differ by at most $t^c$
in the uniform norm.

Choose a covering by such $U$ with bounded overlap of $4U$
and a smooth partition $\rho_U$ supported on $U$ with
$|d\rho_U|\le C/s$. For example, take separated nets at a
small fixed fraction of the radii in each dyadic layer and
normalize smooth bumps equal to one on the half discs.
Define on $\D$
\[
       \omega=\sum_U\rho_U\,d a_{0,U},\qquad
       A^\circ(z)=\int_{[0,z]}\omega .
\]
Then $|\omega|\le C/s$ and $|d\omega|\le C_Bt^c/s^2$ by
\eqref{dl:overlap}, since $\sum_U d\rho_U=0$. Differentiation
along the segments gives
\[
 (dA^\circ-\omega)_z(v)=
       \int_0^1 u(d\omega)_{uz}(v,z)\,du .
\]
As $\int_0^1(1-u|z|)^{-2}du=1/s(z)$, we get
\[
 |dA^\circ|\le C/s,\qquad
 |dA^\circ-d a_{0,U}|\le C_B t^c/s \quad\text{on }U .
\]
The second estimate holds for every disc of the stated size
by comparison with the rows in the covering.

\smallskip\noindent
\emph{The scalar.}
Let $\pi$ denote nearest point projection onto
$\{|z|\le1-2t\}$. Put
\[
       \chi^\circ=b_0-b_0(0)+A^\circ,\qquad
       \chi=\chi^\circ\circ\pi .
\]
On each $U$ the increments of $\chi^\circ$ agree with those
of $b_i+a_{i,U}$ up to $O_B(t^c)$, by the differential
estimate and \eqref{dl:two}. In particular the oscillation
of $\chi^\circ$ on $U$ is at most
$C(\operatorname{diam} f(U^*))^\tau+C_Bt^c$.
If $U$ meets the region $|z|\ge1-2t$, its centre has depth
$O(t)$ and $\pi(U)$ lies at depths comparable to $t$ with
diameter $O(t)$. It is covered by a bounded chain of discs
of the above type with radii comparable to $t$.
Since $|f'|\le B$, the oscillation of $\chi$ on $U$ is then
$O_B(t^\tau+t^c)$. The same bound holds for $b_i+a_{i,U}$
by \eqref{dl:osc} and $\|f_i-f\|_\infty\le C_Bt$. Thus for
some $c_1>0$, with $\phi_i=\chi-b_i$,
\[
        \operatorname{osc}_U(\phi_i-a_{i,U})\le C_Bt^{c_1}
                              \quad\text{on every }U .
\]

Sum the increments of $\chi^\circ$ along radii down to depth
$2t$. Each dyadic interval at depth $s$ is covered by a
bounded chain of the discs $U$. Its cost at angle $v$ is
at most $C D_s(v)^\tau+C_Bt^c$, where $D_s(v)$ is the largest
diameter of $f(U^*)$ in the chain. Here
$D_s(v)\le C\min(1,Bs)$, giving the supremum bound in
\eqref{dl:mean}. By \eqref{radialsum},
$\sum_s\int_0^{2\pi}D_s(v)^2\,dv\le C$.
H\"older's inequality over the $O(1+\log B)$ scales with
$s\ge1/B$ gives the exponent $1-\tau/2$ in \eqref{dl:mean}.
The smaller scales cost a bounded amount by $D_s(v)\le CBs$,
and the errors total $O_B(t^c(1+|\log t|))$.

\smallskip\noindent
\emph{The two columns.}
Fix $i$ and abbreviate $\phi=\phi_i$, $n=N_i$.
Choose constants $q_U$ such that
$|\phi-a_{i,U}-q_U|\le C_Bt^{c_1}$ on $U$.
The smooth row $T=\sum_U\rho_U e^{-q_U}R_{i,U}$ satisfies
\begin{equation}\label{dl:patched}
 |e^\phi T-n|+s e^\phi|\partial_{\bar z}T|\le C_Bt^{c_1},
\end{equation}
taking $c_1\le c$. Indeed every summand before multiplication
by $\rho_U$ differs from $e^{-\phi}n$ by
$O_B(t^{c_1}e^{-\phi})$. Only the partition is differentiated,
and its derivatives sum to zero.

Take $m=4$, so $m\alpha>2$, and put
$\Omega=\{|z|<1-t^m\}$. We use
\begin{equation}\label{dl:potential}
 \sup_{p\in\Omega}\int_\Omega
       \frac{dA(z)}{|z-p|s(z)}\le C_m(1+|\log t|)^2 .
\end{equation}
Indeed the ball of radius $t^m$ costs $O(1)$. In each
larger dyadic annulus of radius $r$ about $p$ the mass of
$dA/s$ is at most $Cr(1+|\log t|)$, by intersecting with
circles about zero. This proves \eqref{dl:potential}.

Apply Lemma~\ref{division} on $\Omega$ with $k=h_i$, $u=-\phi$
and the row $T$. By \eqref{dl:patched} and \eqref{dl:potential}
the error in its hypothesis is at most
$C_Bt^{c_1}(1+|\log t|)^2$. We obtain columns $\widetilde D_i$
satisfying \eqref{dl:columns} on $\Omega$ with exponent $c_1/2$.

Put $D_i(z)=\widetilde D_i((1-2t^m)z)$. The arguments of $b$ and
$N$ change by $O_B(t^{m\alpha})$, both on $f_i$ and on $f\circ\pi$.
The joining segments remain at depths comparable to $t$.
By \eqref{rp:energy} and Cauchy's estimate for $h'$ we have
\[
  |\Delta b|\le C_Bt^{m\alpha-1},\qquad
  |\Delta N|\le C_Bt^{\alpha(m\alpha-1)} .
\]
The change of $A^\circ\circ\pi$ is $O_B(t^{m-1})$. Thus
\eqref{dl:columns} holds on the closed disc, with a possibly
smaller positive exponent independent of $B$.

\smallskip\noindent
\emph{Continuous choice.}
For fixed $t,B$ the data $(b_0,b_1,N_0,N_1)$ have relatively
compact range in the uniform topology and depend continuously
on the trial. Indeed the $f_i$ are uniformly H\"older and
stay in a compact subset of $G$. Cover the data by finitely
many uniform balls of radius $t^c$ centred at data of actual
trials. At each centre choose the functions just constructed.
For a trial in such a ball, the differential comparison
\eqref{dl:overlap} for different trials, using the same
partition, bounds the difference of the two forms $\omega$
by $C_Bt^c/s$. Integrating up to depth $2t$ gives
\[
          \|\chi-\chi_{\rm centre}\|_\infty
                      \le C_Bt^c(1+|\log t|).
\]
Here $\chi$ can be any choice made by the construction
before taking the finite cover. Combine the centre functions
$\chi_{\rm centre},D_{0,{\rm centre}},D_{1,{\rm centre}}$
with a common continuous partition of unity in the data.
The mean and supremum bounds persist by convexity.
For each contributing column the change of $N_i$ costs
at most $Ct^c$ times its exponential bound, and the change
of the real exponent is $O_B(t^c(1+|\log t|))$. This proves
\eqref{dl:columns} for the combinations, with a final positive
exponent $\theta$ independent of $B$. Their range is contained
in the compact convex hull of finitely many triples.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{weighted}]
Lemma~\ref{transport} gives \eqref{te:rows} for both maps
by restriction to normalized balls. The barrier and the
power bounds are supplied by Harrington's theorem and
the cone argument in Section~\ref{reduction}. Applying
Proposition~\ref{te:main} to $F$ and $h$ gives the bounds
for $U_D$ and $U_G$ in \eqref{init:depth}. Together with
Proposition~\ref{rp:weights} and Lemma~\ref{rp:factor} it also
gives (i) and (ii) of Proposition~\ref{gain}.
Section~\ref{lowertrace} proves (iii), and
Lemma~\ref{commonlifts} gives (iv). Proposition~\ref{gain}
applies in both directions.
As $d_\Omega/\delta_\Omega$ tends to one, this proves
\eqref{tr:wg} with the Euclidean distances.
\end{proof}

\clearpage
\part{A disc in the boundary}
\section{Traces on analytic discs and the inverse map}\label{tr:correspond}

We shall pass to limits of pairs of analytic discs related by
$F$. A trace on a disc in the boundary will be defined by
approaching the disc from inside. Our main point here is
Proposition~\ref{tr:pair}, which permits us to pass from the
trace for $F$ to the trace for $h$.

Write $d=\delta_G$, $v=\delta_D\circ h$, $s=\delta_D$ and
$u=\delta_G\circ F$. We use the smooth weights $b,B$ and
the estimates \eqref{init:depth}--\eqref{tr:wg}.
Use the rows $T_G=e^{-b}\widehat L_G(F'\circ h)$ in a fixed
transverse graph chart of $G$, as in Section~\ref{reflect}, and the analogous
rows $T_D$ in $D$. We shall only need to distinguish vanishing
from nonvanishing of their limiting norms.

\subsection*{Comparison of distances and weights}
Write
$\Lambda(t)=1+|\log t|$. On a fixed smaller parameter ball a
holomorphic map to either domain whose centre is at depth $t$ has
depth between $t/\Lambda(t)^C$ and $t\Lambda(t)^C$, for all
sufficiently small $t$. This follows from the proof of Proposition~\ref{lhglobal}, using the barrier of Harrington~\cite[Theorem~1.1]{Harrington} for bounded pseudoconvex Lipschitz domains. Apply the estimate on discs, interchanging
two parameters for the other direction. A finite chain gives the same comparison on connected
compact subsets of the parameter domain. Also, the comparisons in Lemma~\ref{transport}
apply on parameter balls if the depths lie between $t^M$ and
$t^\eta$, $M>\eta>0$. In the proof there start the telescoping at
$u\asymp t^{2M}$ and take the upper splitting radius at least
$t^\eta$. The lower omitted tail costs $O(t^{M\alpha})$, the
accumulated errors on the lower scales cost
$O(t^{\eta c_0}(1+|\log t|))$, and the coarse comparison is unchanged.
For two maps within $O(t^\eta)$ take the splitting radius comparable
to $t^{\eta/2}$. All conclusions thus hold with possibly decreased
positive exponents. In particular $b$ and $B$ have bounded
oscillation on the images of smaller parameter balls, since the
local primitives have bounded oscillation. If both the original and
composed maps have diameters $O(t^\theta)$, $\theta>0$, then that
oscillation is $O(t^{\theta'})$ for some $\theta'>0$, by comparing
the primitive with a constant row.

\begin{lemma}\label{tr:trace}
Let $f_j$ be holomorphic maps of a plane disc into $G$ converging
on compact sets to an immersion $f$ in $\partial G$. On every
sufficiently small compact parameter disc inside a fixed chart the
scalars $m_G(f_j)$ and norms $|T_G(f_j)|$ have strong $L^2$ limits
depending only on $f$, where $m_G=T_G L_D(h)^*$.
The limit depends continuously, locally in $L^2$, on the immersion.
If two sequences of such maps are within $O(t^\eta)$ and the
depths are between $t^M$ and $t^\eta$ on a fixed larger disc,
their scalars and norms differ by $O(t^c)$ in $L^2$ for some $c>0$.
\end{lemma}

\begin{proof}
For the rows themselves the estimate used is
\[
 \|T_G(f_j)-m_G(f_j)L_D(h(f_j))\|_2=O(t^c)
\]
under the depth bounds. In particular a zero limit for the scalar
is equivalent to a zero limit in norm for the full row. We make no
assumption that $L_D(h(f_j))$ itself converges.

Work on a parameter disc with a fixed enlargement on which
the derivative of the first coordinate is bounded away from
zero. This is possible since the limiting tangent is complex
tangential. To apply Proposition~\ref{movingtrace} to vertical
translations, we first allow the depths to vary by powers of
$\Lambda$. Let $q$ and $t_0$ denote the maximum and minimum
depths on the enlargement. Then $q/t_0\le C\Lambda(q)^C$.
For $t_0\le X\le q$ bound the nonnegative integrals in the box estimate of Section~\ref{reflect} by the integrals for width $q$. For example, the
bound $Cq^{1+a}$ for the mass with weight $y^{-a}$ becomes
$CX^{1+a/2}$ after shrinking the range of $q$. For a box at
height $l\in[t_0,q]$, the square integral of $G_0$ at the
poles is estimated using the layer of height $l$ and width
$q$ in \eqref{movN}. Before taking a square root the $J/y$
term costs at most
\[
 C(q/l)q^\beta l^{\alpha-1}
       \le C'\Lambda(q)^{C'}q^{\beta+\alpha-1}.
\]
This is bounded by a positive power of $q$ since
$\alpha+\beta>1$. All estimates at larger widths
are the original ones. The mass estimates for $G_1,G_2$
and the estimates at the poles now follow from the same
kernel integrations with smaller positive exponents.
In particular the estimate for $T\Pi$ in \eqref{movlinea}
gives the asserted approximation by $m_G L_D(h)$, since
$|Z'|$ is bounded below.
In applying the estimate for differences, first compare
heights in a ratio between one and two on the same line,
restricting the parameter integral to where the lower
height belongs to one fixed dyadic interval. The integrals
of the positive majorants on this set are bounded by those
on the entire parameter disc. There are at most
$C(1+\log\Lambda(q))$ such intervals and steps. The sum
of their errors is again bounded by a positive power of $q$.

In particular, if $q$ is the maximum depth on the enlarged
disc, then for small $r\ge q$,
\begin{equation}\label{tr:up}
          \|m_G(f_j+r e)-m_G(f_j)\|_2\le C r^c ,
\end{equation}
where $e$ is the positive real vertical direction.
Move first to height $q$ and then at dyadic heights up to $r$.
All the intermediate discs stay in the chart. The first step
uses the logarithmic comparison of depths, the other steps use
ordinary comparable depths. The convergent sum proves
\eqref{tr:up}. At fixed $r$ the displaced maps converge in
the interior, which gives the asserted limit and its continuous
dependence. For maps within $O(t^\eta)$ take $r=t^p$ with
$p>0$ sufficiently small. At that height the scalar has
a $C^\alpha$ bound $C r^{-M'}$ by Section~\ref{reflect}, and one
takes $pM'<\eta\alpha$. This proves the power comparison.
\end{proof}

Call a holomorphic boundary map \emph{of zero trace} if the
limiting norm vanishes on the regular part of its image in every
chart. We include all constants. This property is preserved by
holomorphic changes of parameter and by passage to locally uniform
limits. At a regular point this follows from Lemma~\ref{tr:trace},
and for constant limits it follows by definition.

We explain the use of other transverse coordinates at regular
points. In a holomorphic chart $\Phi$ write the extended conormal
using its components relative to $\Phi'$ on the boundary and
multiply on the right by $(\Phi')^{-1}$ in the interior.
On any regular approximating disc $f_j$ of maximum depth $t$,
the extended row applied to $f_j'$ is $O(t)$ in $L^2$.
Indeed in the proof of Lemma~\ref{depthid}, use the upper bound $t$
and the bounded energy of the pulled back graph. The product
of the ratio with the projected derivative plus the derivative
of the second coordinate has $L^2$ norm $O(t)$, by the formula
for the affine term and the maximal estimate preceding that
lemma. Those graph estimates hold in the new coordinates by
holomorphic pullback. Both extended conormals are within
$O(t^\alpha)$ of the true conormal in physical coordinates.
Decompose either row relative to the other and a row taking
value one on $f_j'$, using a fixed transverse vector to complete
the frame. Their relative scalar is $1+O(t^\alpha)$ and the
coefficient of the second row is $O(t)$ in $L^2$.
The bound $e^{-b}\|F'\circ h\|\le C d^{-1+\epsilon_0}$ and
the logarithmic comparison of depths show that the full rows
paired with $e^{-b}(F'\circ h)$ differ by a power in $L^2$.
In particular the zero trace condition may be checked in either
chart. 

\begin{lemma}\label{tr:smallU}
Let $f_j$ be as in Lemma~\ref{tr:trace}. If at one interior
parameter point
$U_G(f_j)\le d(f_j)^\epsilon$ for a fixed $\epsilon>0$,
then $f$ has zero trace. The same holds with the domains
interchanged.
\end{lemma}

\begin{proof}
On a slightly larger parameter disc of interest, $d(f_j)$ and
$v(f_j)$ each vary by at most powers of $\Lambda(t)$, where $t$
is the depth of $f_j$ at the given point. We use here the
two depth powers and the logarithmic comparisons above.
Also $b(f_j)$ has bounded oscillation. Thus $U_G(f_j)\le
t^{\epsilon/2}$ on every fixed smaller disc eventually.

Put $l_j=h\circ f_j$, $v_0=\delta_D(l_j(0))$ and
$R=v_0 t^a$ for a small fixed $a>0$. For $|W|<1$ in $\C^2$
consider
\[
                        f_{j,W}=F(l_j+R W).
\]
On each fixed compact parameter disc these maps are within
$O(t^{a/2})$ of $f_j$, by Cauchy's estimate for $F$.
Their depths are within a power of $\Lambda(t)$ of $t$ by
applying the logarithmic depth comparison to $F$ on source
balls. The increments of $b$ on these images of smaller
source balls are bounded by the comparison above applied
to $F$ on normalized balls, so
$U_G(f_{j,W})\le t^{\epsilon/3}$.

We recall a local consequence of Section~\ref{lowertrace}. On a
sufficiently small fixed multiple of a source ball of radius
$s_0=\delta_D(x_0)$ the row
\[
                T_1=(s/u)(\widehat L_G\circ F)F'
\]
has normalized $L^2$ norm at most $C\Lambda(s_0)^C$, provided
that the image of a fixed enlargement stays in the chart.
Indeed in \eqref{errorball} the normalized row derivative is bounded
by Cauchy's inequality. For the directional distance $u_e$
there, $-\log u_e$ is plurisubharmonic, with absolute value
at most $C\Lambda(s_0)$ on the enlargement. Its normalized
Dirichlet integral on the smaller ball is $O(\Lambda(s_0)^2)$
by integration by parts with a cutoff after adding a constant
to make it positive, or by applying the submean estimate
to its square. This proves the assertion. The fixed radius
fraction can be chosen uniformly by the Cauchy bound for $F$.
Since $T_G\circ F=(U_G\circ F)T_1$, averaging over $W$
gives
\[
    \left(\av_{|W|<1}|T_G(f_{j,W})|^2\,dV_W\right)^{1/2}
                \le C\Lambda(t)^C t^{\epsilon/3-2a}
\]
at every parameter point of a smaller disc. Choose $2a<\epsilon/3$.
Integration over any regular parameter disc and the uniform
comparison in Lemma~\ref{tr:trace} show that the limiting norm
is zero. This applies on every compact subdisc of the regular
part by using a finite chain to the original point.
\end{proof}

\begin{proposition}\label{tr:pair}
Suppose $f_j$ and $l_j=h\circ f_j$ converge on compact
parameter discs to maps $f,l$ in the respective boundaries.
If $f$ has zero trace, including the case when it is constant,
then $l$ has zero trace.
\end{proposition}

\begin{proof}
Suppose $l$ is nonconstant with nonzero limiting norm on a
regular subdisc. Restrict to a parameter disc on which $l$ is
an immersion and the limiting norm for $l$ is
nonzero in $L^2$ on a compactly contained subdisc. If $f$ is
nonconstant we can require that it too is an immersion, since
its critical points are isolated.
Work in a graph chart of $G$ on this disc and let $e$ be the
inward real vertical unit vector.

\smallskip\noindent
\emph{Continuation to positive depth.}
By Lemma~\ref{tr:trace}, in the space of holomorphic maps
to $\overline D$ with the compact-open topology there is an
open neighbourhood $\mathcal V$ of $l$ such that every map
to $\partial D$ in its closure has a regular subdisc with
nonzero limiting norm on the indicated subdisc. Take a
smaller open neighbourhood $\mathcal V_1$ with closure
in $\mathcal V$. These choices can be made with positive
separation in a compatible metric by normality and compactness.
For real $s'\ge0$ small put
\[
           f_j^{s'}=f_j+s'e,\qquad l_j^{s'}=h\circ f_j^{s'}.
\]
Write $d_j(\lambda)=d(f_j(\lambda))$. On a smaller fixed
parameter disc we have
\begin{equation}\label{tr:continue}
 \|h'(f_j^{s'}(\lambda))\|
        \le C(d_j(\lambda)+s')^{-1+c}
                    \quad\text{if }l_j^{s'}\in\mathcal V
\end{equation}
for some $c>0$, all large $j$ and small $s'$. Indeed
$d(f_j^{s'})\asymp d_j+s'$. If the estimate failed with
$c$ half the product of $\epsilon_0$ and the exponent in
$v\le C d^\eta$, \eqref{tr:wg} would give $U_D(l_j^{s'})$
smaller than a fixed positive power of its depth along a
sequence tending to the boundary. The failing parameters
can be replaced by a fixed one at the cost of decreasing
the exponent, by logarithmic comparison of depths and
bounded weight increments. The limiting map into $\partial D$
would have zero trace by Lemma~\ref{tr:smallU}, contrary to
the choice of $\mathcal V$.

For some fixed $s_*>0$ we have $l_j^{s'}\in\mathcal V_1$
throughout $0\le s'\le s_*$ for all large $j$. Otherwise
there are first exits at $s'_j\to0$. Integrating
\eqref{tr:continue} up to these exits shows that the exit maps
still converge to $l$ on the smaller parameter disc.
Montel's theorem and the identity principle give convergence
on the entire parameter disc, which is impossible at first exit.

If $f$ were constant at $p$, then for each fixed $0<s'\le s_*$
we would have $l_j^{s'}\to h(p+s'e)$, a constant.
Integration of \eqref{tr:continue} from $0$ to $s'$ gives
$\|l-h(p+s'e)\|_\infty\le C(s')^c$ on a smaller neighbourhood.
Letting $s'\downarrow0$ would make $l$ constant, a contradiction.
This finishes the case of constant $f$.

We will use \eqref{tr:continue} also on balls about the
points in that estimate of radii $c_1(d_j+s')$, with a
fixed sufficiently small $c_1$. Here is the justification,
which avoids assuming uniform depth comparability across
parameters. For each fixed centre parameter $\lambda_0$ and $s'\ge
d_j(\lambda_0)$ the maps
\[
           f_j+s'e+\xi,\qquad |\xi|\le 2c_1s',
\]
have depths comparable to $d_j(\lambda)+s'$ on the whole
original disc for $c_1$ small. Cauchy's estimate makes the perturbed
compositions uniformly within $C c_1$ of $l_j^{s'}$ on
the entire original disc in this range. They belong to
$\mathcal V$ for small $c_1$, and the same sequential
argument proves \eqref{tr:continue} on these balls.

Along the vertical chain at a fixed $\lambda_0$ from
$s'=d_j(\lambda_0)$ to $s_*$ the images by $h$ of smaller
balls of the indicated radii have diameters $O((s')^c)$.
The increments both of $b$ and of $B\circ h$ are therefore
$O((s')^{c'})$ by the transport comparison, with a possibly
smaller exponent, applied to the balls and to their images.
A bounded number of balls covers each doubling step.
Summation bounds both weights, since the top is in a fixed
compact set. The one remaining step down to $s'=0$ costs
$O(1)$ by bounded increments on balls and their images,
using an ordinary finite chain at depth $d_j(\lambda_0)$.
Uniformly on a smaller neighbourhood this proves
\begin{equation}\label{tr:bothbd}
   |B(l_j)|+|b(f_j)|\le C,\qquad
                   \delta_D(l_j)\asymp d_j
\end{equation}
by the two corrected Hopf bounds.

\smallskip\noindent
\emph{A comparison on source balls.}
Take a fixed smaller regular parameter disc $\mathcal P$
with a fixed enlargement. Write $s_j(\lambda)=\delta_D(l_j(\lambda))$,
$t=s_j(0)$. Choose a unit column $e_0$ strictly inward in
$D$ throughout the chart. In scaled variables $W\in\C^2$
choose a bounded connected Lipschitz set $\mathcal O$
in a strictly inward cone about $e_0$, separated from zero,
containing balls of fixed radius about $e_0/4$ and $C_0e_0$
for a large constant $C_0$. An enlargement of its closure
is still in this cone. We may choose $C_0$ arbitrarily large
but fix it before letting $j\to\infty$.

For $x=l_j(\lambda)+s_j(\lambda) W$ in this region, the
two weights remain bounded and
\begin{equation}\label{tr:near}
 |F(x)-f_j(\lambda)|=O(t^c),\qquad
         B(x)-B(l_j(\lambda))=o(1),\qquad
         u(x)\ge c_3\,\delta_D(x).
\end{equation}
The last constant is independent of $C_0$ for large $j$
depending on $C_0$. To verify these statements, first move
on a fixed finite chain of interior balls along the segment
from $l_j$ to $x$. Depths in $D$ are comparable to $s_j$,
those in $G$ within powers of $\Lambda(t)$ of $d_j$.
Both weights change by $O_{C_0}(1)$ by bounded transport
on the original and the image balls. In particular
$U_G\circ F$ is bounded below by an inverse logarithmic
power. Now \eqref{tr:wg} shows that all these balls have
images of diameter $O_{C_0}(t^c)$. The transport estimate
on each step gives the stronger assertion about $B$.
The lower bound follows from $U_D\le C$ and \eqref{tr:bothbd}.

We claim
\begin{equation}\label{tr:meanz}
 \int_{\mathcal P}\int_{\mathcal O}
       |T_G(F(l_j(\lambda)+s_j(\lambda)W))|^2
                         \,dV_W\,dA_\lambda\longrightarrow0 .
\end{equation}
The factor $s_j(\lambda)$ need not be holomorphic. We keep
the dilation constant until after integration in the parameter. For a
dyadic number $q$ between $t/\Lambda(t)^C$ and $t\Lambda(t)^C$,
use instead $F(l_j+q W')$, where $W'$ is in the union of
the dilates $a\mathcal O$, $1\le a\le2$. This gives
holomorphic discs on the enlarged parameter disc. Uniformly
there they are within a power of $t$ of $f_j$. Indeed the
same proof as for \eqref{tr:near} now needs at most
$O(1+\log\Lambda(t))$ doubling steps. The depths in $D$
remain within powers of $\Lambda(t)$ of $t$. For the
depths in $G$, the logarithmic estimates along this chain
first give a factor $\exp(O((1+\log\Lambda(t))^2))=t^{-o(1)}$.
Both weights vary by at most $O(1+\log\Lambda(t))$.
Thus $\delta_D\|F'\|\le t^{c}$ throughout for some $c>0$
by \eqref{tr:wg}, proving the closeness. The depth powers
ensure all parameter comparisons are uniform. By
Lemma~\ref{tr:trace} the difference of the norms of the
two evaluated rows has $L^2(\mathcal P)$ norm $O(t^{c'})$,
uniformly in $q,W'$. Integrate the squared difference in
$W'$ and sum over the $O(1+\log\Lambda(t))$ values of $q$.
On $\{q\le s_j<2q\}$ change variables
$W'=s_j(\lambda)W/q$. Its real Jacobian in $W$ lies between
$1$ and $16$.
This proves \eqref{tr:meanz}, since the original norms
$|T_G(f_j)|$ tend to zero in $L^2(\mathcal P)$ by hypothesis.

Take a sequence of parameters $\lambda_j\in\mathcal P$
for which the inner integral tends to zero.
Abbreviate $x_j=l_j(\lambda_j)$, $s_j=s_j(\lambda_j)$.
On $\mathcal O$, \eqref{tr:near} and \eqref{tr:bothbd}
give $U_G(F(x_j+s_j W))\ge c_{C_0}>0$, and so
$\|T_1(x_j+s_j W)\|_{L^2(\mathcal O)}\to0$.
With $u_e$ the directional distance of Section~\ref{lowertrace}, we obtain
\[
      \|\nabla_W\log(u_e(x_j+s_j W)/s_j)\|_{L^2(\mathcal O)}
                              \longrightarrow0 .
\]
Indeed \eqref{errorball} applies on a fixed finite covering of this
set by rescaled source balls. In that estimate the derivatives
of the local approximating rows tend uniformly to zero
on smaller balls. To see it, the increments of $B$ tend to
zero by \eqref{tr:near} on the enlargement, and the conormals
of the images have oscillation tending to zero there.
The local holomorphic rows therefore have vanishing oscillation,
and we apply Cauchy's estimate. The power errors tend to
zero as well.

The averages of this logarithm on the two indicated balls
must now differ by $o(1)$ by Poincar\'e's inequality.
On the lower ball the average is bounded above independently
of $C_0$. Indeed $u_e\le C u$ on the chart and the barrier
of Section~\ref{te:section} bounds the mean of $u^\eta$ on a ball of
radius $s_j/2$ about $x_j$ by $C u(x_j)^\eta\le C' s_j^\eta$.
Use Jensen's inequality and take the lower ball small enough
to lie in this rescaled half ball. On the upper ball
$u_e\ge u\ge c C_0 s_j$ by \eqref{tr:near} and the inward cone.
Taking $C_0$ sufficiently large gives a contradiction.
\end{proof}

\section{Comparison of distances on a strip}\label{tr:triangle}
Put $\mathcal S=\{\zeta:|\im\zeta|<\pi/2\}$.
For a holomorphic map $g:\mathcal S\to\partial\Omega$,
$\Omega=D,G$, take the real primitive $A_g$ with $A_g(0)=0$
and $e^{-A_g} L_\Omega(g)$ holomorphic, and put $I_g(x)=A_g(x)$.
Existence and continuity on compacta follow from Section~\ref{phase}.

\begin{lemma}\label{tr:strip}
Let $L\to\infty$ and $0\le T=T_L=O(L)$. Suppose the maps
$k=k_L$ are holomorphic into $\Omega$ on rectangles about
$[0,T]$, eventually containing every fixed enlargement
\[
          -R<x<T+R,\qquad |y|<h_0,\qquad
                  R>0,\quad 0<h_0<\pi/2 .
\]
On each such rectangle suppose
$e^{-CL}\le d_k:=\delta_\Omega(k)\le e^{-cL}$ for
some $C,c>0$ depending on the margins. There are normalized
real functions $A=A_L$ with $A(0)=0$, locally agreeing up to additive
constants and $o(1)$ with the primitives of Section~\ref{weights},
and holomorphic columns $P$ with
\begin{equation}\label{tr:lift}
 |P|\le C e^A,\qquad L_\Omega(k)P=e^A(1+o(1)),\qquad
                     |A(x+iy)-A(x)|\le C_{R,h_0}.
\end{equation}
Putting $I_k(x)=A(x)$ we have
\begin{equation}\label{tr:sharp}
       \left|\log\frac{d_k(T)}{d_k(0)}-I_k(T)\right|
                                      \le T+o(L).
\end{equation}
For a holomorphic $g:\mathcal S\to\partial\Omega$ there is a
holomorphic column $P$ on $\mathcal S$ satisfying
\[
 |P|\le Ce^{A_g},\qquad L_\Omega(g)P=e^{A_g},\qquad
                            P(0)=L_\Omega(g(0))^* .
\]
\end{lemma}

\begin{proof}
We first work on rectangles of fixed margins, allowing several
slightly larger ones. The local holomorphic approximations
in Section~\ref{weights} have errors $O(e^{-c'L})$. To compare the local primitives, cover the rectangle by discs of sufficiently
small fixed radius with bounded overlap of the enlarged discs.
On each enlarged disc take a holomorphic row $R_i$ approximating
$e^{-A_i}L_\Omega(k)$, with $A_i$ a bounded normalized local
primitive. Replace $A_i$ by $a_i=-\log |R_i|$. The differentials
$da_i$ are uniformly bounded on smaller discs and differ by
$O(e^{-c'L})$ on their overlaps, by the logarithmic quotient
argument in Section~\ref{disc_lifts}. Use a smooth partition $\rho_i$
with bounded first two derivatives on these discs and put
$\omega=\sum\rho_i da_i$. Then $|d\omega|\le C e^{-c'L}$.
For $A$ take its integral along segments from zero, so that
$|dA-\omega|\le C(1+T)e^{-c'L}$ by the segment homotopy
formula. In particular $|\nabla A|\le C$ and on each smaller
disc $A=A_i+c_i+O(e^{-c''L})$ for a constant $c_i$,
after decreasing the exponent. The row
$S=\sum\rho_i e^{-c_i}R_i$ satisfies
\[
          |e^A S-L_\Omega(k)|+e^A|\bar\partial S|
                               \le C e^{-c''L}.
\]

On a slightly smaller rectangle apply Lemma~\ref{division}
with $u=-A$ and the row $S$. The integral of $|z-p|^{-1}$ on
the rectangle is $O(1+T)$ uniformly in $p$, so the error is
$O((1+T)e^{-c''L})$. This gives the column in \eqref{tr:lift}.
For a boundary map use the exact row $S=e^{-A_g}L_\Omega(g)$ on
increasing rectangles. The lemma gives columns with the prescribed
value at zero and $|P|\le Ce^{A_g}$. A normal limit gives the
column on the strip.

\smallskip\noindent
\emph{The distance estimate.}
To obtain the coefficient one in \eqref{tr:sharp} we use the
first Dirichlet eigenfunction of the transverse interval.
We continue to work with fixed margins.
Write $p=-\log d_k+A$. On each fixed larger local disc there
is a positive superharmonic function $\Psi_i$ satisfying
\[
                    p_i=-\log\Psi_i=p+O(e^{-c'''L}).
\]
To see this use the radius construction in Section~\ref{te:section}.
Locally choose a holomorphic column $Q$ by inverting a component
of $R_i$ bounded away from zero, so
$L_\Omega(k)Q=e^{A-c_i}(1+O(e^{-c''L}))$. Take
$\lambda=d_k(z_i)e^{\epsilon L}$ for the disc centre $z_i$
and $\epsilon>0$ small. The radius $\mathcal R$ in $v$ about
zero for $k+\lambda(1-v)Q$ has superharmonic logarithm
by the maximum principle. Taylor's estimate gives
\[
 \lambda\log\mathcal R=
             d_k e^{-A+c_i}(1+O(e^{-c'''L})).
\]
Indeed depths on the local disc differ by a polynomial factor
in $L$ only. The errors in the equation for
$\lambda(\mathcal R-1)$ are
$O(\lambda e^{-c''L}+\lambda^{1+\alpha})$,
and $\mathcal R-1=O(e^{-\epsilon L}L^C)$.
Choose $\epsilon<\min(c''/2,c\alpha/(2+2\alpha))$.
Take $\Psi_i=e^{-c_i}\lambda\log\mathcal R$.

Thus $\Delta p_i\ge|\nabla p_i|^2$ distributionally, by
regularizing $\Psi_i$ on compact subsets as in Section~\ref{te:section}.
For $p_*=\sum\rho_i p_i$ and a nonnegative Lipschitz test
$\varphi^2$ of compact support one obtains
\begin{equation}\label{tr:en}
 (1-o(1))\int\varphi^2|\nabla p_*|^2
       \le -2\int\varphi\nabla\varphi\cdot\nabla p_*+o(1)
\end{equation}
when $\varphi$ and its first derivatives are bounded and
the area of the support is $O(1+L)$. In fact, in
$\Delta p_*-\sum\rho_i\Delta p_i$ integrate by parts once
on the terms $2\nabla\rho_i\cdot\nabla p_i$. The remaining
terms contain only the values $p_i$, from which the common
$p$ can be subtracted since the derivatives of the partition
sum to zero. The cost is $O((1+L)e^{-c'''L})$.
Also $\nabla p_*=\sum\rho_i\nabla p_i+O(e^{-c'''L})$.
Jensen's inequality and absorption give \eqref{tr:en}.
One obtains the same inequality for the indicated tests by
smooth approximation.

Put $b_0=\pi/(2h_0)$ and
$\varphi=\chi(x)\cos(b_0 y)$ for $|y|\le h_0$, zero outside,
where $\chi=1$ on $[0,T]$, vanishes outside $[-1,T+1]$
and has bounded derivative. Completing the square for the
$y$ component, and for the $x$ component off $[0,T]$, yields
\[
  \int_0^T\int_{-h_0}^{h_0}
       \cos^2(b_0y)|\partial_xp_*|^2\,dy\,dx
               \le (1+o(1)) b_0^2 h_0 T+O(1).
\]
Integrating $\partial_x p_*$ with the same weight gives
$h_0(p(T)-p(0))+O(1+\log L)$ by the local comparison for
$d_k$, the bounded vertical change of $A$, and the
exponentially small difference from $p$. If necessary use
typical endpoints within distance one, with the same error.
Cauchy--Schwarz gives $|p(T)-p(0)|\le b_0 T+o(L)$.

The increments obtained using different fixed margins agree
up to $o(1)$ on every segment of bounded length, by the
local comparison of primitive increments. One may now take
a diagonal choice of rectangles, using successively
$R=j$ and $h_0=\pi/2-1/j$ and thresholds of $L$ so large
that errors are $o(1)$ on each fixed smaller rectangle.
The constant in Lemma~\ref{division} is independent of the
margins. On fixed smaller rectangles vertical
increments stay bounded by comparison with the local
primitives there. Summing the local comparison over $O(1+T)$
segments costs $o(L)$. Letting $h_0\uparrow\pi/2$ in
the preceding sharp bound proves \eqref{tr:sharp}.
\end{proof}

\section{Choice of the boundary disc}\label{choice}

We need control of two quantities on the same inward normal.
The comparison on a strip will first give the estimate for the
distance. To estimate the weight we shall move one of the two
paths used in that comparison.

\begin{proposition}\label{tr:rates}
Suppose that the H\"older assertion of Theorem~\ref{main} fails.
After interchanging $D$ and $G$ if necessary, there exists a
nonconstant holomorphic map of zero trace
$g:\mathcal S\to\partial G$ with the following property.
We have $g'(0)\ne0$. With $p=g(0)$ put
$z_L=p+e^{-L} L_G(p)^*$ and
\[
       S_L=-\log\delta_D(h(z_L)),\qquad R_L=b(z_L).
\]
Then
\begin{equation}\label{tr:rates2}
      \limsup_{L\to\infty}\frac{S_L}{L}\le1,\qquad
      0\le\liminf_{L\to\infty}\frac{\log U_G(z_L)}{-L}\le1 .
\end{equation}
\end{proposition}

\begin{proof}
Let $\mathcal B$ be the family of holomorphic maps of zero
trace from $\mathcal S$ to either boundary, including constants.
By normality and Lemma~\ref{tr:trace} this family is compact
in the topology of locally uniform convergence. Put
\[
               a=\max_{g\in\mathcal B}\inf_{x>0}\frac{I_g(x)}x.
\]
The infimum is upper semicontinuous by the continuity of the
primitives. Their increments on bounded real intervals are
uniformly bounded by Section~\ref{phase}, so $0\le a<\infty$.

\smallskip\noindent
\emph{The maximum.}
For a family of maps $k_L$ as in Lemma~\ref{tr:strip},
suppose that all locally uniform limits of $k_L(x_L+\cdot)$,
$0\le x_L\le T$, belong to $\mathcal B$. We claim that
\begin{equation}\label{tr:max}
                         I_{k_L}(T)\le aT+o(L).
\end{equation}
This holds also for maps in $\mathcal B$ themselves.
Otherwise, since $T=O(L)$, we may suppose that
$I_{k_L}(T)-(a+\varepsilon)T\ge c L$ for some $\varepsilon,c>0$.
Choose a minimum $x_L$ of $I_{k_L}(x)-(a+\varepsilon)x$
on $[0,T]$. Then $T-x_L\to\infty$ by the local bound on
increments. Pass to a limit $k_L(x_L+\cdot)\to g\in\mathcal B$.
The normalized primitive increments converge on every fixed
interval, by the local comparison in Section~\ref{weights}.
It follows that $I_g(x)\ge(a+\varepsilon)x$ for every $x>0$,
contrary to the definition of $a$.

To see that $a>0$, use Lemma~\ref{criterion} and choose
$x_j\to p_0\in\partial D$ with
$B(x_j)\ge c|\log\delta_D(x_j)|$, $c>0$. With the notation
$u_n=u_0 2^{-n}$ of Section~\ref{weights} choose $N$ so that
$u_{N+1}<\delta_D(x_j)\le u_N$ and set $L=N\log 2$.
Fix $0<\varepsilon<1/2$, put $J=\lceil\varepsilon N\rceil$,
$T=(N-J)\log 2$, and consider
\[
 k_L(\zeta)=F\big(x_j+u_N e^\zeta L_D(x_j)^*\big).
\]
On every fixed enlargement of $[0,T]$ as in Lemma~\ref{tr:strip}
the argument of $F$ has depth comparable to
$\delta_D(x_j)+u_N e^{\re\zeta}$ by Taylor's estimate.
Thus \eqref{init:depth} gives the required depth bounds.
All translates of the arguments converge to the constant
$p_0$. By Proposition~\ref{tr:pair} every limit of translates
of $k_L$ has zero trace.

The increment of $I_{k_L}$ from $m\log2$ to $(m+1)\log2$
is $g_{u_{N-m}}(x_j)+o(1)$, uniformly for $0\le m<N-J$.
Indeed the parametrizations differ by the change of variable
$a'=e^{\zeta-m\log2}$ on a fixed neighbourhood of the segment,
and both increments agree there with the same local primitives.
The sum for indices $n>N$ is bounded by \eqref{gu}, and the
first $J+1$ increments cost at most $C(J+1)$. The change
to the smooth weight is bounded by Proposition~\ref{rp:weights}.
Consequently
\[
        cL-O(1)\le B(x_j)\le I_{k_L}(T)+C(J+1)+o(L)
                        \le aT+C(J+1)+o(L).
\]
The constant $C$ is independent of $\varepsilon$. Dividing by
$L$ and then letting $\varepsilon\downarrow0$ proves $a>0$.

Take a maximizing $g$ and call the domain whose boundary
contains its image $G$, interchanging the domains and replacing
$F$ by $h$ if necessary. The map $g$ is nonconstant. By the
definition of $a$ and \eqref{tr:max},
\begin{equation}\label{tr:maxline}
                  A_g(x)=ax+o(x)\qquad(x\to+\infty).
\end{equation}
On $0\le x\le C L$ the remainder is $o(L)$ uniformly for
each fixed $C$.

By translating the parameter through a fixed real number
we may assume $g'(0)\ne0$. This preserves \eqref{tr:maxline}
after subtracting a constant from the primitive.
Take $p=g(0)$ and choose $P$ as in Lemma~\ref{tr:strip},
so that $P(0)=L_G(p)^*$. Write $D_L=S_L-R_L$.

\smallskip\noindent
\emph{Two paths in a triangle.}
Fix $0<\omega<1/2$ and set
\[
            T=\frac{(1-\omega)L}{1+a},\qquad q=1-T/L.
\]
The diagonal and the upper side of the triangle $0\le x\le y\le T$
under $(x,y)\mapsto g(x)+e^{y-L}P(x)$ are parametrized by
\[
 H_+(\zeta)=g(\zeta)+e^{\zeta-L}P(\zeta),\qquad
 H_-(\zeta)=g(\zeta)+e^{T-L}P(\zeta).
\]
On every fixed choice of margins as in Lemma~\ref{tr:strip}
their depths are comparable, respectively, to
$e^{x-L+A_g(\zeta)}$ and $e^{T-L+A_g(\zeta)}$.
Indeed the first linear term contains the additional factor
$\cos(\im\zeta)$, and the Taylor remainders for the normalized
defining function are $O(|H_\pm-g|^{1+\alpha})$.
Both displacements are at most $e^{-\omega L+o(L)}$ by
\eqref{tr:maxline} and bounded vertical increments.
At the common endpoint $H_+(T)=H_-(T)$ the depth is
$e^{-\omega L+o(L)}$. Their starting points are $z_L,z_{qL}$.

Put $k_\pm=h\circ H_\pm$, $I_\pm=I_{k_\pm}(T)$,
$S_*=-\log\delta_D(k_+(T))$. The depth powers give the
hypotheses of Lemma~\ref{tr:strip} and
$S_*\le C_1\omega L+o(L)$ with $C_1$ independent of
$\omega$. All translates of $H_\pm$ have limits of zero
trace by closure of $\mathcal B$. The same therefore holds
for $k_\pm$ by Proposition~\ref{tr:pair}, including constant
limits. Equations \eqref{tr:sharp} and \eqref{tr:max} yield
\begin{equation}\label{tr:both}
 \begin{split}
 S_L&\le S_*+T+I_++o(L)
            \le C_1\omega L+(1-\omega)L+o(L),\\
 S_{qL}&\le S_*+T+I_-+o(L).
 \end{split}
\end{equation}
Letting $\omega$ decrease to zero proves the first assertion
of \eqref{tr:rates2}. Also
\begin{equation}\label{tr:diff}
                      I_+-I_-=R_L-R_{qL}+o(L).
\end{equation}
To see this cover $[0,T]$ by $O(1+L)$ intervals of fixed
small length. On fixed parameter discs about them,
$H_+$ and $H_-$ differ by $O(e^{-\omega L/2})$.
Apply the two-map comparison in Lemma~\ref{transport}, with the
depth convention above. The increments of $b\circ H_\pm$
plus those of the corresponding local primitives differ by
$o(1)$ uniformly per interval. They agree with the
corresponding strip expressions up to $o(1)$ by the local
comparison in Lemma~\ref{tr:strip}. Summation cancels the
terminal values of $b$ and gives \eqref{tr:diff}.

\smallskip\noindent
\emph{Moving the diagonal.}
For each fixed $\omega$ and all sufficiently large $L$,
\begin{equation}\label{tr:strict}
                           S_L>T+I_+ .
\end{equation}
Otherwise on a sequence take the first $t_*\in(0,T]$ with
$t_*+I_{k_+}(t_*)=S_L$, using $S_L>0$ for large $L$.
Take $P_{k_+}$ and $A$ as in Lemma~\ref{tr:strip} on
the full interval. Choose $0<\epsilon<\omega/2$ sufficiently
small in terms of the two depth powers. Put
\[
       \widetilde k(\zeta)=k_+(\zeta)+
                       e^{\zeta-S_L-\epsilon L}P_{k_+}(\zeta)
\]
on the shortened interval. For $0\le x\le t_*$ we have
$x+I_{k_+}(x)\le S_L$. On each fixed enlargement of this
shorter interval $x+A(\zeta)\le S_L+o(L)$ by the bound
on increments. Hence $\widetilde k-k_+$ is exponentially
small and Taylor's formula gives
\[
       \delta_D(\widetilde k(\zeta))\asymp
          d_{k_+}(\zeta)+e^{x-S_L-\epsilon L+A(\zeta)} .
\]
The linear term contains a real factor bounded below by
$\tfrac12\cos h_0$ for large $L$. Thus $\widetilde k$
takes values in $D$ and satisfies the depth assumptions of
Lemma~\ref{tr:strip}. At zero its displacement has size
$O(e^{-\epsilon L}d_{k_+}(0))$, while at $t_*$ the new depth
is at least $e^{-\epsilon L+o(L)}$.

Consequently $j=F\circ\widetilde k$ also satisfies those depth
assumptions. All limits of translates of $\widetilde k$ have
zero trace since the displacement tends to zero on every
fixed choice of margins. Hence all limits of translates of
$j$ have zero trace by Proposition~\ref{tr:pair}. At zero its
depth is $e^{-L+o(L)}$ by logarithmic depth comparison on a
ball about $k_+(0)$ and the identity $F(k_+(0))=z_L$.
At $t_*$ it is at least $e^{-\omega L/2+o(L)}$ by the choice
of $\epsilon$. Apply \eqref{tr:sharp} and \eqref{tr:max}
to $j$ to obtain
\[
 (1-\omega/2)L\le (1+a)t_*+o(L)\le(1-\omega)L+o(L),
\]
a contradiction. This proves \eqref{tr:strict}.

Subtract the second inequality of \eqref{tr:both} from
\eqref{tr:strict} and use \eqref{tr:diff} to get
\[
                D_L\ge D_{qL}-C_1\omega L-o(L).
\]
For $l=\liminf D_L/L$, finite by the logarithmic bounds,
we obtain $(1-q)l\ge-C_1\omega$. Since
$1-q=(1-\omega)/(1+a)$, letting $\omega\downarrow0$
gives $l\ge0$. The second assertion follows since
$\log U_G(z_L)=-L+D_L+o(1)$ and $U_G\le C$.

\end{proof}

\bigskip
\part{Transverse lines}

\section{Transverse estimates in a chart along a boundary disc}
\label{fm:sec}

We specialize the estimates of Section~\ref{lowertrace} to a
regular disc in the boundary. The gain comes from the vanishing
of both the height and its transverse derivative along this disc.
We shall apply the result to the disc of
Proposition~\ref{tr:rates}. Put $B_*=\alpha(1+\alpha)/2$.

Take a chart \eqref{trace:chart} satisfying
\[
  \Phi(z,w)=f(z)+P(z)w,\qquad
  f(z)\in\partial G,\qquad L_G(f(z))P(z)>0 .
\]
Then the graph $\re w=r(z,S)$, $S=\im w$, satisfies
$r(z,0)=r_S(z,0)=0$ since $iP(z)$ is real tangent.
We keep the notation of Section~\ref{lowertrace}, in particular
\[
 \begin{gathered}
 w=\mathcal E c_z(x+iy),\qquad c_z(x)=r(z,-x)-ix,\qquad
 d=\delta_G\circ\Phi,\quad v=\delta_D\circ h\circ\Phi,\\
 N=L_D\circ h\circ\Phi,\qquad \Pi=I-N^*N,\qquad
 Y=(\Phi^{-1}\circ F)'\circ h\circ\Phi,\\
 \ell=-2r_z/(1+i r_S),\quad \widehat\ell=\mathcal E[\ell(z,-\cdot)],
 \quad E_1=\partial_{\bar w}\widehat\ell,\quad J=|E_1|V .
 \end{gathered}
\]
Denote the rows of $Y$ by $Y_1,Y_2$. The velocity $V$ is measured
in the original domain $G$. On smaller boxes it is comparable
with the velocity in the chart since all discs stay in the chart
on a uniform smaller parameter disc, by Cauchy's estimate.
For a compact subdisc $K_0$, fix $A>1$ and let
\[
 \|H\|_{R,s;z}^2=
 \frac1{Rs}\int_{-AR}^{AR}\int_{s/A}^{As}|H|^2\,dy\,dx,\qquad
 \|H\|_{R,s}^2=\int_{K_0}\|H\|_{R,s;z}^2\,dA_z .
\]
Functions of $z,w$ are evaluated at $w=\mathcal E c_z(x+iy)$.
Constants may depend on $A$ and on the chosen subdisc.

\begin{proposition}\label{fm:bounds}
Write $D_R=R^{1+\alpha}$. For $0<s\le R$ and all small $R$,
\begin{align}
 \int_{K_0}\sup_{|S|\le AR}|\ell(z,S)|^2\,dA_z
                +\|\widehat\ell\|_{R,s}^2 &\le C D_R^2,
                    \label{fm:ell}\\
 \|\nabla_w\widehat\ell\|_{R,s}^2+\|J\|_{R,s}^2
                         &\le C D_R s^{\alpha-1},
                    \label{fm:large}\\
 \|J\|_{R,s}^2 &\le C_\eps s^{\alpha-\eps}
                     \quad (s\le D_R).
                    \label{fm:small}
\end{align}
On the same layers, pointwise,
\begin{equation}\label{fm:Y}
 v|Y_2|\le C_\eps R^{-\eps}(s+D_R) .
\end{equation}
All these assertions hold for every $\eps>0$.
\end{proposition}

\begin{proof}
The hypotheses of Lemma~\ref{lhenergy} hold at scale $R$ by Taylor's
formula in $S$. Pseudoconvexity in this chart suffices for
the Levi inequality, as is seen by changing coordinates on the
smooth approximating levels in Lemma~\ref{lhflux}. Thus on each fixed
enlargement in $S$, with $\Delta_h$ denoting a translation
difference in $S$,
\[
 \int|\ell|^2\,dA_z\,dS\le CR D_R^2,\qquad
 \int|\Delta_h\ell|^2\,dA_z\,dS\le CR D_R |h|^{1+\alpha}
                         \quad (|h|\le C_A R).
\]
For the first term in \eqref{fm:ell} apply the dyadic
estimate \eqref{movvalue} to $r$ with $\rho=R$ and $D=D_R$.
Indeed its proof uses only the preceding two integral
inequalities. This gives the bound $C D_R$ for the $L^2_z$
norm of the supremum. The extension has bounded kernel mass in
absolute value. This proves \eqref{fm:ell} on a fixed
enlargement. Differentiated kernels annihilate constants, so
\[
 |\nabla_w\widehat\ell|^2\le C s^{-3}\int_{|h|\le As}
                 |\ell(z,-x+h)-\ell(z,-x)|^2\,dh .
\]
The difference estimate and boundedness of $V$ give
\eqref{fm:large}. The estimate \eqref{lh:local} applies directly to the present
chart, since $r(z,0)=r_S(z,0)=0$. This gives \eqref{fm:small}.

For \eqref{fm:Y} take a holomorphic disc in $G$ centred in
the indicated layer. Write $(Z,H)$ for its coordinates on a
uniform smaller parameter disc. There
\[
  |\re H-r(Z,\im H)|\le D_s'=Cs(1+|\log s|)^M
\]
by the depth estimate in the proof of Proposition~\ref{lhglobal}.
Shrink the chart so that $|r_S|\le1/4$. We have $|H(0)|\le CR$
and $|r(Z,\im H(0))|\le C D_R$. Thus
\[
 |\re(H-H(0))|\le C(D_s'+D_R)+\tfrac14|H-H(0)|.
\]
Applying \eqref{lh:square} on this fixed disc gives
$|H'(0)|\le C(D_s'+D_R)\le C_\eps R^{-\eps}(s+D_R)$.
For $s\ge D_R$ use $|\log s|\le(1+\alpha)|\log R|$.
For $s<D_R$ use the monotonicity of $s(1+|\log s|)^M$
for small $s$. Apply this bound to the images under $F$
of affine discs of radius $cv$ centred at $h(\Phi(z,w))$
to obtain \eqref{fm:Y}.
\end{proof}

\begin{corollary}\label{fm:ae}
For each $\eps>0$ there is $\theta>0$ such that
\begin{equation}\label{fm:sum}
 \sum_{j\ge0}2^{j\theta}\|J\|_{R,2^{-j}R}
              \le C_\eps R^{B_*-\eps}.
\end{equation}
For almost every $z$, all $\eps>0$ and $0<s\le R$,
\[
 \|J\|_{R,s;z}\le C_{z,\eps}s^{-\eps}
               \min\{D_R^{1/2}s^{(\alpha-1)/2},s^{\alpha/2}\}.
\]
\end{corollary}

\begin{proof}
Use \eqref{fm:large} for $s\ge D_R$ and \eqref{fm:small}
for $s<D_R$. With a loss $s^{-\eps'}$ in the norms, the two
geometric sums cost at most
$C R^\theta D_R^{\alpha/2-\theta-\eps'}$ if
$\theta+\eps'<\alpha/2$. Choose
$\alpha\theta+(1+\alpha)\eps'<\eps$. For the line estimate
apply Chebyshev's inequality at $R=2^{-n}$ and $s=2^{-j}R$
with an additional loss $s^{-\eps/2}$ and $\eps'<\eps/2$.
The exceptional measures are summable in $n,j$. Take a
countable sequence of losses and use fixed enlargements,
rounding $R$ up and $s$ down to dyadic scales.
\end{proof}

Proposition~\ref{fm:trace} applies to the present chart with
$U=d e^{-b}/v$ and $T=e^{-b}\widehat L Y$. In particular the
rows $K^\circ=g(\widehat\ell,1)Y$, $K=\widehat L_2 K^\circ$ and
$\mathcal R=g\mathcal R_h$ have angular limits almost everywhere
on almost every line. The square bounds in \eqref{trace:heights}
give $L^1$ convergence of the horizontal restrictions of
$K^\circ,K$ to these limits along the selected heights, by
uniform integrability. This gives no trace at the prescribed
point $x=0$ by itself.

\section{A projective row adapted to the inverse map on a line}
\label{lf:sec}

In the last determinant estimate we must measure the error of
the conormal in terms of the distance of the inverse image to
$\partial D$. We therefore refine the direction of the row in
Lemma~\ref{rp:factor}. Multiplication by a nonzero scalar does
not affect its kernel.

Fix $z$ in the chart of Section~\ref{fm:sec}. All derivatives
on the line are in the complex variable $w$. Throughout this section
write $h(z,w)$ for $h(\Phi(z,w))$ and use ambient coordinates
for the differential of $F$. Put
\[
  s=\delta_G(\Phi(z,w)),\qquad v=\delta_D(h(z,w)).
\]
Write
$\Pi_A=I-A^*A/|A|^2$ for the orthogonal projection onto the
kernel of a nonzero row $A$. We use $N=L_D\circ h$,
$Y=F'\circ h$, $R_0=g\mathcal R_h$ as in Lemma~\ref{rp:factor}, and
$U=se^{-b}/v\le C$. Thus $|g|\asymp e^{-b}$.
As in Section~\ref{te:section} for some $\eta,M>0$ and $L=1+|\log s|$,
\begin{equation}\label{lf:depth}
 c s^M\le v\le Cs^\eta,\qquad
 C^{-1}L^{-C}\le v(z,u)/v\le CL^C\quad (|u-w|<c_0s).
\end{equation}
We allow the exponents on logarithms to increase. All statements
are local on a smaller box with uniform constants.

\begin{proposition}\label{lf:main}
For every sufficiently small $\eps>0$, one can
choose a smooth row $R$ on each line and a scalar $c$ such that
for some $\gamma>0$
\begin{align}
 &R=ge^bN+O(s^\gamma),\quad |R|\asymp1,\quad
     s|c|\le Cs^\gamma,\label{lf:basic}\\
 &\|\Pi_R-\Pi_N\|\le C_\eps s^{-\eps}v^\sigma,\qquad
      s|Rh_w|\le C_\eps s^{-\eps}v,\notag\\
 &v\|Y\Pi_R\|/V+s|\partial_{\bar w}R-cR|
                 \le C_\eps s^{-\eps}v^\sigma .\label{lf:sharp}
\end{align}
In particular
\begin{equation}\label{lf:scaled}
      |g|^{1-\sigma}\|Y\Pi_R\|
          \le C_\eps U^\beta s^{-\beta-\eps}.
\end{equation}
\end{proposition}

\begin{proof}
Fix $0<\tau<\min\{\eps/10,\eta\sigma/10,\gamma_0/4\}$,
where $\gamma_0$ is the exponent of Lemma~\ref{rp:factor}.
We first construct a holomorphic direction on a parameter
disc of radius comparable to $s^\tau$. In this construction
the centre and its depth $s$ are fixed. Use
\[
 f(\lambda)=h(z,w+c_0s\lambda)=(Z(\lambda),H(\lambda)),
 \qquad |\lambda|<1 .
\]
By boundedness of $h$ and Cauchy's estimate, after decreasing
$c_0$ all these values lie in one unitary chart in which
$D$ lies above $\re H=r(Z,\im H)$ and the second component
of $L_D$ has modulus bounded below. Put
\[
 D_0=Cv L^C,\qquad
 A_s=\max_{1\le j\le n} |f_j|s^{j\tau},\qquad
 f(\lambda)=f(0)+\sum_{j\ge1} f_j\lambda^j ,
\]
where $n\tau>M+1$ and the constant and power in $D_0$ are
chosen large enough for the depth estimate \eqref{lf:depth}.
The graph errors of $f$ are at most $D_0$. On fixed compact
sets in the $\zeta$ plane the Taylor series of $f(s^\tau\zeta)$
after degree $n$ has remainder $O(s^{(n+1)\tau})=o(v)$.

We claim that on $|\lambda|<c_1s^\tau$ there is a bounded
holomorphic row $A^\circ$, with second component one in the
chosen coordinates, satisfying
\begin{equation}\label{lf:local}
 |A^\circ f'|\le C D_0 s^{-\tau},\qquad
 \|\Pi_{A^\circ}-\Pi_{L_D(f)}\|\le C L^C v^\sigma .
\end{equation}
All constants may depend on $\tau$. If $A_s\le v^\beta$ take
the row $L_D(f(0))$ divided by its second component. The
displacement on $|\lambda|\le 2s^\tau$ is $O(v^\beta)$,
so the conormal varies by $O(v^\sigma)$. Taylor's inequality
for a normalized defining function gives
$|\re(L_D(f(0))(f-f(0)))|\le C D_0$. The harmonic gradient
estimate, followed by this constant division, gives the first
bound in \eqref{lf:local}.

Suppose $A_s>v^\beta$. Since $D_0/A_s\le C L^C v^\sigma=o(1)$,
Lemma~\ref{lh:projection} applies with $t=s$ and $d_*=D_0$.
It supplies a holomorphic graph $p$ on $|z-Z(0)|<cA_s$ with
$|p'|\le C$ and
\begin{equation}\label{lf:graph}
 |\re p(z)-r(z,\im p(z))|\le C D_0 .
\end{equation}
For a uniform $c_1>0$, $|\lambda|\le2c_1s^\tau$
projects into the concentric quarter disc. On this parameter
disc $|H-p(Z)|\le C D_0$, so Cauchy's estimate gives the
first bound in \eqref{lf:local} for $A^\circ=(-p'(Z),1)$.

For the other bound fix a lift on the parameter disc and
take a projected disc of radius $\rho=c v^\beta$ about
its image, with $c$ small since $A_s>v^\beta$.
Every point on the mean graph over this disc is within
$O(\rho+D_0)=O(\rho)$ of the lift by the slope bound.
Taylor's inequality applied to a normalized defining function
at the lift, together with \eqref{lf:graph} gives
\[
     \left|\re\left(L_D(f)\binom{z-Z}{p(z)-H}\right)\right|
                    \le C(D_0+\rho^{1+\alpha}).
\]
The real part on the left is harmonic in $z$ with the lift
held fixed. The gradient estimate at $Z$ gives
$|L_D(f)(1,p'(Z))^{\rm t}|\le C(D_0/\rho+\rho^\alpha)$,
which proves the second bound in \eqref{lf:local}.

Cover the smaller transverse box by discs of radii
$c_2s^{1+\tau}$ with bounded overlap and a smooth partition
$\chi_i$ whose first derivatives are $O(s^{-1-\tau})$.
For instance divide each dyadic depth layer into squares on
this scale, using slightly enlarged squares and normalizing
smooth bumps. Choose $c_2$ small so each enlarged disc lies
with margin in the preceding construction. Write $A_i^\circ$
for the local rows in the original coordinates. By
\eqref{lf:local} and logarithmic comparison of depths, the
triangle inequality through $\Pi_N$ gives on overlaps
\begin{equation}\label{lf:over}
 \|\Pi_{A_i^\circ}-\Pi_{A_j^\circ}\|
             \le C L^C v^\sigma.
\end{equation}

\smallskip\noindent
\emph{A row on the transverse box.} Normalize by a common column. Put
\[
 B_0=R_0^*/|R_0|^2,\quad
 S_i=A_i^\circ/(A_i^\circ B_0),\quad R=\sum_i\chi_i S_i .
\]
By \eqref{lf:local} and \eqref{rp:line}, the kernels of $A_i^\circ$
and $R_0$ have projections differing by $O(s^{\gamma_0}+L^Cv^\sigma)$.
Thus $|A_i^\circ B_0|\ge c_3|A_i^\circ|$. For any two of the rows
$S_i,S_j,R_0$ write the first as $S=\lambda S'+E$ with
$E=S\Pi_{S'}$. Since $SB_0=S'B_0=1$, we have $1-\lambda=EB_0$.
Consequently $|S-S'|\le C\|\Pi_S-\Pi_{S'}\|$ and
\[
 |S_i-R_0|\le C(s^{\gamma_0}+L^Cv^\sigma),\qquad
 |S_i-S_j|\le C L^C v^\sigma
\]
on the respective overlaps. Holomorphy of $A_i^\circ$ gives
$\partial_{\bar w}S_i=c_i S_i$, where
\[
 c_i=-S_i\partial_{\bar w}B_0
    =(\partial_{\bar w}R_0)B_0-(S_i-R_0)\partial_{\bar w}B_0 .
\]
By \eqref{rp:line} and \eqref{lf:depth} we have
$|c_i|\le Cs^{-1+\gamma}$ for some $\gamma>0$.
With $c=\sum_i\chi_i c_i$,
\[
 \partial_{\bar w}R-cR
   =\sum_i(\partial_{\bar w}\chi_i)(S_i-R)
                          +\sum_i\chi_i c_i(S_i-R).
\]
By \eqref{lf:over}, $R-S_i=O(L^Cv^\sigma)$ on each
disc, which also gives $\|\Pi_R-\Pi_N\|\le CL^C v^\sigma$.
The bound for $\partial_{\bar w}R-cR$ follows on absorbing $L^Cs^{-\tau}$
in $C_\eps s^{-\eps}$, since $L^C v^\sigma s^{-\tau}$
is bounded by a positive power of $s$.
The estimate of $Rh_w$ follows from \eqref{lf:local} by linearity
and the scaling of the parameter. For $Y\Pi_R$, affine discs of
radius $cv^\beta$ in $\ker N$ lie in $D$ by Taylor's inequality,
so $\|Y\Pi_N\|\le CVv^{-\beta}$ by the definition of $V$.
Combine this with $v\|Y\|\le CV$ and the bound on $\Pi_R-\Pi_N$.
These estimates persist for the chart matrix $Y$ of
Section~\ref{fm:sec}, by multiplication on the left by the
bounded inverse chart differential.
Thus \eqref{lf:basic}--\eqref{lf:sharp} hold. Finally
\eqref{lf:scaled} follows from $|g|\asymp Uv/s$ and
$\beta+\sigma=1$.
\end{proof}

\subsection*{The logarithm of the factor on a line}

\begin{lemma}\label{lf:outer}
On a smaller simply connected line box $\Omega$ the harmonic
function $H=-\log|g|$, pulled back by any Riemann map of
$\D$ onto $\Omega$, is the Poisson extension of $L^2$ data.
Consequently, for every real $\theta$ and a fixed branch
of $\log g$ there exist bounded holomorphic functions $a_n$
on $\Omega$ such that
\[
 |a_n|\le |g|^\theta,\qquad a_n\longrightarrow g^\theta
                     \quad\text{locally uniformly in }\Omega.
\]
\end{lemma}

\begin{proof}
On the fixed line put $k(w)=h(z,w)$ and $H=-\log|g|$. By Lemma~\ref{rp:factor}, $H=b+O(1)$. Take a Riemann map onto
a smaller simply connected box and let $E$ be the image of a
concentric subdisc of radius less than one. Let $J$ be harmonic
on $E$ with boundary values $H^2$. We prove
\[
                  0\le J-H^2\le C
\]
independently of the radius. The lower bound is subharmonicity.

For $p\in E$ let $V$ be the component containing $p$ of
$\{|k-k(p)|<r_0\}\cap E$, with the same $r_0$ as in Lemma~\ref{rp:harmonic}.
Use $e=L_D(k(p))^*$, $T=\mathcal R_h$ and form
\[
  L_p(w)=\log(T(w)e)
      -\frac1\pi\int_V\frac{\partial_{\bar\zeta}\log(T(\zeta)e)}
                                   {w-\zeta}\,dA_\zeta .
\]
The logarithm has its argument in $(-\pi/2,\pi/2)$.
The potential bound in the proof of Lemma~\ref{rp:factor} is uniform on the
line box, hence also on $V$. Thus $L_p$ is holomorphic on $V$,
continuous on its closure, and
$|\re L_p-H|+|\im L_p|\le C$. In particular
\[
       (H-H(p))^2\le 2\re\big((L_p-L_p(p))^2\big)+C_0.
\]
Choose $K$ so that $Kr_0^2>C_0$ and maximize
$M=J-H^2+K|k|^2$ on $\overline E$. A boundary maximum is bounded.
If a maximum occurs at an interior $p$, consider on $V$ the harmonic
function
\[
 \begin{split}
 J-2H(p)H+H(p)^2
    +K\big(|k|^2-|k-k(p)|^2\big)
           -2\re\big((L_p-L_p(p))^2\big).
 \end{split}
\]
It equals $M(p)$ at $p$ and is bounded above by
$M+C_0-K|k-k(p)|^2$. On $\partial V\cap E$ this is strictly less
than $M(p)$, and on the rest it is at most $K\sup_D|x|^2+C_0$.
The maximum principle proves the claim.

Evaluate at the image of zero. The circular square means of the
pullback of $H$ are uniformly bounded. A weakly convergent
subsequence in $L^2$ and the Poisson formula identify this pullback with
the Poisson integral of its boundary values. For real $\theta$,
truncate the boundary data of $-\theta H$ from above at $n$.
Their Poisson integrals are at most both $n$ and $-\theta H$.
They converge locally uniformly with their derivatives. Choose
harmonic conjugates matching $\im(\theta\log g)$ at the centre.
Exponentiation gives bounded holomorphic $a_n$ with
$|a_n|\le |g|^\theta$ and $a_n\to g^\theta$ locally uniformly.
\end{proof}

\section{The corrected distance on a transverse line}\label{fh:sec}
On a fixed transverse line of the chart $\Phi$ write
$w=W_z(\zeta)$ for the local conformal coordinate of Section~\ref{angles},
with $W_z(0)=0$ and $iW_z'(0)=1$. Here we use
$\zeta=x+iy$ in the upper half-plane and the domain is on the
inner side of the arc. The normalization is possible by a real
translation and positive dilation since $r_S(z,0)=0$. These
charts are uniformly bi-Lipschitz on smaller neighbourhoods by the
construction there. Thus $d\asymp y$. Suppress the compositions
and write
\[
 V_0=v e^b,\qquad U=d/V_0,\qquad
 \Lambda(t)=1+|\log t|.
\]

\begin{lemma}\label{fh:local}
Fix $A>1$ and $0<p\le1$. Uniformly for $0<s\le R$ and small $R$,
\begin{align}
  U(x+iy)&\le C\Lambda(R)^C U(iR)
            && (|x|\le AR,\ 0<y\le AR),\label{fh:hopf}\\
  \int_{-AR}^{AR}\int_{s/A}^{As} V_0(x+iy)^p\,dy\,dx
            &\le C_p R s V_0(iR)^p .\label{fh:layer}
\end{align}
The constants may depend on $A$. In either formula one may use
the point $f(z)+R L_G(f(z))^*$ in place of the centre on the
right at the cost of a factor $C\Lambda(R)^C$. The same
estimates then hold in the coordinates $w=\mathcal E c_z(x+iy)$
used for the transverse errors.
\end{lemma}

\begin{proof}
The local radius construction of Section~\ref{te:section} for $h$ gives on
a ball of radius $c d$ a positive plurisuperharmonic function
equal to $V_0(1+O(d^\kappa))$ for some $\kappa>0$. We can use
the smooth weight since the smoothing changes it by a power
error. Pull back to the transverse line and its conformal
coordinate. For sufficiently small fixed $a>0$, write
$\mathcal M_\tau$ for circular averaging at a point $x+iy$
with radius $\tau y$. We obtain
\begin{equation}\label{fh:avg}
           \mathcal M_\tau V_0\le (1+C y^\kappa)V_0
                                  \qquad(0<\tau\le a).
\end{equation}
We also use the logarithmic comparison of depths in Section~\ref{te:section}, and $|\nabla b|\le C/d$. On any fixed enlargement
of a box $|x|\le A'R$, $c'R\le y\le C'R$ with positive
lower height, $V_0/V_0(iR)$ and its reciprocal are at most
$C\Lambda(R)^C$. Indeed a bounded chain of balls of radii
comparable to $R$ suffices. The same applies to the change
of central point in the statement, since both points are
within $O(R)$ of $f(z)$ at depths comparable to $R$ and
can be joined in a graph chart by such a chain.

\smallskip\noindent
\emph{The local lower bound.}
For a fixed $0<\tau<\min(a,1/8)$ put $u=1+\tau\sin\theta$.
Choose $0<\lambda<\min(1,\kappa)$ and $k=c_A/R$ with $c_A$ small.
Let $\phi(x)=\cos(kx)$ for $|kx|\le\pi/2$ and $\phi(x)=0$
elsewhere. For $0<y\le 2AR$ use
\[
             B(x,y)=\phi(x)(y/R)(1+(y/R)^\lambda),
\]
continuing the same formula one averaging step above $2AR$.
Where $\phi>0$, pairing $\theta$ with $\pi-\theta$ gives
\[
 \mathcal M_\tau B\ge
 \phi(x)(1-C k^2y^2)(y/R)
         \big(1+(y/R)^\lambda\av_\theta u^{1+\lambda}\big).
\]
Indeed truncation can only increase the displaced cosine on
these circles. As $\av_\theta u^{1+\lambda}>1$, a sufficiently
small $c_A$ gives
$\mathcal M_\tau B\ge(1+c(y/R)^\lambda)B$.
On $2AR\le y\le(1+\tau)2AR$ the logarithmic comparison gives
$V_0\ge mB$ with $m=c_1\Lambda(R)^{-C_1}V_0(iR)$.
A negative minimum of $V_0-mB$ below this band would be attained
in the interior, since $B$ vanishes on the sides and at the bottom.
Comparison with the circle average at this minimum would give
\[
           cm(y/R)^\lambda B\le C y^\kappa V_0
                                      \le Cm y^\kappa B ,
\]
which is impossible for small $R$. Hence $V_0\ge mB$.
On $|x|\le AR$ we have $\phi\ge1/2$, proving \eqref{fh:hopf}.

\smallskip\noindent
\emph{The integral over a layer.}
We prove \eqref{fh:layer} for $p=1$. The other cases follow
by Jensen's inequality. First,
\[
 \int_{|x|\le CR,\,cR\le y\le C R}V_0\,dx\,dy
              \le C'R^2 V_0(iR)
\]
for each fixed $0<c<1<C$. Indeed \eqref{fh:avg} integrated
in the radius gives the same estimate on a small disc about
$iR$. More generally any point in the indicated rectangle
controls the average on a disc of radius $c'R$ about it.
Join $iR$ to any point of the rectangle by a bounded chain
of discs of radius $c'R/4$ at steps of at most this radius.
Every point in one disc controls the average on the next,
so integration and a finite covering give the assertion.

With respect to $d\nu=dx\,dy/y^2$ the adjoint of the circular
average $\mathcal M_\tau$ in \eqref{fh:avg} is
\[
  \mathcal M_\tau^*T(x,y)=\av_\theta u
           T(x-\tau y\cos\theta/u,y/u).
\]
This follows by changing variables for each $\theta$.
For $0<b<R/2$ use the test
\[
 T(x,y)=\phi(x)h_b(y)\chi_{\{y<R\}},\qquad
 h_b(y)=[y-b+R^{-\lambda}(y^{1+\lambda}-b^{1+\lambda})]_+.
\]

Write $D_T=\mathcal M_\tau^*T-(1+C y^\kappa)T$. We claim
$D_T\ge0$ for $y<(1-\tau)R$. Where $T$ vanishes this is
immediate. Elsewhere, pairing $\theta$ with $\pi-\theta$
and using that truncation of the cosine can only increase
the shifted values in question gives
\[
 \mathcal M_\tau^* T
   \ge\phi(x)(1-C'k^2y^2)\av_\theta u h_b(y/u).
\]
For $y\ge b$ the last average is at least
\[
 h_b(y)+(\av_\theta u^{-\lambda}-1)y(y/R)^\lambda .
\]
The coefficient is positive by strict convexity. Since
$h_b(y)\le2y$, this proves the claim upon choosing $c_A$
small and then $R$ small. Moreover, on $|x|\le AR$ and
$(1-\tau/4)b<y<b$, we have $D_T\ge c y$. To see this,
restrict to $u\le1-\tau/2$, when $u h_b(y/u)\ge y-bu\ge b\tau/4$,
and use $\phi(x-\tau y\cos\theta/u)\ge1/2$ there.

By \eqref{fh:avg}, $\int V_0 D_T\,d\nu\le0$. The negative
part of $D_T$ is bounded by $C y$ and supported in
$|x|\le C_A R$, $(1-\tau)R\le y\le R$. Consequently
\[
  \int_{|x|\le AR,\,(1-\tau/4)b<y<b} V_0\,\frac{dx\,dy}{y}
       \le \frac C R
       \int_{|x|\le C_A R,\,(1-\tau)R\le y\le R}
                     V_0\,dx\,dy \le C' R V_0(iR).
\]
For $As<R/4$ finitely many such bands with $b\asymp s$
cover the required layer. For $As\ge R/4$ the first
rectangle estimate applies. This proves \eqref{fh:layer}.

The change between the two systems of coordinates is uniformly
bi-Lipschitz, preserves the origin and carries the bottom into
the bottom. Thus boxes and layers are contained in fixed
enlargements of the corresponding sets in the other coordinates,
and the area distortion is bounded. This proves the last assertion.
\end{proof}

\section{Two estimates for reflection}\label{fg:sec}

We give the local Cauchy estimates used first for each
transverse line and later for an average in the tangential
variable. Write $\zeta=x+iy$ and put
\[
 Q_r=\{|x|<r,\ 0<y<r\},\qquad
 [H]_{r,t}^2=\frac1{rt}\int_{-r}^r\int_{t/2}^t
                      |H(x+iy)|^2\,dy\,dx .
\]
For a function $q$ above the interval and $0<\theta<1$ set
\[
 M_\theta(q;r)=\sum_{j\ge0}2^{j\theta}[q]_{r,2^{-j}r},
 \qquad
 H_r(F;y)=\left(\frac1r\int_{-r}^r|F(x+iy)|^2\,dx\right)^{1/2}.
\]
For a two-sided function include the sum for its reflection
from below as well. If a function $f$ on the two-sided square
$|x|,|y|<r$ satisfies $|y f|\le |q|$, then
\begin{equation}\label{fg:L1}
 \int |f|\,dA\le C r M_\theta(q;r).
\end{equation}
Here and below an upper-side function can be extended by zero.
Denote by $P$ the Cauchy integral of $f$ restricted to this
square, with kernel $1/(\pi\zeta)$. We have
\begin{equation}\label{fg:young}
 \frac1{\sqrt r}\|P(\cdot+iy)\|_{L^2(\R)}
      \le C M_\theta(q;r),\qquad
 \frac1{\sqrt r}\|P(\cdot+iy)-P(\cdot-iy)\|_{L^2(\R)}
      \le C(y/r)^\theta M_\theta(q;r)
\end{equation}
for $0<y\le r$. The first estimate holds also below the real
line and for the $L^2$ limit at zero.

To prove this, the horizontal convolution with
$1/(\pi(x+i u))$ has $L^2$ operator norm at most $2$ for
$u\ne0$. Indeed for $u>0$ use
\[
 (x+i u)^{-1}=-i\int_0^\infty e^{-u\xi}e^{i x\xi}\,d\xi
\]
and Plancherel, with the conjugate formula for $u<0$.
For a source layer of height $|b|\asymp t$, $t/2<|b|\le t$,
the difference of the two operators at $u=y-b,-y-b$ has norm
$\le C\min(1,y/t)$. When $y<t/4$ this follows by differentiating
the multipliers, whose derivatives have supremum $O(1/t)$.
On the positive layer,
\[
 \int_{t/2}^t\|f(\cdot+i b)\|_2\,db
                       \le C\sqrt r\,[q]_{r,t}.
\]
The negative layer has the same bound with reflected data.
These estimates prove \eqref{fg:young} by summation and
\eqref{fg:L1} follows by Cauchy--Schwarz in $x$.
They also justify the $L^2$ limits at the real axis by
dominated convergence of the operators applied to each fixed
horizontal slice. The horizontal formulas agree almost
everywhere with the planar integral by local integrability
of the kernel and Fubini. Whenever the function represented
is smooth on each side, horizontal norm bounds extend to
every nonzero height by continuity.

\smallskip\noindent
\emph{Two reflections.}
Let $F_0$ be locally integrable across the real interval with
$\bar\partial F_0=f$ in distributions for a locally integrable
function $f$ satisfying
\[
              M_\theta(|y|f;r)\le C r^p,\qquad 0<p<2 .
\]
Apply the Cauchy integral to a compactly supported cutoff
times $F_0$, the cutoff being one near zero. On $|\zeta|<2r$
write
\begin{equation}\label{fg:aff}
 F_0=P_r+A_r+D_r\zeta+O(r^p),
\end{equation}
where $P_r$ is the Cauchy integral of $f$ in the two-sided
square of radius $8r$ and $A_r,D_r$ are the constant and
linear coefficients of the remaining holomorphic part.
Indeed its second derivative is bounded there by
\[
 C+C\sum_{b\ge 8r} b^{-3}b^{1+p}\le C' r^{p-2},
\]
using \eqref{fg:L1} on dyadic annuli up to a fixed radius.
The contribution from derivatives of the cutoff is bounded.
In particular the remainder in \eqref{fg:aff} has gradient
$O(r^{p-1})$. Moreover
\begin{equation}\label{fg:coeff}
 A_r=A_0+O(r^p),\qquad
 |D_r|\le C\left(1+\sum_{b\ge8r}b^{p-1}\right),\qquad
                         r|D_r|\longrightarrow0 .
\end{equation}
The value $A_0$ is obtained by integrating the full cutoff
derivative against the Cauchy kernel at zero. Absolute
convergence and the tail bound follow from summing $O(b^p)$
over the inner annuli. The estimate for the first derivative
follows by the same argument over the outer annuli.

By \eqref{fg:young} the representation has a common
$L^2_{\mathrm{loc}}$ trace at zero, from above and below.
This identifies the trace whenever there are horizontal
$L^1_{\mathrm{loc}}$ limits along a sequence of regular heights.
All horizontal estimates are understood at almost every
height, and at every nonzero height for continuous representatives
off the axis. The constants are uniform given a common neighbourhood,
a uniform bound in the hypothesis, and uniform local $L^1$ bounds
on $F_0$ to control the cutoff terms.

If $F_0$ vanishes below, \eqref{fg:young} and \eqref{fg:aff}
on the lower square give
$|A_r|+r|D_r|\le Cr^p$, by the normalized $L^2$ norm of an
affine polynomial on that square. Subtract the value at the
reflected point there. The second estimate of
\eqref{fg:young} and the gradient bound for the remainder give
\begin{equation}\label{fg:zero}
        H_r(F_0;y)\le C r^p(y/r)^\theta
                                \qquad(0<y\le r).
\end{equation}

Suppose instead $F_0(\bar\zeta)=\overline{F_0(\zeta)}$,
its trace on the interval is nonnegative almost everywhere,
and for a sequence $t\downarrow0$ one has
\begin{equation}\label{fg:van}
 \frac1{t^2}\int_{|\zeta-it|<t/4}|F_0(\zeta)|\,dA_\zeta
                   \longrightarrow0 .
\end{equation}
Use a symmetric real cutoff,
so that $A_r,D_r$ are real. By \eqref{fg:young},
\eqref{fg:aff} and \eqref{fg:coeff} the absolute area means
of $F_0-A_0$ on the same discs tend to zero, taking $r=2t$.
Thus $A_0=0$. On $(-r,r)$ the normalized $L^2$ norm of
the difference of the trace from $D_r x$ is $O(r^p)$ by
\eqref{fg:aff}, \eqref{fg:young} and $|A_r|\le Cr^p$.
The negative part of $D_r x$ alone has
normalized norm $r|D_r|/\sqrt{3}$, so positivity forces
$r|D_r|\le Cr^p$. We conclude that
\begin{equation}\label{fg:real}
                 H_r(F_0;y)\le Cr^p\qquad(0<y\le r).
\end{equation}
This estimate includes the trace at $y=0$.

\bigskip
\part{Tangential integration and the proof of extension}
\section{The estimate needed on a family of transverse lines}\label{red:sec}
We prove Theorem~\ref{main} by contradiction. Assume the
bi-H\"older extension fails. By Proposition~\ref{tr:rates}, after
interchanging the domains if necessary, we have a nonconstant
holomorphic map of a strip into $\partial G$ with zero trace
in the sense of Section~\ref{tr:correspond}. Restrict to a
small disc centred at zero on which the map is an immersion and denote the
restriction by $f$. Lemma~\ref{tr:strip} provides a holomorphic
column $P$ with $L_G(f)P>0$. Thus the chart
$\Phi(z,w)=f(z)+P(z)w$ satisfies the assumptions of
Section~\ref{fm:sec}. In particular the graph has $r_S(z,0)=0$
since $iP(z)$ is real tangent.

We keep the notation of Section~\ref{fm:sec} with $h=F^{-1}$.
For scalar quantities defined on $G$ we suppress composition
with $\Phi$ in formulas on the chart.
Our transverse coordinate is $\zeta=x+iy$ and
\[
  w=\mathcal E c_z(\zeta)=A(z,\zeta)-i\zeta,\qquad
  A=\mathcal E[r(z,-\cdot)] .
\]
We use the chart matrix $Y$, and set
\[
 V_0=v e^b,\qquad U=d/V_0,\qquad K^0=g(\widehat\ell,1)Y .
\]
Thus $K^0$ is $K^\circ$ of Proposition~\ref{fm:trace}.
The factors $g$ on the individual lines are chosen measurably
as in Section~\ref{rowpatch}, with $|g|\asymp e^{-b}$.
Recall $U\le C$, $v\|Y\|\le CV$, $c d^{m_0}\le v\le C d^{a_0}$
for some $m_0,a_0>0$, and $D_R=R^{1+\alpha}$,
$\Lambda(R)=1+|\log R|$. Our layer norms are those of
Section~\ref{fm:sec}, with arbitrary fixed enlargements on
compact parameter subdiscs $K'$.
With $z_0=0$ let
\[
 U_R=U(\Phi(z_0,R)),\qquad
 \rho=\liminf_{R\downarrow0}\frac{\log U_R}{\log R}.
\]
We take the column normalized by $P(0)=L_G(f(0))^*$.
Thus $\Phi(0,R)=z_L$ for $L=-\log R$, and
Proposition~\ref{tr:rates} gives
\begin{equation}\label{red:rates}
 0\le \rho\le1,\qquad
 \limsup_{R\downarrow0}
       \frac{\log v(\Phi(z_0,R))}{\log R}\le1 .
\end{equation}
These exponents are unchanged at every other parameter in a
smaller disc. Indeed, the depths vary by powers of $\Lambda(R)$
and $b$ by a bounded amount at $w=R$, by Sections~\ref{weights} and~\ref{te:section},
and Section~\ref{tr:correspond}. The map $z\mapsto\Phi(z,R)$
has depth comparable to $R$ throughout a larger parameter
disc, so these comparisons apply to the composition with $h$.
Lemma~\ref{fh:local} then gives, for every $\eps>0$,
\begin{equation}\label{red:U}
 \sup_{|x|<C R,\ 0<y<C R}U\le C\Lambda(R)^C U_R
                                   \le C_\eps R^{\rho-\eps}.
\end{equation}
This estimate holds with arbitrary fixed $C$ in either
straightened coordinate system.

The estimate we shall need is, on every smaller parameter disc,
\begin{equation}\label{red:goal}
 \int_{K'}\int_{|x|<R}\int_0^R
       V_0^\sigma |K^0|\, y^{-1-\theta}\,dy\,dx\,dA_z
 \le C_\eps R^{1+\rho+\alpha-\eps}(R/U_R)^\sigma
\end{equation}
for each $\eps>0$ and some $\theta>0$ depending on $\eps$.
The estimate for $J$ in \eqref{fm:sum} gives the smaller
exponent $B_*$ when used directly. To reach $\alpha$ we
shall make use of the sign of a boundary value.

The term of interest in the equation for $K^0$ contains
$E_1$. Its principal part is a derivative in $z$ of
$\partial_{\bar\zeta} A$, which is $O(y^\alpha)$. The difficulty
in integrating by parts is that the factors constructed on
individual lines need not depend regularly on $z$.
Sections~\ref{jk:sec} and~\ref{zf:sec} give a square integral over the lines and
construct factors suitable for the integration by parts.
Sections~\ref{zw:sec} and~\ref{zt:sec} then give the estimate
\[
  \left(\frac1R\int_{-R}^R
    \left(\int_{K'} |(K^0)^\partial(z,x)|\,dA_z\right)^2
                  dx\right)^{1/2}
            \le C_\eps R^{\rho+\alpha-\eps}
\]
for the angular trace. Here it is essential that one scalar
obtained from the row has nonnegative trace. For heights
$y\lesssim D_R$ this suffices by a weighted estimate for the
Cauchy integral. For larger heights a fixed disc in $z$ is
available and we can estimate the error of convolution on
that disc by the Levi inequality. These two arguments give
\eqref{red:goal} in Sections~\ref{dk:sec} and~\ref{top:sec}. Section~\ref{end:sec} applies it on
one transverse line along a sequence attaining the lower limit
defining $\rho$.

\section{A square integral over the family of lines}\label{jk:sec}
\begin{lemma}\label{jk:main}
For every $\eps>0$ and $0<s\le R$
with $R$ small,
\begin{equation}\label{jk:bound}
      \|K^0\|_{R,s}+s\|\nabla_w K^0\|_{R,s}
           \le C_\eps R^{\rho+B_*-\eps}.
\end{equation}
The gradient here is in the physical variable on each line.
The same bound holds with the gradient in the straightened
variables. Moreover for almost every $z$ and all $\eps>0$,
\begin{equation}\label{fg:K}
 \|K^0\|_{R,s;z}\le C_{z,\eps} R^{\rho+B_*-\eps}
\end{equation}
in both the conformal and the original straightened coordinates.
\end{lemma}

\begin{proof}
Let $K_0$ be a fixed closed parameter subdisc with a margin.
We keep a common majorant throughout the two reflections.
Fix $\eta>0$ with $3\eta<\min(\eps,B_*)$. Choose $\theta>0$
as in \eqref{fm:sum} with loss $\eta$.
Take a sufficiently large fixed enlargement in this formula.
For small fixed $r_0$ let
\[
 C(z)=1+\sum_{r=2^{-n}\le r_0}
       r^{-B_*+2\eta}\sum_{j\ge0}2^{j\theta}
                                   \|J\|_{r,2^{-j}r;z}.
\]
Minkowski's inequality gives $\|C\|_{L^2(K_0)}<\infty$.
On each line pass temporarily to the conformal parameter
$\zeta=x+iy$ of Section~\ref{fh:sec}, and use the notation
$M_\theta,H_r$ of Section~\ref{fg:sec}.
The two coordinates are uniformly bi-Lipschitz and preserve the
bottom. Passing to the next larger dyadic width and using the
fixed enlargements gives, with $\lambda=\rho+B_*-3\eta>0$,
\begin{equation}\label{jk:mass}
       M_\theta(UJ;r)\le C C(z)r^\lambda
\end{equation}
for all sufficiently small $r$, by \eqref{red:U}.

We check the central vanishing on almost every line separately.
By Lemma~\ref{tr:trace}, comparison of the discs $\Phi(\cdot,w)$
and $\Phi(\cdot,w/2)$ for $|w-t|<t/2$, followed by summation
down to the zero trace, gives
\[
       \int_{K_0}|K^0(z,w)|^2\,dA_z\le C t^{c_1},
                \qquad |w-t|<t/2
\]
for a fixed $c_1>0$. This uses the row norm comparison of Section~\ref{tr:correspond}, $|g|\asymp e^{-b}$ and the nonvanishing extended
second conormal component. Averaging over the $w$ disc and
summing over dyadic $t$ gives vanishing of the normalized
square means for almost every $z$. In the conformal parameter
the discs $|\zeta-it|<t/4$ map inside those $w$ discs for small
$t$ since $W_z(\zeta)=-i\zeta+o(|\zeta|)$. Thus the central
vanishing \eqref{fg:van} holds for $K^0$.

Fix such a line on which Proposition~\ref{fm:trace} also
applies and $C(z)<\infty$.

\smallskip\noindent
\emph{The determinant and the real trace.}
In the conformal coordinate put
\[
 K=K^0,\qquad W=\det\binom{K}{\mathcal R},\qquad
 m_0=K\mathcal R^*/|\mathcal R|^2,\qquad m=\widehat L_2 m_0 .
\]
Here $\mathcal R$ is the row of Proposition~\ref{fm:trace}.
We keep the second component of the conormal in the scalar
coefficient. Since it is bounded away from zero,
$|K|\le C(|W|+|m|)$. The angular trace of $K$ is uniformly
bounded, $W$ has zero trace and $m$ has nonnegative real trace,
by that proposition.

For some uniform $\kappa>0$ the derivatives in the
conformal variable satisfy
\begin{align}
 y|\bar\partial K|&\le C UJ,\notag\\
 y|\bar\partial W|&\le C y^\kappa(UJ+|K|),\label{fg:dW}\\
 y|\bar\partial m|&\le C(UJ+y^\kappa|K|+|W|).\label{fg:dm}
\end{align}
Indeed only $\widehat\ell$ is differentiated in $K$, and
$v\|Y\|\le CV$. In the determinant the same differentiation
costs at most $CU |E_1| v\|Y\Pi_{\mathcal R}\|$ after
multiplication by $y$. As in Proposition~\ref{lf:main},
the affine tangent discs give $v\|Y\Pi_N\|\le C V v^\sigma$.
Since $\|\Pi_{\mathcal R}-\Pi_N\|=O(y^\gamma)$, we get
$v\|Y\Pi_{\mathcal R}\|\le CV(v^\sigma+y^\gamma)$.
This proves \eqref{fg:dW} by the depth powers and the estimate
of $\bar\partial\mathcal R$. In differentiating $m_0$, the
derivative of $\mathcal R^*$ is paired with $K-m_0\mathcal R$,
of norm $O(|W|)$. The extension of the second component satisfies
$y|\bar\partial\widehat L_2|\le C y^\alpha$ by the kernel formula.
Decreasing $\kappa$ if necessary gives \eqref{fg:dm}.

\smallskip\noindent
\emph{Initial horizontal bound.}
By Proposition~\ref{fm:trace} we can choose conformal heights
tending to zero along which the horizontal $L^2$ norms of $K$
stay bounded on a fixed interval. The bound may depend on the
line. It gives uniform integrability, so the angular limits of
$K,W,m$ are their $L^1$ limits along these heights.
For a fixed smooth
cutoff equal to one near zero, extend its product with $K$
by zero below. Its distributional $\bar\partial$ has the
usual boundary term $i/2$ times the cutoff trace, by integration
above those heights and \eqref{jk:mass}. Subtracting the
Cauchy formula at the reflected pole gives a bounded Poisson
integral of that trace. The cutoff derivative contributes
$O(1)$ by the uniform pointwise bound $|K|\le C y^{-\beta}$
with $\beta<1$. For the interior derivative in $Q_{4r}$ the
horizontal Cauchy estimate \eqref{fg:young} gives at most
$C C(z) r^\lambda$ in $H_r$. On each remaining annulus of
radius $b$ the kernel is $O(1/b)$ and the derivative has
absolute integral at most $C C(z)b^{1+\lambda}$ by
\eqref{jk:mass}. Summing proves
\[
                  \sup_{0<y\le r}H_r(K;y)\le C C(z).
\]
In particular no bound on the initial sequence of heights
enters this inequality.

\smallskip\noindent
\emph{Iteration.}
Divide $K,W,m$ by $C(z)$ before iterating.
The normalized functions have uniform initial horizontal bounds,
the normalized source $UJ/C(z)$ has $M_\theta$ bound
$C r^\lambda$, and both trace conditions and central vanishing
are preserved. Suppose the normalized $K$ has horizontal
bound $O(r^q)$, initially $q=0$. For
$0<p\le\lambda$ and $p<q+\kappa$ the $\bar\partial$ derivative of the
normalized $W$, multiplied by $y$, has $M_{\theta'}$ bound
$C r^p$ after decreasing $\theta'$ below $\min(\theta,\kappa)$.
The zero extension of $W$ has no boundary term in its
distributional derivative, by the zero $L^1$ trace along
the chosen heights. Thus \eqref{fg:zero} gives horizontal
bound $C r^p(y/r)^{\theta'}$ for this determinant. Its
$M_{\theta'/2}$ bound is therefore $C r^p$. The same bound
holds for $y$ times the antiholomorphic derivative of the
normalized $m$. Its conjugate reflection has no boundary
term either, by the real $L^1$ trace. Its trace is nonnegative
and \eqref{fg:van} holds because $|m|\le C|K^0|$.
By \eqref{fg:real} we have the
horizontal bound $C r^p$. Both reflection estimates have
uniform constants since the cutoff terms are bounded by
$C y^{-\beta}$ and $p\le\lambda<2$ by \eqref{red:rates} and $B_*<1$.
The decomposition into determinant
and scalar now gives this bound for the normalized $K$.
Finitely many increments of at most $\kappa/2$ reach $\lambda$.
Undo the normalization, pass to layers by area
comparison and use a countable sequence of losses to get
\eqref{fg:K}. For each loss the bound is $CC(z)R^\lambda$
and hence, by integration, $\|K^0\|_{R,s}\le C R^\lambda$.

Finally work in the physical $w$ plane. On each line take a
smooth cutoff $\chi$ equal to one on the indicated layer,
supported on a fixed enlargement and satisfying
$|\nabla_w\chi|\le C/s$. Such cutoffs follow from the
straightened coordinates, or from the distance to the layer.
For each compactly supported component of $\chi K^0$,
Plancherel gives equality of the $L^2$ norms of its two
Wirtinger derivatives. Thus
\[
 s\|\nabla_w K^0\|_{R,s}\le C\big(
       \|K^0\|_{R,s}^{\rm enl}+
       \|UJ\|_{R,s}^{\rm enl}\big),
\]
where the superscript allows a fixed enlargement. Indeed
$s|\partial_{\bar w}K^0|\le C UJ$ there. The second norm
is bounded by $C R^{\rho+B_*-2\eta}$ by \eqref{red:U} and
the family sum above. The bi-Lipschitz coordinate bounds
finish the proof.
\end{proof}

\section{Dependence of the transverse factors on the parameter}
\label{zf:sec}

To integrate in $z$ we need estimates for the variation of
both the row and its holomorphic factor from one transverse
line to another. For the row we take averages in $w$ alone.
For the scalar we first translate in the inward direction and
then average in $z$. The radius available for each average
depends on the translation.

Work in a smaller chart $\Phi$ and put $X=\Phi(z,w)$,
$y=\re w-r(z,\im w)$, $N=L_D(h(X))$. Fix $A>1$ and
an outer width $R$, and write $\mathcal Q_R$ for
$|\im w|<AR$, $0<y<AR$. All sets used have fixed enlargements
in the original chart. Define $l_u(z)$ as the maximal $l\le c_0$
such that
\[
  \operatorname{osc}_{|\zeta-z|<l} r(\zeta,S)\le c_0u
                    \qquad (|S|\le 10(A+1)R),
\]
where $c_0>0$ is sufficiently small. These radii are
$1$-Lipschitz by inclusion, nondecreasing in $u$, and at least
$c u$ for small $u$ by bounded slopes. For the tests used below
we need radii which are easy to compare at different heights.
With the same range of $S$ put
\[
 M_R(z)=\sup_{S,\,0<|h|\le c_0}
           \frac{|r(z+h,S)-r(z,S)|}{|h|},\qquad
 L_s(z)=\frac{c_0}{2(1+M_R(z)/s)}.
\]
Then
\begin{equation}\label{zf:rad}
 l_u\ge L_u\ge L_s\min(1,u/s),\qquad
 \|M_R\|_2\le C D_R\Lambda(R)^{3/2}.
\end{equation}
The first inequalities follow from $2M_R L_u\le c_0u$ and
the definition of $L_s$. To prove the norm bound put
$f(z)=\sup_S|\nabla_z r(z,S)|$. We have $\|f\|_2\le C D_R$
on an enlarged subdisc by \eqref{fm:ell}. Let $P$ be the
square root of the centred Hardy--Littlewood maximal function
of $f^2$ restricted to that subdisc. Integrating the weak
$(1,1)$ estimate from $D_R$ to the fixed upper bound on $P$
gives $\|P\|_2\le C D_R\Lambda(R)^{1/2}$.

For $l=|h|$ compare the means of $r(\cdot,S)$ on discs of
radius $l$ centred at $z,z+h$ with the common mean on the
disc of radius $2l$ about $z$. Halve the two smaller radii
down to a radius comparable to $lR$. Each difference of means
costs at most $ClP(z)$ by Poincar\'e and Cauchy--Schwarz,
since the integral of $f^2$ on the double disc is at most
$Cl^2P(z)^2$ and the real dimension is two. The last mean
differs from the central value by at most $C(lR)^{1+\alpha}$
by symmetry and Taylor's formula. Division by $l$ gives
$M_R\le C(\Lambda(R)P+D_R)$, proving \eqref{zf:rad}.

Let $\Delta$ denote the difference from $(z,w)$ to $(z',w)$
at fixed $w$, with $s=y$ at the first point. We use
\begin{equation}\label{zf:osc}
 d_*=\frac{|z-z'|}{L_s(z)}\le c,\qquad
 |r(z',S)-r(z,S)|\le C s d_* .
\end{equation}
Here $c$ is sufficiently small, so that the heights at the two
points are comparable. Only the radii $l_u$ enter the averaging
kernels.

\begin{proposition}\label{zf:main}
There is a continuous row $H$, smooth in $w$, such that, with
$b_H=\log|H|$ and some $\kappa>0$,
\begin{align}
 b_H&=b+O(y^\kappa),\qquad e^{-b_H}H=N+O(y^\kappa),\label{zf:row}\\
 |\nabla_w^j H|+y^{1-\kappa}|\nabla_w^j\partial_{\bar w} H|
        &\le C_j e^{b_H}y^{-j}\qquad (0\le j\le 1).\label{zf:der}
\end{align}
The choice is independent of $R$. Put
$\gamma_1=3/8<(q^\ast)^2<\alpha^2$.
For every $\eps>0$, the horizontal differences of
\[
 b_H,\qquad s^j e^{-b_H}\nabla_w^j H,\qquad
 s^{j+1-\kappa} e^{-b_H}\nabla_w^j\partial_{\bar w}H
                    \qquad (0\le j\le 1)
\]
are bounded by $C_\eps s^{-\eps} d_*^{\gamma_1}$
with $s$ held fixed.

For each fixed $M>2$ and $\eps>0$ there is a nonvanishing
factor $G_R$ on $\mathcal Q_R$, holomorphic in $w$ for fixed $z$,
with
\begin{equation}\label{zf:fact}
 C_\eps^{-1}R^\eps e^{-b}\le |G_R|\le C_\eps R^{-\eps}e^{-b}.
\end{equation}
On each line $G_R/g$, with $g$ as in Lemma~\ref{rp:factor},
extends holomorphically and without zeros across the lower
edge for fixed $R$. For $s\ge R^{M/2}$ a logarithm satisfies
\begin{equation}\label{zf:horiz}
 |\Delta(s^j\partial_w^j\log G_R)|
       \le C_{\eps,M}\big((1+|\log R|)d_*+R^M\big)
           \qquad(j=0,1).
\end{equation}
Also $s|\partial_w\log G_R|\le C_{\eps,M}$ on the entire box.
\end{proposition}

\begin{proof}
\emph{The original weight.}
Use the weight $b^*$ before smoothing, defined by the dyadic
translations of Section~\ref{weights}. On any polydisc with radii $l,cs$
whose fixed enlargement has depth comparable to $s$,
\begin{equation}\label{zf:binc}
 |\Delta b^*|\le C,\qquad
 |\Delta b^*|\le C_{\eps,\gamma}s^{-\eps}
                    (|z-z'|/l)^\gamma
              \quad (0<\gamma<\alpha^2)
\end{equation}
for $|z-z'|\le cl$. For the first assertion apply Lemma~\ref{transport}
to the rescaled polydisc, restricting to smaller balls there.
The local primitive and the diameter term are bounded.

For the other assertion denote the translation length by $u$
and its increment by $g_u$, and put $a=|z-z'|/l$.
In the comparison of the defining maps
$h(X+u\xi n(X))$ in Section~\ref{weights}, first freeze $n(X)$ and
change $z$ to $z'$. The arguments have depth comparable
to $s+u$ throughout the horizontal disc on a fixed complex
neighbourhood of $1\le\xi\le2$, by uniform transversality
in the small chart. Thus Cauchy's inequality bounds the
difference of the maps by $Ca$. Changing the frozen field
to $n(X')$ costs $C u |X-X'|^\alpha/(s+u)\le Ca^\alpha$
by Cauchy's inequality on interior balls. The conormal and
its angle consequently change by $O(a^{\alpha^2})$.
The conjugate integrals defining the increments have fixed
interior margins. The same estimate holds for each increment,
including the smooth partition used there. Also
$|g_u|\le C\min(1,(u/s)^\alpha)$ by Section~\ref{weights}.
Sum the difference estimates for $u\ge s$, and sum
$C\min(a^{\alpha^2},(u/s)^\alpha)$ for $u<s$. This proves
\eqref{zf:binc}. The same estimates hold for
$e^{b^*}N$ divided by $e^{b^*(z,w)}$, since $h\circ\Phi$
is bounded holomorphic on the polydisc.

\smallskip\noindent
\emph{The row.}
At fixed $z$ let $H_q$ be the convolution of $e^{b^*}N$
in $w$ with a smooth radial probability kernel of radius
$c_1q$, where $q$ is dyadic and $c_1$ is small. We use $H_q$
only on $q/2<y<3q$. Take a partition $\chi_q$ by convolving
the indicators of $q\le y<2q$ with the same kernels and dividing
by their sum. For kernels positive on the concentric half discs
this sum is bounded below. Indeed, at each point of a layer
there is an inward or outward sector of fixed relative measure
staying in the layer by bounded slopes. The $j$th derivatives
in $w$ of the partition are $O_j(q^{-j})$.

On an isotropic ball of radius $cq$ the row $e^{b^*}N$ is within
$C e^{b^*}q^{\kappa_0}$ of a holomorphic row by the last
conclusion of Section~\ref{weights}, with a fixed $\kappa_0>0$.
Radial kernels reproduce this row, and differentiation in $w$
of order $j$ costs at most $C_j q^{-j}$ on the error.
At each point compare all active terms to a common holomorphic
row on the ball there, taking $c_1$ sufficiently small.
This gives \eqref{zf:row}--\eqref{zf:der} for
$H=\sum_q\chi_q H_q$ and $b_H=\log|H|$, initially with
$\kappa=\kappa_0$. Indeed $b_H-b^*=O(y^{\kappa_0})$, and
Proposition~\ref{rp:weights} gives the same comparison for $b$,
after decreasing $\kappa_0$ if necessary.

For the horizontal differences use the same vertical kernel
on the two lines. At all arguments of integration the polydisc
of radii $c l_s(z),cs$ has depth comparable to $s$, so
\eqref{zf:binc} applies. At each imaginary coordinate the two
intervals defining the layer indicators have symmetric difference
of length at most twice the change of the graph. By \eqref{zf:osc}
each scaled vertical derivative of the partition numerator thus
changes by $O_j(d_*)$. The same follows for the quotient.
Consequently the horizontal differences of the scaled derivatives
of $H$ up to order three, divided by $e^{b^*(z,w)}$, are
$O_{\eps,\gamma}(s^{-\eps}d_*^\gamma)$ for $\gamma<\alpha^2$.
This also gives the estimate for $b_H$ and for the derivatives
normalized by $e^{b_H}$ at the respective points. For the
antiholomorphic derivatives interpolate this estimate with
$\gamma_1<\gamma<\alpha^2$ and the absolute bound $Cs^{\kappa_0}$
after scaling. This gives the stated estimates with some
$\kappa>0$ depending only on the original exponents.

\smallskip\noindent
\emph{Regularizing the line factor.}
For the factor $g_z$ of Lemma~\ref{rp:factor} put
\[
 \mathcal L_z(w)=\log|g_z(R)|+\int_R^w \frac{g'_z(\xi)}{g_z(\xi)}\,d\xi .
\]
Integrating first along the real axis to a fixed larger real
part, then vertically and horizontally, gives a measurable
choice. The quotient $e^{\mathcal L_z}/g_z$ is constant of modulus one.
On the enlarged box
\[
 |\re\mathcal L_z+b|\le C,\qquad |\partial_w^j\mathcal L_z|\le C_j y^{-j}
                          \quad(j\ge1)
\]
by the bounded oscillation of $b$ on discs of radius $cy$
and interior estimates for the real part. Put
\[
 T_u\mathcal L_z(w)=\mathcal L_z(w+u),\qquad u_j=R B^{-j}
\]
where $B>2$ will be fixed later. Let $n$ be the first index
for which $u_n\le R^{2M}$. On each line put
$P_0(z,w)=T_R\mathcal L_z(w)$ and
$P_j(z,w)=(T_{u_j}-T_{u_{j-1}})\mathcal L_z(w)$ for
$1\le j\le n$. For $u=u_j$ set
\[
 \mathcal A_u P(z,w)=\int P(\zeta,w)
     \psi\left(\frac{\zeta-z}{a l_u(z)}\right)
                   \frac{dA_\zeta}{(a l_u(z))^2},
\]
with a fixed small $a>0$ and a smooth probability kernel
supported in the unit disc. Define
\begin{equation}\label{zf:series}
 \log G_R(z,w)=\sum_{j=0}^n \mathcal A_{u_j}P_j(z,w)
                          +\mathcal L_z(w)-T_{u_n}\mathcal L_z(w).
\end{equation}
Only the shifted terms are averaged. At all arguments of
each integral the depth is comparable to $y$ plus the
individual inward shift, since the oscillation of $r$ is
at most $c_0u_j$. The integral is therefore well defined and
holomorphic in $w$ by local boundedness and Morera's theorem.
On smaller fixed enlargements the same applies at the lower
edge to the shifted terms, which extend through it for fixed
$R$. Thus $G_R/g_z$ extends as asserted. Averaging changes
$\re P_j$ by a bounded amount independent of $B$. For each
of its shifts use
$|\re\mathcal L_z+b|\le C$ and the bounded comparison \eqref{zf:binc}
on the horizontal disc of radius $l_{u_j}(z)$, with vertical
radius a small constant times depth at the shifted point.
This comparison is independent of the ratio of successive
shifts. Since $n\le1+(2M-1)|\log R|/\log B$, taking $B$ large
in terms of $\eps,M$ proves \eqref{zf:fact} by telescoping.

The initial term $P_0$ is $O(\Lambda(R))$ by the normalization
and integration at heights comparable to $R$. For $j\ge1$
the bound $|\partial_w\mathcal L_z|\le C/y$ gives $|P_j|\le C_B$
by integration between the shifts, and $|P_j|\le C_B u_j/s$
if $u_{j-1}<s/4$. The same estimates hold after applying
$s^k\partial_w^k$ for $k=1,2$ by Cauchy's inequality.
For $u_j\ge s$ the differentiated terms are $O((s/u_j)^k)$,
including $j=0$. The unaveraged remainder and its
scaled derivatives are $O(u_n/s)=O(R^M)$ when $s\ge R^{M/2}$.
Its scaled derivatives of positive order are bounded at all
heights. Summing the two geometric series gives the absolute
derivative bounds.

In a horizontal difference of $\mathcal A_{u_j}P_j$ we may multiply
the preceding estimates by
\[
 C\min(1,|z-z'|/l_{u_j}(z))\le C d_*\max(1,s/u_j)
\]
by \eqref{zf:rad}. Indeed for small displacements relative
to $l_{u_j}(z)$ this follows from the $L^1$ difference of
the two kernels, since $l_{u_j}$ is $1$-Lipschitz. The same
bounds for $P_j$ apply on the union of their supports.
For larger displacements use the two bounds separately.
Thus each $j\ge1$ contributes $O_B(d_*)$, and summation proves
\eqref{zf:horiz}.
\end{proof}

All estimates apply on smaller boxes with the same outer width.
For differences at fixed $\zeta=x+iy'$ and $w=\mathcal E c_z(\zeta)$
we have $s\asymp y'$ and $|\Delta w|\le C s d_*$ by
\eqref{zf:osc}. Hence the same bounds hold in these coordinates,
by using one additional derivative in $w$ as estimated above.

\section{Integration in the tangential variable}\label{zw:sec}

We return to $y=\im\zeta$. Until the last step of the trace
argument $R$ denotes an outer width. Fix $0\le\chi\le1$ smooth
and compactly supported in the parameter disc. We use tests
with exponent $\gamma=1/3<\gamma_1=3/8$.
Take $M>4$ in Proposition~\ref{zf:main} fixed and sufficiently
large as specified below. All estimates with a loss $R^{-\eps}$
are asserted for each prescribed $\eps>0$, using a smaller
loss in the construction of $G_R$ and in each preceding bound.
Only finitely many products of such factors occur. For
$s\ge R^{M/2}$ a loss $s^{-\eps'}$ can be included by choosing
$\eps'$ sufficiently small.

Let $\mathcal T_s$ be the class of continuous functions on a
fixed closed disc with a margin about $\operatorname{supp}\chi$
satisfying
\[
 \|\phi\|_\infty\le1,\qquad
 |\phi(z')-\phi(z)|\le (|z-z'|/L_s(z))^\gamma .
\]
An estimate on $|z-z'|\le c L_s(z)$ suffices up to a constant
if the supremum is bounded. Define
\begin{align*}
 A_s(q)(x,y)&=\sup_{\phi\in\mathcal T_s}
    \left|\int\chi(z)\phi(z)q(z,x,y)\,dA_z\right|,\\
 [q]_{R,s}^2&=\frac1{Rs}\int_{-CR}^{CR}\int_{s/2}^s
                              A_s(q)(x,y)^2\,dy\,dx .
\end{align*}
We use sums for the components of a vector. Measurability
follows by restricting the supremum to a countable dense
subset for the uniform norm. Fixed enlargements of the layers
are allowed. Multiplication by a member of $\mathcal T_s$
costs at most two in this seminorm. For $b_1>0$ the definition
of $L_s$ gives
\begin{equation}\label{zw:change}
 A_s(q)\le C\max(1,(b_1/s)^{\gamma})A_{b_1}(q).
\end{equation}
Indeed $L_s$ is nondecreasing and $L_s/s$ is
nonincreasing.

Use the following rows and determinant in the rest of the proof,
with $H$ from Proposition~\ref{zf:main},
\[
  K=G_R(\widehat\ell,1)Y,\quad P_s=sG_RY_1,\quad
  \mathcal R=G_R H,\quad W=\det\binom{K}{\mathcal R}.
\]
All these quantities can depend on $R$.
For $s\ge R^{M/2}$ a coefficient said to have bound $B$ in
$\mathcal T_s$ may include an error of uniform size $BR^M$.
This convention is used only for coefficients, never for the
test in the supremum. The error in a pairing is estimated by
$BR^M$ times the ordinary integral of the absolute value.
Indeed in \eqref{zf:series} the last term can be dropped on
these layers, with an error $O(R^M)$ in the logarithm.
The resulting factor satisfies the stated
horizontal estimates without the additive error.

In particular $\mathcal R$, $\mathcal R^*/|\mathcal R|^2$,
their scaled vertical derivatives of first order, and
$s^{1-\kappa}\partial_{\bar w}\mathcal R$ have bounds
$C_\eps R^{-\eps}$ in $\mathcal T_s$, for some $\kappa>0$.
This follows from \eqref{zf:row}--\eqref{zf:horiz}, including
the comparison in straightened coordinates, by taking the
estimates there with exponent $\gamma_1$. For example
$G_R e^{b_H}$ and its inverse are bounded by $C_\eps R^{-\eps}$,
and the difference of two exponentials is bounded by the
larger modulus times the difference of their logarithms by
integration on the segment. The absolute bounds, without
horizontal estimates, hold also at all smaller heights.
We shall use the positive exponent $\kappa$ decreased finitely
many times, independently of $M$ and of the arbitrarily small losses.

\begin{lemma}\label{zw:E}
Put $P_s^\perp=\det\binom{P_s}{\mathcal R}$ and
$U^+(x,y)=\max_z U(z,x+iy)$ on a fixed closed parameter
disc containing the test disc in its interior. There exists
$\kappa>0$ such that for every small $\eps>0$ and $0<s\le R$,
\begin{align}
 [E_1 P_s]_{R,s}&\le C_\eps R^{\rho+\alpha-\eps},
                                           \label{zw:J}\\
 [E_1 P_s^\perp]_{R,s}&\le C_\eps s^\kappa R^{\rho+\alpha-\eps}.
                                           \label{zw:J2}
\end{align}
More precisely,
\begin{equation}\label{top:localJ}
       [E_1P_s/U^+]_{R,s}\le C_\eps R^{\alpha-\eps}.
\end{equation}
The same bounds in \eqref{zw:J} and \eqref{top:localJ}
hold after summation over dyadic layers.
\end{lemma}

\begin{proof}
We shall estimate the first pairing with $P_s$ divided by
the single number $U^+(x,y)$ before integrating in $z$.
Since $U^+\le C_\eps R^{\rho-\eps}$ by \eqref{red:U},
\eqref{zw:J} follows from \eqref{top:localJ}.
As in Lemma~\ref{jk:main}, affine discs in $D$ and comparison
of the projections onto $\ker\mathcal R$ and $\ker N$ give
\begin{equation}\label{zw:coeff}
 |P_s|\le C_\eps R^{-\eps} U V,\qquad
 |P_s^\perp|\le C_\eps R^{-\eps} U V s^{\kappa_0}
\end{equation}
for some $\kappa_0>0$, using $s|G_R|/v\le C_\eps R^{-\eps}U$.
By Proposition~\ref{fm:bounds}, writing $D_0=R^{1+\alpha}$,
\begin{align}
 \|E_1\|_{R,s}+\|\nabla_w\widehat\ell\|_{R,s}
       &\le C D_0^{1/2}s^{(\alpha-1)/2}=:C e_s,\notag\\
 \|J\|_{R,s}&\le C_\eta j_s,\qquad
 j_s=\min(e_s,s^{\alpha/2-\eta}).\label{zw:js}
\end{align}
For $s\le R^2$ the ordinary bound for the first normalized
pairing is $C_\eps R^{-\eps} s^{\alpha/2-\eta}$.
Its dyadic sum is at most $C_\eps R^{\alpha-\eps-2\eta}$.
The determinant has the additional factor $U^+s^{\kappa_0}$.
This proves all the estimates in this range by taking the
preliminary losses sufficiently small.

Assume $R^2\le s\le R$. Set $B=\partial_{\bar\zeta} A$.
The differentiated kernel annihilates affine data, so $|B|\le C s^\alpha$.
We have
\begin{equation}\label{zw:replace}
 \|i E_1+2\partial_z B\|_{R,s}
              \le C(R^\alpha e_s+D_0s^{\alpha-1}).
\end{equation}
In fact $\partial_{\bar\zeta}\widehat\ell=
\overline{w_\zeta} E_1+w_{\bar\zeta}\partial_w\widehat\ell$
and $|\overline{w_\zeta}-i|+|w_{\bar\zeta}|\le C R^\alpha$.
In differentiating the extension of
$\ell+2r_z=-i r_S\ell$ freeze $r_S$ at $(z,-x)$.
The constant multiple of the differentiated extension of
$\ell$ costs $C R^\alpha e_s$. The remainder costs at most
$C s^{\alpha-1}\sup_{|S|\le C R}|\ell(z,S)|$ and the $L^2_z$
norm of this supremum is bounded by $C D_0$ by \eqref{fm:ell}.
This proves \eqref{zw:replace}. Its right hand side is
$O(R^{\alpha+c})$ for some $c>0$, since
$e_s\le R^{(3\alpha-1)/2}$ and $3\alpha-1>\alpha$.

We next estimate the variation of $P_s$ in $z$. Delete the
last term of \eqref{zf:series} in its factor, calling the
resulting row $P_s'$ after multiplication by $sY_1$.
Then
\begin{align}
 |P_s'-P_s|&\le C_\eps R^{M-\eps}U^+ V,\nonumber\\
 \|\nabla_z P_s'(\cdot,x,y)\|_{L^2_z}
   &\le C_\eps R^{-\eps} U^+(1+D_0/s)
           \qquad (|x|\le CR,\ y\asymp s).\label{zw:Ps}
\end{align}
At fixed physical $w$ the logarithm of the modified factor
has horizontal Lipschitz bound $C_\eps R^{-\eps}/L_s(z)$
by the proof of \eqref{zf:horiz}, and vertical derivative
bounded by $C/s$. For $Y_1$, Cauchy's estimate on the
polydisc of radii $c l_s(z),cs$ gives
\[
 v|\nabla_z Y_1|\le C_\eps R^{-\eps}/l_s(z),\qquad
 v|\nabla_w Y_1|\le C_\eps R^{-\eps}/s .
\]
Here the values of $v$ differ by logarithmic factors on the
polydisc, by the depth comparison applied to $h$ there.
The derivatives of the composed functions also involve
$|\nabla_z w|/s$, whose $L^2_z$ norm is at most $C D_0/s$
by the same supremum estimate for $\ell$. This proves
\eqref{zw:Ps} by \eqref{zf:rad}. These derivative estimates
apply almost everywhere to locally Lipschitz functions.
Indeed the radii $l_u$ of the averaging kernels are Lipschitz,
and the differentiated kernels used in the proof of
Proposition~\ref{zf:main} give the asserted local bounds.

Pair $E_1 P_s/U^+$ with $\chi\phi$, $\phi\in\mathcal T_s$.
For each fixed $(x,y)$ smooth
$\chi\phi$ in $z$ with a probability kernel at radius
\[
               \lambda=c_1(s/R)^\alpha
\]
with a small fixed $c_1$. Call the result $\psi_\lambda$.
By \eqref{zf:rad}, with $L=1+D_0/s$,
\begin{align*}
 \|\chi\phi-\psi_\lambda\|_{L^2_z}
                 &\le C_\eps R^{-\eps}(\lambda L)^\gamma,\\
 \|\nabla_z\psi_\lambda\|_{L^2_z}
                 &\le C_\eps R^{-\eps}\lambda^{\gamma-1} L^\gamma .
\end{align*}
For the second bound subtract the central value before
differentiating the convolution. These estimates are uniform
over the tests at each $(x,y)$. By \eqref{zw:coeff} the cost
of the first difference, in the normalized $L^2$ norm in
$x,y$, is at most
$C_\eps R^{-\eps}j_s(\lambda L)^\gamma$.
Replace $P_s$ by $P_s'$ and use \eqref{zw:replace} in the
smoothed integral. Integrate $\partial_z B$ by parts at fixed
$x,y$. The costs are bounded by \eqref{zw:Ps} and the second
test estimate. We obtain, after factoring out
$C_\eps R^{-\eps}$, the bound
\[
 R^{\alpha+c}
      + j_s(\lambda L)^\gamma
      + s^\alpha \lambda^{\gamma-1}L^\gamma
      + s^\alpha L .
\]
All errors $O(R^M)$ are included here. In particular this
calculation applies to the supremum in $A_s$, since the terms
estimated by Cauchy--Schwarz in $z$ involve only norms of the
data at the given $x,y$ and uniform bounds on the tests.
For the determinant include the appropriate component of
$\mathcal R$ before smoothing, with an arbitrarily small
further loss. Its discarded error costs at most
$C_\eps R^{M-\eps}j_s$ for the pairing divided by $U^+$.

Since $s^{\alpha/2}/e_s=(s/D_0)^{1/2}$ and $\gamma=1/3$,
we have $j_sL^\gamma\le C s^{-\eta}e_s$. Hence
\[
 j_s(\lambda L)^\gamma\le C s^{-\eta}
                 R^\alpha(s/R)^{(5\alpha-3)/6}.
\]
The last exponent is positive since $\alpha>q^\ast>3/5$.
Also $s^\alpha/\lambda=c_1^{-1}R^\alpha$ and
\[
 \lambda L=c_1\big((s/R)^\alpha+
             R^\alpha(s/R)^{\alpha-1}\big)
       \le C\big((s/R)^\alpha+R^{2\alpha-1}\big).
\]
Since $s^{-\eta}\le R^{-2\eta}$ and there are only
$O(\Lambda(R))$ dyadic layers, this proves \eqref{top:localJ}
with the asserted summability. For $R^2\le s\le R^{1+\tau}$
and fixed small $\tau>0$ the two pairings actually gain a
positive power of $R$, hence of $s$. For $s>R^{1+\tau}$
use \eqref{zw:coeff} for the determinant and
$e_s\le R^{\alpha-\tau(1-\alpha)/2}$. Choose $\tau$ small
enough to retain a factor $s^{\kappa_0/2}$ and then $\eta$
sufficiently small. Restoring $U^+$ gives \eqref{zw:J2}.
\end{proof}

\section{The mass of the boundary trace}\label{zt:sec}

Put $a=1+i\mathcal E[r_S(z,-\cdot)]$. The scalar
\[
 m=a K\frac{\mathcal R^*}{|\mathcal R|^2}
       =a(\widehat\ell,1)Y\frac{H^*}{|H|^2}
\]
is independent of the width $R$. On the boundary the second
component of the pulled back unit conormal is a positive real
multiple of $1+i r_S$, bounded above and separated from zero
in modulus. By Proposition~\ref{fm:trace}, the scalar has nonnegative
bounded angular trace $m^\partial$, comparable with
$|(K^0)^\partial|$. Indeed $gH$ differs by $O(y^\kappa)$ from the line row
there, by \eqref{zf:row} and $|g|\asymp e^{-b}$.
More precisely $m^\partial=(a^\partial/L_2)m_*$, where
$L_2$ is the second component on the edge and $m_*$ is the
scalar of Proposition~\ref{fm:trace}. The quotient is real positive
and bounded above and below. The determinant $W$ has zero trace and
$|K^\partial|\le C_\eps R^{-\eps}m^\partial$, since $G_R/g$
has upper and lower bounds for fixed $R$ and extends across
the lower edge by \eqref{zf:series}. Define
\[
  T_\chi(R)=
  \left(\frac1R\int_{-R}^R
       \left|\int\chi(z)m^\partial(z,x)\,dA_z\right|^2
                                                 dx\right)^{1/2}.
\]
\begin{proposition}\label{zt:mass}
For every $\eps>0$ one has
$T_\chi(R)\le C_\eps R^{\rho+\alpha-\eps}$.
\end{proposition}

\begin{proof}
We first estimate $K$ against the tests in Section~\ref{zw:sec}.
This will give a better bound for $W$ since its trace vanishes.
The two estimates together control the derivative of the scalar
$m$, to which we shall apply reflection after integration in $z$.

\smallskip\noindent
\emph{The Cauchy kernel.}
Extend a function by zero below the interval and multiply by a cutoff
on the square of width $R$. The cutoff equals one on a smaller
concentric square, has derivatives $O(1/R)$ and is independent
of $z$. For $\xi=X+iY$, $s/2<Y<s$, take a linear combination
of the value of the Cauchy integral there and its values at
$X-ijY$, $1\le j\le n$, with coefficient one at $\xi$ and
with moments of orders $0,\ldots,n-1$ equal to zero. This
is possible by polynomial interpolation at the distinct lower
points. All these latter values are zero for the extended
function. The combined kernel $P_n(\xi,\zeta)$ has bound
\begin{equation}\label{zt:ker}
 |P_n(\xi,\zeta)|\le C_n
 \frac{s^n}{|\xi-\zeta|(s+|\xi-\zeta|)^n}
                                    \qquad(\im\zeta\ge0),
\end{equation}
by the divided difference formula for the reciprocal, or by
putting the fractions over a common denominator.
On the edge this has bounded $L^1$ norm in $X-x$.
For an interior density $f_1$ on a layer $b_1/2<y<b_1$,
the contribution in $[\cdot]_{R,s}$ is at most
\begin{equation}\label{zt:transfer}
 C_n\min(1,(s/b_1)^{n-\gamma})
                                   [y f_1]_{R,b_1}.
\end{equation}
Here the width on the left can be any smaller width with
the normalization $1/(Rs)$ kept. Indeed move the test inside
the integral, apply \eqref{zw:change}, and use Young's inequality
in $X$. For $b_1>4s$ the kernel has horizontal $L^1$ norm
at most $C_n(s/b_1)^n$, and for $b_1<s/4$ at most $C_n$.
For comparable scales its norm is at most
$C_n(1+|\log(|Y-y|/s)|)$ on the two layers, with uniformly
bounded normalized square integral in $y$. Cauchy--Schwarz
in $y$ proves \eqref{zt:transfer}. A boundary density is
estimated in the ordinary $L^2_X$ norm after integrating its
absolute value against $\chi$ in $z$.
For cutoff derivatives, with evaluation a fixed fraction of
$R$ away from their supports, the bound is
$C_n(s/R)^n$ times the normalized integral of the absolute
value of the function over the cutoff square and parameter disc.

For fixed $R$ use the common sequence of heights of
\eqref{trace:heights} on a parameter disc containing the
support of $\chi$. All three functions
$K,W,m$ are bounded by $C_R |K^0|$. Their joint almost
everywhere convergence on these slices therefore gives
convergence in $L^1(dA_z\,dx)$. The corresponding linewise
limits in $L^1(dx)$ also hold on almost every line along
the individual sequences of \eqref{trace:heights}. By the absolute
estimates below the interior $\bar\partial$ derivatives of
$K,W$ are integrable up to the edge. Thus integration by parts
above the chosen heights gives boundary density
$i K^\partial/2$ for the zero extension of $K$ and zero for
$W$, with the same formulas valid after integration in $z$.
We shall use the decay of $W$ to justify reflection of $m$.

\smallskip\noindent
\emph{The two equations.}
In the rest of the proof $\bar\partial$ without subscript
refers to $\zeta$. By Lemma~\ref{jk:main} and the vertical
bounds for the factors,
\begin{equation}\label{zt:strong}
 \|K\|_{R,s}+s\|\nabla_w K\|_{R,s}+
 \|W\|_{R,s}+s\|\nabla_w W\|_{R,s}
           \le C_\eps R^{\rho+B_*-\eps}.
\end{equation}
All widths below can be enlarged by fixed factors within
the region of construction. With $w=A-i\zeta$, put
$D_1=\overline{w_\zeta}$ and $D_2=w_{\bar\zeta}$. Then
$D_1=i+O(R^\alpha)$ and $D_2=O(s^\alpha)$. The chain rule gives
\begin{align}
 s\bar\partial K&=D_1 E_1P_s+D_2s\partial_w K,
                                                   \label{zt:eq1}\\
 s\bar\partial W&=D_1 E_1 P_s^\perp+
 D_1\det\binom{K}{s\partial_{\bar w}\mathcal R}
                      +D_2s\partial_w W .\label{zt:eq2}
\end{align}
In particular the ordinary norms of these right hand sides
are bounded, respectively, by
\begin{align}
 C_\eps R^{\rho-\eps}(j_s+s^\alpha R^{B_*}),\qquad
 C_\eps R^{\rho-\eps}s^{\kappa_1}(j_s+R^{B_*})
                                                   \label{zt:ordinary}
\end{align}
for some $\kappa_1>0$, by \eqref{zw:coeff} and
\eqref{zf:der}. Here and below $j_s$ uses a sufficiently small
fixed loss or a smaller one if needed. Applying the same
Cauchy formula for $W$ in the ordinary joint square norm,
without tests or \eqref{zw:change} gives on a fixed smaller
width
\begin{equation}\label{zt:Wabs}
        \|W\|_{R,s}\le C_\eps R^{-\eps}s^{\kappa_2}
\end{equation}
for $0<s<cR$ and some $\kappa_2>0$. For this estimate the
cutoff term is bounded by
$C_n(s/R)^n R^{\rho+B_*-\eps}$ by \eqref{zt:strong}.
Choose $\kappa_2<\min(\kappa_1,B_*)$ and $n\ge2$.
All the powers $\kappa_j$ here can be fixed independently
of $M$ and of the small losses.

\smallskip\noindent
\emph{Improvement by reflection.}
Suppose for some $0\le p\le\rho+\alpha$ we have
$T_\chi(R)\le C R^p$ at all small widths. Initially $p=0$
suffices. Fix $0<\tau<1/10$ and put
\[
           R_1=R^{1+\tau},\qquad r=R^{1+2\tau}.
\]
In each application of the Cauchy formula we take $n$ sufficiently
large depending on $\tau$. We pass successively to squares of widths $R/2,R/4,R/8$
using cutoffs equal to one on intermediate squares.
The normalization by $R$ is kept until the last step.

For $s\le R_1$ and $|x|<R/2$ we claim
\begin{equation}\label{zt:Kweak}
                 [K]_{R,s}\le C_{\eps,\tau}R^{p-\eps}.
\end{equation}
The boundary contribution, estimated by positivity and
$T_\chi(R)$, has this bound. In \eqref{zt:eq1} replace $D_1$
by $i$ at cost $C_\eps R^{\rho+\alpha-\eps}j_s$ in ordinary
norm. The last term costs $C_\eps s^\alpha R^{\rho+B_*-\eps}$.
Both are summable with bound $C_\eps R^{\rho+\alpha-\eps}$
by Corollary~\ref{fm:ae}, or by \eqref{zw:js}.
The remaining term uses Lemma~\ref{zw:E}. Apply
\eqref{zt:transfer} and sum. The cutoff cost is at most
$C_n(s/R)^n R^{\rho+B_*-\eps}$, which suffices by taking
$n\tau>4$. This proves \eqref{zt:Kweak}.

For $s\le C r$ and $|x|<R/4$, we next claim
\begin{equation}\label{zt:Wweak}
                  [W]_{R,s}\le C_{\eps,\tau}s^{c}R^{p-\eps}
\end{equation}
for some fixed $c>0$ independent of $\tau,p$.
For layers $b_1\le R_1$ in the second Cauchy formula,
\eqref{zt:eq2} gives
\[
 [b_1\bar\partial W]_{R,b_1}\le
               C_{\eps,\tau} b_1^{c_0}R^{p-\eps}
\]
with some $c_0>0$. Indeed on $b_1\ge R^{M/2}$ use
\eqref{zw:J2} for the first term with $D_1$ replaced by $i$.
The error costs at most
$C_\eps R^{\rho+\alpha-\eps} b_1^{\kappa_0}j_{b_1}$.
For the determinant with $D_1=i$ use
\eqref{zt:Kweak} and the $\mathcal T_{b_1}$ bound
$C_\eps b_1^\kappa R^{-\eps}$ for
$b_1\partial_{\bar w}\mathcal R$. The error $O(R^M)$
in the normalized coefficient is harmless by
\eqref{zt:strong}. The $D_1-i$ term has the same required
bound by \eqref{zt:strong}. The $D_2$ term costs at most
$C_\eps b_1^\alpha R^{\rho+B_*-\eps}$. Here one can retain
a factor $b_1^{B_*/2}$ and use $b_1\le R$ on the rest.
On $b_1<R^{M/2}$ use \eqref{zt:ordinary} alone, taking $M$
so large that $b_1^{\kappa_1/2}\le R^4$ there.
The estimates also hold on fixed multiples of the threshold
layers by changing constants.

Use \eqref{zt:transfer} on these layers, choosing
$0<c<\min(c_0,1)/2$. The estimate we use here is
\[
  \sum_{b_1}b_1^{c_0}\min(1,(s/b_1)^{n-\gamma})
                              =O(s^c).
\] For $b_1>R_1$ the ordinary bound in
\eqref{zt:ordinary} suffices since $s/R_1\le C R^\tau$.
For instance retain $s^c$ by writing
$(s/b_1)^n\le s^c R_1^{-c}(s/b_1)^{n-c}$ and take
$(n-c)\tau>6$. The cutoff error is smaller by the same
argument. There is no boundary term. This gives
\eqref{zt:Wweak}.

\smallskip\noindent
\emph{The scalar.}
Set $T=\mathcal R^*/|\mathcal R|^2$, $m_0=KT$, and
$P=\bar\partial\mathcal R$. Then
\begin{equation}\label{zt:scalar}
 \bar\partial m=(\bar\partial a)m_0+
   a\left((\bar\partial K)T-m_0 PT+
      (K-m_0\mathcal R)
            \frac{\bar\partial\mathcal R^*}{|\mathcal R|^2}\right).
\end{equation}
The last difference equals $W$ times the row
$(\overline{\mathcal R_2},-\overline{\mathcal R_1})/
|\mathcal R|^2$.
We have $a=1+O(R^\alpha)$ and
$s|\bar\partial a|\le C s^\alpha$. Also
$sP=D_1s\partial_{\bar w}\mathcal R+
D_2s\partial_w\mathcal R$, and the analogous chain rule
holds for $s\bar\partial\mathcal R^*$.
Thus \eqref{zt:ordinary}, \eqref{zt:strong} and
\eqref{zt:Wabs} imply integrability of the derivative up
to the lower edge. This also follows for almost every
individual line by Fubini.

Write $m_\chi(\zeta)=\int\chi(z)m(z,\zeta)\,dA_z$.
On $R^{M/2}\le s\le C r$ and $|x|<C r$, the normalized
$L^2$ norm of $s\bar\partial m_\chi$ with denominator $Rs$
is at most
\begin{equation}\label{zt:sbound}
 C_{\eps,\tau}\left(R^{\rho+\alpha-\eps}+s^{c'}R^{p-\eps}\right)
\end{equation}
for some fixed $c'>0$. Indeed the terms containing
$\bar\partial a$ or $D_2$ cost at most
$C_\eps s^\alpha R^{\rho+B_*-\eps}$ in ordinary norm.
Replacing $aD_1$ by $i$ in the remaining terms costs at most
$C_\eps R^{\rho+\alpha-\eps}(j_s+R^{B_*})$ by
\eqref{zt:strong} and \eqref{zw:coeff}. Now use
\eqref{zw:J} with $T$ in the test, \eqref{zt:Kweak} with
the coefficient containing $s\partial_{\bar w}\mathcal R$,
and \eqref{zt:Wweak} with the bounded scaled derivative of
the conjugate row. Each coefficient satisfies the required
horizontal estimate by Section~\ref{zw:sec}. All discarded
coefficient errors have at least the factor $R^M$ against
the ordinary bounds. On $s<R^{M/2}$ the ordinary estimates
give a bound $C_\eps R^{-\eps}s^{c''}$ for some $c''>0$
by \eqref{zt:ordinary}, \eqref{zt:Wabs} and \eqref{zt:scalar}.
Choose $M$ once sufficiently large to have
$M c''/4>4$ as well as all previous requirements.
The powers in the ordinary estimates are independent of $M$.

Reflect $m_\chi$ by conjugation across the real axis.
The common sequence of heights chosen above gives one-sided
boundary density $(i/2)\int\chi m^\partial\,dA_z$. Since the
trace is real, the reflected term from below cancels this
density.
For any
\[
              0<q<\min(\rho+\alpha,p+c')
\]
there is a $\theta>0$ such that
\begin{equation}\label{zt:mt}
 \sum_{j\ge0}2^{j\theta}
 \left(\frac1{r s_j}\int_{-r}^r\int_{s_j/2}^{s_j}
                 |y\bar\partial m_\chi|^2\,dy\,dx\right)^{1/2}
                  \le C_q r^q,\qquad s_j=2^{-j}r.
\end{equation}
In fact the change of normalization costs $(R/r)^{1/2}
=R^{-\tau}$. First choose $\tau,\eps$ so small that
$\min(\rho+\alpha,p+c')-\eps-\tau>(1+2\tau)q$.
There are $O_M(1+|\log R|)$ layers in \eqref{zt:sbound},
where the weights cost at most $R^{-M\theta/2}$.
Choose $\theta$ sufficiently small and sum the remaining
geometric series using $\theta<c''/2$. This gives
\eqref{zt:mt} for every small $r$ since $R=r^{1/(1+2\tau)}$.
In particular the function being estimated does not change
when the auxiliary factors $G_R$ change.

Since $q<\rho+\alpha<2$ by \eqref{red:rates}, we may
apply \eqref{fg:real} with the derivative bound \eqref{zt:mt}. The vanishing in \eqref{fg:van} follows
from $|m|\le C |K^0|$ and \eqref{jk:bound}. The $L^2$ trace
is $\int\chi m^\partial\,dA_z$ by the common sequence above,
so it is nonnegative. We obtain $T_\chi(r)\le C_q r^q$.

Starting from $p=0$, finitely many increments smaller than
$c'$ give every exponent below $\rho+\alpha$. This proves
the proposition.
\end{proof}

\section{Layers close to the boundary}
\label{dk:sec}

The real coordinates $(x,y)$ here are those of
$w=\mathcal E c_z(x+iy)$, so the boundary parameter $x$ is
the same on all lines. Use the notation $K^0,U_r,\rho$ of
Lemma~\ref{jk:main}, $D_r=r^{1+\alpha}$ and
$\Lambda(r)=1+|\log r|$. Fix a closed subdisc $K'$ of the
parameter disc with a fixed margin. Use the trace $m^\partial$ of Section~\ref{zt:sec}.
Put
\[
 \mathcal A_{r,s}(H)=\frac1{rs}\int_{K'}\int_{-r}^r
               \int_{s/2}^s H\,dy\,dx\,dA_z .
\]
Fixed enlargements are allowed. As in Lemma~\ref{jk:main},
for every $\eps>0$ we have
\begin{equation}\label{dk:hopf}
 \sup_{z\in K',\, |x|\le Ar,\,0<y\le Ar} U
       \le C\Lambda(r)^C U_r\le C_\eps r^{\rho-\eps}.
\end{equation}

\begin{proposition}\label{dk:main}
Fix $C_0>1$. For $0<s\le C_0 D_r$ we have
\begin{equation}\label{dk:small}
 \mathcal A_{r,s}(V_0^\sigma |K^0|)
       \le C_\eps (r/U_r)^\sigma r^{\rho+\alpha-\eps}.
\end{equation}
One can
sum the left hand side in the indicated range of dyadic heights
with an extra factor $s^{-\theta}$ for some $\theta>0$ depending
on $\eps$.
\end{proposition}

\begin{proof}
By Proposition~\ref{zt:mass} with $\chi=1$ on $K'$,
positivity and Cauchy--Schwarz give
\begin{equation}\label{dk:bd}
       \int_{-r}^r\int_{K'} m^\partial(z,x)\,dA_z\,dx
            \le C_\eps r^{1+\rho+\alpha-\eps}.
\end{equation}

\smallskip\noindent
\emph{The local representation.}
Work in the complex $w$ plane and extend $K^0$ by zero across
the boundary. Locally its distributional $\partial_{\bar w}$
is the sum of an interior density $f$ and a boundary measure
$\omega$ with
\[
              |f|\le C UJ/y,\qquad
              |d\omega|\le C m^\partial(z,x)\,dx .
\]
Only $\widehat\ell$ is differentiated in the interior, since
$gY$ is holomorphic on the line. The integrability of this
derivative follows from Corollary~\ref{fm:ae}. Integrate by
parts above the sequence of straightened heights given on
this line by \eqref{trace:heights}. The derivatives
of the curves converge uniformly, and the horizontal values
converge in $L^1$ along this sequence by the square bound
and the angular limits.

Multiply this extension by a smooth cutoff in $w$ supported
on $|w|<A_1 r$ and equal to one on $|w|\le A_1 r/2$, with
derivative bounded by $C/r$. Take $A_1$ sufficiently large.
Write the product as the Cauchy integral of its distributional
derivative. For the cutoff error set
\begin{equation}\label{dk:tail}
 E_r(z)=\frac1{r^2}\int_{|w|<A_1r} |K^0(z,w)|\,dA_w,\qquad
 \int_{K'} E_r\,dA_z\le C_\eps r^{\rho+B_*-\eps}.
\end{equation}
The inequality follows by Cauchy--Schwarz and
\eqref{jk:bound} on successive layers of the enlarged box.

For $\xi=\mathcal E c_z(X+iY)$ with $|X|\le r$ and $Y\asymp s$,
take $\xi^-=c_z(X)-Y$ outside the domain. Both points lie in
the disc $|w|<A_1r/4$. Their distance
is $O(s)$ and the distance of $\xi^-$ to the graph is comparable
to $s$. Subtracting the value at $\xi^-$ gives
\begin{align}
 |K^0(\xi)|&\le C\left(T_s(z,X)+I_s(z,\xi)+(s/r)E_r(z)\right),
                                     \label{dk:repr}\\
 T_s(z,X)&=\int_{|x|\le Cr}
       \frac{s\,m^\partial(z,x)}{s^2+(X-x)^2}\,dx,\nonumber\\
 I_s(z,\xi)&=\int_{\substack{|\eta|\le A_1r\\ \eta\ {\rm inside}}}
  \frac{s}{|\xi-\eta|(|\xi-\eta|+s)}
         \frac{U(\eta)J(\eta)}{y(\eta)}\,dA_\eta .\nonumber
\end{align}
Here $y(\eta)$ denotes the straightened height.
The kernel bound uses $|\xi^--\eta|\ge c(s+|\xi-\eta|)$
for interior sources. On the support of the derivative of
the cutoff the difference of the two kernels is $O(s/r^2)$,
giving the indicated error. For boundary sources the bi-Lipschitz
property supplies the additional lower bound on $|\xi-\eta|$.

\smallskip\noindent
\emph{The interior potential.}
For each small $\delta>0$ we obtain
\begin{equation}\label{dk:gain}
 \mathcal A_{r,s}(V_0^\sigma I_s)
       \le C_\delta s^{\sigma-\delta}
                               r^{\rho\beta+B_*-\delta}.
\end{equation}
We give the kernel estimate for all $0<s\le r$, since
we shall use it again. Fix $z$ and the source $\eta$,
$|\eta|\le A_1 r$, and integrate over the layer
$|X|<r$, $s/2<Y<s$. We claim that
\begin{equation}\label{dk:kernel}
 U(\eta)\int_{\text{layer}}
  \frac{s V_0(\xi)^\sigma}
       {|\xi-\eta|(s+|\xi-\eta|)}\,dA_\xi
 \le C_\eps\Lambda(s)^C s^{1+\sigma}
                                  r^{\rho\beta-\eps}.
\end{equation}
We may use either physical or straightened coordinates for
both points by uniform bi-Lipschitz comparison. On
$|\xi-\eta|<c s$, for sufficiently small $c$, depths are
comparable to $s$. The logarithmic comparisons in
the local estimates of Section~\ref{fh:sec} give
\[
 V_0(\xi)^\sigma U(\eta)\le
 C\Lambda(s)^C s^\sigma U(\eta)^\beta
       \le C_{\delta'}\Lambda(s)^C s^\sigma r^{\rho\beta-\delta'}.
\]
The kernel integrates to at most $Cs$ on that disc.
For the remaining annuli $|\xi-\eta|\asymp l$, $cs\le l\le Cr$,
use the transverse box centred at the boundary parameter
of $\eta$ with width $C'l$. Both the source and all the
destinations under consideration lie in this box. Write $u_l'$
for $U$ at height $l$ over its centre. The local estimates of Section~\ref{fh:sec} apply with uniform constants on these translated boxes.
Indeed its comparison arguments in the conformal coordinate
are invariant under real translations and the bi-Lipschitz
comparison is uniform. Thus
\[
 U(\eta)\le C\Lambda(l)^C u_l',\qquad
 \int_{\text{destinations on the annulus}} V_0^\sigma\,dA_\xi
             \le C\Lambda(l)^C ls(l/u_l')^\sigma .
\]
By \eqref{dk:hopf}, $u_l'\le C_{\delta'}r^{\rho-\delta'}$.
Multiplying by the kernel bound $Cs/l^2$ shows that
the integral on this annulus, including the factor $U(\eta)$,
is at most
\[
 C_{\delta'}\Lambda(s)^C s(s/l) l^\sigma r^{\rho\beta-\delta'}.
\]
The sum is at most $C_{\delta'}\Lambda(s)^C
s^{1+\sigma} r^{\rho\beta-\delta'}$, since $\sigma<1$.
This proves \eqref{dk:kernel}. Integrate now against
$J(\eta)/y(\eta)$ and in $z$, using
the family estimate of Corollary~\ref{fm:ae}. Division by $rs$ gives
\eqref{dk:gain}, after decreasing the preliminary losses.
This suffices for \eqref{dk:small}. Indeed
$s\le C_0 r^{1+\alpha}$, $U_r\le C_{\delta'}r^{\rho-\delta'}$
and
\[
 B_*+(1+\alpha)\sigma-(\alpha+\sigma)
     =\frac{\alpha(\alpha^2+2\alpha-1)}{2(1+\alpha)}>0 .
\]

For the last term of \eqref{dk:repr}, apply
the local estimates of Section~\ref{fh:sec} on each line and \eqref{dk:tail}.
This gives
\[
 \mathcal A_{r,s}\big(V_0^\sigma (s/r)E_r\big)
       \le C_\delta (r/U_r)^\sigma(s/r) r^{\rho+B_*-\delta},
\]
which suffices throughout the same range.

\smallskip\noindent
\emph{The boundary potential.}
For $s\le C_0D_r$ use \eqref{dk:repr} with $T_s$ replaced
by $\min(T_s,|K^0|)$, increasing the overall constant if
necessary. Since $|g|V_0\asymp v$, we have
$V_0|K^0|\le C v(|Y_2|+|\widehat\ell|\,|Y_1|)$. Apply
\eqref{fm:Y} with $s\le C_0 D_r$, \eqref{fm:ell} and
$v\|Y\|\le C$ to obtain
\[
 \mathcal A_{r,s}(V_0 |K^0|)\le C_\delta r^{-\delta}D_r .
\]
On the other hand $\mathcal A_{r,s}(T_s)\le
C_\delta r^{\rho+\alpha-\delta}$ by \eqref{dk:bd}. Thus
\begin{align*}
 \mathcal A_{r,s}\big(V_0^\sigma \min(T_s,|K^0|)\big)
 &\le \mathcal A_{r,s}(V_0|K^0|)^\sigma
                   \mathcal A_{r,s}(T_s)^\beta\\
 &\le C_\delta r^{\rho\beta+\alpha+\sigma-\delta},
\end{align*}
where $(1+\alpha)\sigma+\alpha\beta=\alpha+\sigma$.
This proves the first assertion.

Finally $|K^0|\le C U y^{-\beta}$ by \eqref{jk:point},
so $V_0^\sigma|K^0|\le C y^{\sigma^2}|K^0|^\beta$.
The unweighted averages of $|K^0|$ are uniformly bounded
by Lemma~\ref{jk:main}. Thus the left side of
\eqref{dk:small} is also bounded by $C s^{\sigma^2}$. The
factor $(r/U_r)^\sigma r^{\rho+\alpha}$ is bounded below
by $c r^3$ since $U_r\le C$. Interpolate the two bounds
giving the last one a sufficiently small positive weight
and then take $\theta>0$ smaller than the resulting power
of $s$. Summation with a smaller initial loss proves the
final assertion.
\end{proof}

\section{Layers admitting a fixed horizontal disc}\label{top:sec}

\begin{proposition}\label{top:prop}
For each $\eps>0$ and all sufficiently small $r$ we have
\begin{equation}\label{top:aim}
 \mathcal A_{r,s}(V_0^\sigma |K^0|)
      \le C_\eps (r/U_r)^\sigma r^{\rho+\alpha-\eps},
                       \qquad C_0 D_r\le s\le r .
\end{equation}
The constant $C_0$ is sufficiently large, fixed independently
of $r$. It can be enlarged on any fixed enlargement in $x$.
\end{proposition}

\begin{proof}
First we need an integral estimate for translations in $z$.
Write $\Delta_h^z q=q(z+h)-q(z)$ with $\zeta$ fixed. For
$|h|\le\lambda$ less than a fixed small constant,
\begin{equation}\label{top:high}
 \mathcal A_{r,s}(|\Delta_h^z\widehat\ell|)
   \le C D_r \left(\lambda\log(2/\lambda)+r^\alpha\right).
\end{equation}
To see this use the flux formula of Lemma~\ref{lhflux}.
In it write $p=\nabla_z r$ for the real gradient, $b'=r_S$,
$a'=p/(1-ib')$, and let $\mu$ be the nonnegative divergence
of $((1+ib')a',b'|a'|^2)$. On a larger chart and $|S|\le Cr$,
\[
 \int d\mu\le C rD_r,\quad
 \int |p|^2\,dA_z\,dS\le C r D_r^2,\quad
 |(1+ib')a'-p|\le C r^\alpha |p|
\]
by Lemma~\ref{lhenergy}. Hence $\Delta_z r$ is the sum of $\mu$,
a horizontal divergence with vector of size at most
$Cr^\alpha|p|$, and $-\partial_S(b'|a'|^2)$.
Apply the transverse convolution defining $A$ and then
a smooth horizontal cutoff equal to one on the discs in use.
After the product rule we have
\[
             \Delta_z(\chi_1 A)=f_1+\operatorname{div}_z f_2 .
\]
Here the average in $x,y$ of the total variation in $z$ of
$f_1$ is at most $C(D_r+r^\alpha D_r^2/s)\le C'D_r$.
Indeed convolution of $\mu$ costs $C D_r$ after this averaging,
the differentiated transverse kernel costs $C/s$ times
$r^\alpha D_r^2$, and the cutoff terms use the bounds for
$r,p$ and the horizontal error. The normalized joint square
norm of $f_2$ is at most $C r^\alpha D_r$.

Convolve with the gradient of $(2\pi)^{-1}\log|z|$ in the
plane. Its translation difference on a fixed bounded disc
has $L^1$ norm at most $C\lambda\log(2/\lambda)$, by splitting
at distance $2\lambda$ and integrating $C\lambda/|z|^2$
outside. On the divergence term the operator has bounded
$L^2$ norm by the Fourier multiplier $\xi_i\xi_j/|\xi|^2$.
The representation follows first for smooth compactly supported
data and then by smoothing in $z$. This proves
\eqref{top:high} for $A_z$. The difference between
$\widehat\ell$ and $-2A_z$ has normalized square norm at most
$Cr^\alpha D_r$ since $\ell+2r_z=-i r_S\ell$.
This proves \eqref{top:high}.

\subsection*{An estimate for the smoothed integral}
Fix $0<\tau<1/10$ and write $r=R^{1+\tau}$. Use the factors
and test radii for the outer width $R$, with $\chi$ equal
to one on a neighbourhood of $K'$ and supported in a slightly
larger parameter disc. The maximum in $U^+$ is taken over
a further fixed enlargement.

Take destination points $\xi=X+iY'$ in $|X|\le r$,
$s/2\le Y'\le s$. Use a fixed $z_0$ and denote by $v_*,U_*,V_*$
the values of $v,U,V_0$ at $(z_0,\xi)$.
At each such $\xi$ the values over the whole parameter disc
of each of these quantities differ by at most powers of
$\Lambda(r)$. Indeed $w=\mathcal E c_z(\xi)$ differs from
$Y'-iX$ by at most $C D_r$. A vertical adjustment and then
the full horizontal disc at that fixed $w$ have depth
comparable to $s$, since $C_0$ is large. Use the same
comparisons as in \eqref{red:U}. In particular
\begin{equation}\label{top:mom}
 \left(\frac1{rs}\int_{|X|<r}\int_{s/2}^s V_*^{2\sigma}
                      \,dY'\,dX\right)^{1/2}
                      \le C_\eps r^{-\eps}(r/U_r)^\sigma
\end{equation}
by Lemma~\ref{fh:local}.

For each $\xi$ let $\phi_\xi$ satisfy
$\|\phi_\xi\|_\infty\le1$ and
$\lambda^\gamma\phi_\xi\in C\mathcal T_s$ with
\[
           \lambda=c_2 (s/r)^\alpha .
\]
We take $c_2$ small enough that $\chi=1$ throughout the
$c_2$ neighbourhood of $K'$.
We claim that for every prescribed $\eps>0$, choosing
$\tau$ sufficiently small,
\begin{equation}\label{top:weak}
 \frac1{rs}\int_{|X|<r}\int_{s/2}^s V_*^\sigma
       \left|\int\chi(z)\phi_\xi(z) K(z,\xi)\,dA_z\right|
       dY'\,dX
       \le C_\eps r^{\rho+\alpha-\eps}(r/U_r)^\sigma .
\end{equation}
All the bounds below apply also to the pointwise supremum
over the indicated tests.

Use the Cauchy formula of Section~\ref{zt:sec} on the outer
box of width $R$, with $n\tau>8$. For the boundary term
use just the supremum bound of the test. The kernel
\eqref{zt:ker} on the axis is bounded by the Poisson kernel
times a constant. By Proposition~\ref{zt:mass} and Young's
inequality the normalized $L^2$ norm on the destination layer
is at most
\[
        C_{\eps'}(R/r)^{1/2}R^{\rho+\alpha-\eps'}
\]
before multiplying by $V_*^\sigma$. The cutoff term is
bounded by $C_n(s/R)^n R^{\rho+B_*-\eps'}$ in the same norm,
by \eqref{zt:strong}. Use \eqref{top:mom} in both cases.
In \eqref{zt:eq1} the term with $D_2$ has ordinary joint
square norm on a layer of height $b_1$ at most
$C_{\eps'} b_1^\alpha R^{\rho+B_*-\eps'}$, and the term with
$D_1-i$ at most $C_{\eps'}R^{\rho+\alpha-\eps'}j_{b_1}$.
The same ordinary Cauchy estimates, summed over these layers,
give $C_{\eps'}(R/r)^{1/2}R^{\rho+\alpha-\eps'}$ or better,
using only $\|\phi_\xi\|_\infty\le1$.

It remains to estimate the integral with $i E_1P_{b_1}/b_1$.
On a dyadic source layer put
\[
          L(\eta)=A_{b_1}(E_1P_{b_1})(\eta)/U^+(\eta).
\]
By \eqref{zw:change}, its contribution in absolute value
before the destination integration is at most
\begin{equation}\label{top:pot}
 C_n\lambda^{-\gamma}\!
 \int
 \frac{s}{|\xi-\eta|(s+|\xi-\eta|)}
             U^+(\eta)L(\eta)\,\frac{dA_\eta}{y}.
\end{equation}
Indeed when $b_1>4s$, the loss
$(b_1/s)^{\gamma}$ is absorbed by the higher
power in \eqref{zt:ker}. On the other layers the comparison
is bounded. From \eqref{top:localJ},
\[
                \int L(\eta)\,\frac{dA_\eta}{y}
                        \le C_{\eps'}R^{1+\alpha-\eps'}.
\]

For each $\eta$ the integral in $\xi$ of the kernel of
\eqref{top:pot} times $V_*^\sigma U^+(\eta)$ over the
destinations is at most
\[
                  C_{\eps'} s^{1+\sigma}
                                  R^{\rho\beta-\eps'} .
\]
Indeed fix a parameter attaining $U^+(\eta)$ on the
enlarged closed disc. At every destination over $|X|\le r$,
$V_*$ and $V_0$ on this line differ by at most logarithmic
factors since $s\ge C_0D_r$. Apply \eqref{dk:kernel} on the
line with outer width $R$ in straightened coordinates and
restrict the integral to the destination layer. The logarithms
are absorbed by decreasing the preliminary losses, since
$s\ge C_0r^{1+\alpha}$.

Consequently the weighted normalized contribution of
\eqref{top:pot} is at most
\[
       C_{\eps'}(R/r)\lambda^{-\gamma}s^\sigma
                                 R^{\rho\beta+\alpha-2\eps'} .
\]
The important inequality here is
\[
      \lambda^{-\gamma}s^\sigma
         =c_2^{-\gamma} r^\sigma(s/r)^{\sigma-\alpha\gamma}
         \le C r^\sigma,
\]
since $\sigma=\alpha\beta$ and $\beta>\gamma$. By \eqref{red:U},
$r^{\rho\beta+\alpha+\sigma}\le
C_{\eps'} r^{\rho+\alpha-\eps'}(r/U_r)^\sigma$.
All the factors from $R/r$ and changing $R$ to $r$ in
bounded powers cost at most $r^{-C\tau}$ with absolute $C$.
Taking first $\tau$ and then $\eps'$ sufficiently small proves
\eqref{top:weak}.

\subsection*{Removal of the horizontal smoothing}
We now use holomorphy in $z$ on these layers. At fixed $\xi$ put
\[
        Q(z,\xi)=\frac{v_*}{s}
                \big(Y_2(z,w)+\widehat\ell(z,w)Y_1(z,w)\big),
              \qquad w=\mathcal E c_z(\xi).
\]
Here the notation $w$ in a row means evaluation at the
corresponding point of the chart. We have
$|Q|\asymp |K^0|/U_*$ up to powers of $\Lambda(r)$.
Thus it suffices to estimate
\[
 I=\frac1{rs}\int_{|X|<r}\int_{s/2}^s
               V_*^\sigma U_*\int_{K'}|Q(z,\xi)|\,dA_z\,dY'\,dX .
\]
Let $Q_\lambda$ be the convolution of $Q$ in $z$ with a
smooth radial probability kernel of radius $\lambda$.

For each component its $L^1(K')$ norm after convolution
is a pairing of the original component with a function of
modulus at most one and gradient at most $C/\lambda$, supported
where $\chi=1$. Indeed convolve the conjugate phase of the
smoothed component times the indicator of $K'$ with the
reversed kernel.
Multiplying this test by
\[
                    U_* v_* /(s G_R(z,w))
\]
gives the test for $K$. Its modulus is $O_{\eps'}(r^{-\eps'})$
by horizontal comparison of $b$, and its bound in $\mathcal T_s$
is $C_{\eps'}r^{-\eps'}\lambda^{-\gamma}$ by
Proposition~\ref{zf:main} and $L_s\le C$. The discarded error
of size $O_{\eps'}(r^{-\eps'}R^M)$ costs less than the desired
bound by \eqref{zt:strong} and \eqref{top:mom}. Hence
\eqref{top:weak} estimates the contribution from $Q_\lambda$
to $I$ by the right hand side of \eqref{top:aim}.
For a prescribed final loss $\eps$, choose $\tau$ and the
preliminary losses above so that this last estimate has loss
at most $\eps/2$. Keep $\tau$ fixed in what follows.

For the remaining difference we give the estimates at fixed
$\xi$. Write $w_*=Y'-iX$. On $|w-w_*|\le C D_r$ we have
\begin{equation}\label{top:hol}
 v_* (|Y_1|+|\partial_z Y_1|+s|\partial_w Y_1|
                           +|\partial_w Y_2|+|\partial_z\partial_w Y_2|)\le C_\eta r^{-\eta}
\end{equation}
on smaller parameter discs, for every $\eta>0$. Indeed
$v\|Y_1\|\le C$ and $v|Y_2|\le C_\eta r^{-\eta}s$ by \eqref{fm:Y}, with arbitrarily small preliminary loss. Use the
depth comparison and Cauchy's inequalities on a polydisc with
a fixed horizontal radius and vertical radius $c s$.

For fixed $\xi$ the function $Y_2(\cdot,w_*)$ is holomorphic
on the larger parameter disc. By the mean value property it
is reproduced by our radial convolution on $K'$. Thus for
the $Y_2$ term only the differences of
\[
     E(z)=Y_2(z,w(z))-Y_2(z,w_*),\qquad
                   w(z)=\mathcal E c_z(\xi),
\]
remain to be estimated. For $|h|\le\lambda$ we have
$\|\Delta_h^z w\|_{L^2_z}\le C|h|D_r$ and
$\|\widehat\ell\|_{L^2_z}\le C D_r$ by \eqref{fm:ell} and
integration of the horizontal gradient on segments. In
$E(z+h)$ first replace $w(z+h)$ by $w(z)$ and then integrate
the mixed derivative in \eqref{top:hol} over the two
segments from $z$ to $z+h$ and from $w_*$ to $w(z)$. Since
$|w(z)-w_*|\le C D_r$, we obtain
\[
 \frac{v_*}{s}\|\Delta_h^z E\|_{L^1_z}
 \le C_\eta r^{-\eta}s^{-1}
    \big(\|\Delta_h^z w\|_{L^1_z}+|h|D_r\big)
 \le C'_\eta r^{-\eta}\lambda D_r/s .
\]
For the product $\widehat\ell Y_1$ the
difference on $Y_1$ costs, after multiplication by $v_*/s$,
at most
\[
       C_\eta r^{-\eta}\lambda(D_r/s+D_r^2/s^2)
                \le C'_\eta r^{-\eta}\lambda D_r/s
\]
by \eqref{top:hol} and Cauchy--Schwarz. The difference on
$\widehat\ell$ uses \eqref{top:high} after averaging in
$X,Y'$. In these error terms we may bound
\[
       V_*^\sigma U_*\le C_\eta s^\sigma r^{\rho\beta-\eta}
\]
by \eqref{red:U}. Integrating the differences against the
smoothing kernel gives
\begin{align*}
     I&\le C_{\eps,\tau}r^{\rho+\alpha-\eps/2}(r/U_r)^\sigma
       \\
 &\quad + C_\eta r^{\rho\beta-\eta}
                    D_r s^{-\beta}(\lambda+r^\alpha).
\end{align*}
Here logarithms are absorbed by taking smaller preliminary
losses. Since $\alpha>\beta$ and $s\ge C_0 D_r$,
\begin{align*}
 D_r s^{-\beta}\lambda
     &=c_2 r^{\alpha+\sigma}(s/r)^{\alpha-\beta}
       \le C r^{\alpha+\sigma},\\
 D_r s^{-\beta}r^\alpha&\le C r^{2\alpha}
                                      \le C r^{\alpha+\sigma}.
\end{align*}
Take $\eta$ sufficiently small and use \eqref{red:U} as in
the proof of \eqref{top:weak}. The comparison between $|Q|$
and $|K^0|/U_*$ costs only logarithmic factors, proving
\eqref{top:aim}.
\end{proof}

Apply Propositions~\ref{dk:main} and~\ref{top:prop} with
$\eps/2$ in place of $\eps$. There are $O(\Lambda(r))$
dyadic heights between $C_0D_r$ and $r$, and on these
layers $s^{-\theta}\le C r^{-(1+\alpha)\theta}$. Taking
$\theta$ smaller if necessary so that $(1+\alpha)\theta<\eps/2$,
we can sum over both ranges. Multiplication by $r$ gives
\eqref{red:goal} with $R=r$.

\section{The contradiction on a transverse line}\label{end:sec}
\begin{proof}[Proof of Theorem~\ref{main}]
We finish the argument under the assumption of failure of
bi-H\"older extension made in Section~\ref{red:sec}. By \eqref{red:goal}, Chebyshev's
inequality at dyadic $r$ with an extra loss $r^{-\eps}$
and summation show that on almost every line, for each
$\eps>0$ and some $\theta>0$,
\begin{equation}\label{end:line}
 \int_{|x|<r,\,0<y<r} y^{-1-\theta}V_0^\sigma|K^0|\,dA_\zeta
       \le C_{z,\eps}r^{1+\rho+\alpha-\eps}(r/U_r)^\sigma .
\end{equation}
Use a countable sequence of losses, and pass between consecutive
dyadic scales by fixed enlargements and the logarithmic
comparison for $U_r$. Choose one such line satisfying the
conclusions of Corollary~\ref{fm:ae}, Proposition~\ref{fm:trace}
and Lemma~\ref{jk:main}. In particular we have the conformal
heights of \eqref{trace:heights} with bounded horizontal
$L^2$ norms on a fixed interval.
From now on use the conformal coordinate of Section~\ref{fh:sec}
on this fixed line, with the same letter $\zeta$ for that
coordinate. Estimate \eqref{end:line} persists by bi-Lipschitz
comparison. Use now $U_t,v_t$ at $\zeta=it$ on this line,
which changes their physical central values by at most
logarithmic factors. In particular \eqref{red:rates} holds.

Let $R_0$ denote
the more precise row of Proposition~\ref{lf:main}, with a small
parameter $\eta>0$. It satisfies
\[
 |R_0|\asymp1,\quad
 y|R_0(h\circ\Phi)_w|\le C_\eta y^{-\eta}v,\qquad
 y|\bar\partial R_0-c R_0|\le C_\eta y^{-\eta}v^\sigma,
 \quad y|c|\le C y^\kappa .
\]
Here the conformal change is included in $c$ and
$\bar\partial$. Moreover
$v\|Y\Pi_{R_0}\|\le C_\eta y^{-\eta}v^\sigma V$
by \eqref{lf:sharp}. Take the determinant
$W_0=\det\binom{K^0}{R_0}$ and
$Z=e^{-C_1}g^{-\sigma}W_0$ with $\bar\partial C_1=c$,
$C_1$ bounded and continuous, obtained by a local Cauchy
integral, since the mass of $|c|$ on balls of radius $u$ is
$O(u^{1+\kappa})$. We have
\begin{equation}\label{end:dz}
 y|\bar\partial Z|
        \le C_\eta y^{-\eta}
                 \left(y^\sigma U^\beta J+ V_0^\sigma |K^0|\right).
\end{equation}
Indeed differentiate the two rows in turn, using the
projected velocity estimate for the first one and
$v/|g|\asymp V_0$ for the second.

Take $\eta$ sufficiently small compared with $\theta$
in \eqref{end:line}. The second term is covered by that
estimate. For the first, Corollary~\ref{fm:ae} bounds the
normalized square norm of $J$ at height $s$ on this line
by $C_\eta r^{(1+\alpha)/2}s^{(\alpha-1)/2-\eta}$.
Since $\sigma+(\alpha-1)/2>0$, summation using
\eqref{red:U} gives
\[
 \int_{|x|<r,\,0<y<r}|\bar\partial Z|\,dA_\zeta
 \le C_\eps r^{1-\eps}
 \left(r^{\alpha+\sigma+\rho\beta}
             +(r/U_r)^\sigma r^{\rho+\alpha}\right).
\]
Here and below we may choose the parameter in the row
arbitrarily small before fixing the line estimates.
The zero extension of $Z$ below the interval has precisely
this interior derivative extended by zero. Indeed
$|g|^{-\sigma}|W_0|\le C_\eta y^{-\beta-\eta}$ by \eqref{lf:scaled}.
Choose $\eta<1-\beta$. Use the bounded
holomorphic approximants to $g^{-\sigma}$ of Lemma~\ref{lf:outer},
dominated in modulus by $|g|^{-\sigma}$. For each of them
the boundary term vanishes by the zero $L^1$ trace of $W_0$
along the heights chosen above. Indeed $R_0$ and the row
of Proposition~\ref{fm:trace} differ by $o(1)$, and
$K^0$ is obtained from the row there by division by
$\widehat L_2$. Thus $W_0$ has zero angular limit almost
everywhere and the bounded horizontal square norms imply
the $L^1$ convergence. Pass to the limit by
the displayed integrability and \eqref{end:dz}.

Choose a sequence $t_j\downarrow0$ with $U_{t_j}=t_j^{\rho+o(1)}$
and write $t=t_j$. If $r\ge t$
is small, the local Hopf estimate gives
$U_r\ge c\Lambda(r)^{-C}U_t$. Put $P_0=\alpha+\sigma+\rho\beta$.
Thus on all such squares
\[
 \int_{|x|<r,\,0<y<r}|\bar\partial Z|\,dA_\zeta
 \le C_\eps r^{1+P_0-2\eps}(r/t)^{\rho\sigma}t^{-\eps}.
\]
Apply \eqref{zt:ker} with $n=3$ to a fixed cutoff times
the zero extension of $Z$. We claim that
\[
                 \av_{|\zeta-it|<t/4}|Z|
                            \le C_\eps t^{P_0-3\eps}.
\]
Indeed the absolute kernel has mean at most $C/t$ on the
indicated disc for sources in the square of radius $8t$.
For sources on the remaining dyadic annuli of radius $r$
it is at most $Ct^3r^{-4}$. Multiplication by the preceding
mass bound and summation give the assertion since
$P_0+\rho\sigma=\alpha+\sigma+\rho<5/2$. The cutoff
derivative contributes only $O(t^3)$.

On $|\zeta-it|<t/4$ the two depths and the weights in the
estimates vary by at most logarithmic factors in multiplicative
form. As $|g|\asymp Uv/y$, the last bound and \eqref{fg:K}
give, with arbitrarily small losses,
\[
 \av |W_0|\le C_\eps U_t v_t^\sigma t^{\alpha-\eps},
 \qquad
 \av |K^0|\le C_\eps U_t t^{B_*-\eps}.
\]
For the first inequality we used
$P_0-\sigma=\alpha+\rho\beta$ and
$t^{\rho\beta}U_t^\sigma=U_t\,t^{o(1)}$.
The identity $Y(h\circ\Phi)_w=(0,1)^t$ gives
$K^0(h\circ\Phi)_w=g$. The component of $K^0$ along $R_0$
has coefficient $O(|K^0|)$, and the remaining row has size
$O(|W_0|)$. By the estimate for $R_0(h\circ\Phi)_w$ above and
$|(h\circ\Phi)_w|\le C/t$ we obtain
\[
            Uv\le C t|g|\le C_\eta t^{-\eta}v |K^0|
                                      +C|W_0|.
\]
Taking averages and cancelling
$U_t$ gives, after renaming the arbitrarily small losses,
\[
              v_t\le C_\eps
                  \left(t^{B_*-\eps}v_t+
                               t^{\alpha-\eps}v_t^\sigma\right).
\]
For $0<\eps<B_*$ absorb the first term for all large $j$.
Then $v_t^{1-\sigma}\le 2C_\eps t^{\alpha-\eps}$.
Divide the logarithmic inequality by $\log t<0$ and let
$\eps$ decrease to zero after taking the lower limit. We obtain
\[
       \liminf_{j\to\infty}\frac{\log v_{t_j}}{\log t_j}
                    \ge \frac{\alpha}{1-\sigma}
                    =\alpha(1+\alpha)>1 .
\]
This contradicts \eqref{red:rates}. The first conclusion
of Theorem~\ref{main} follows, and the distance comparison
is now a consequence of Lemma~\ref{criterion}.
\end{proof}

\bigskip
\appendix
\section{The Levi inequality and transverse differences}\label{lhsection}

Write $z=x_1+i x_2$, $w=u+is$ and work in a graph
$u>r(z,s)$ of a pseudoconvex domain. We take
$\varphi=r-u$ and use the notation
\[
 p=r_{x_1}+i r_{x_2},\qquad b=r_s,\qquad
 a=\frac p{1-ib},\qquad
 \ell=\frac{\varphi_z}{\varphi_w}=-\overline a .
\]
We identify complex numbers with vectors in $\mathbb R^2$,
write $Jp=ip$ and assume $|b|\le b_0<1$. The last condition
can always be achieved locally by the choice of axes.

\begin{lemma}\label{lhflux}
For a $C^1$ graph the vector field
\[
 \mathcal F(p,b)=\big((1+ib)a,\ b|a|^2\big)\in\mathbb R^3
\]
has nonnegative distributional divergence in $(x_1,x_2,s)$.
Moreover, for two sets of data,
\begin{equation}\label{lhmonotonic}
 (\mathcal F(p',b')-\mathcal F(p,b))\cdot(p'-p,b'-b)
      =(1-b'b)|a'-a|^2 .
\end{equation}
\end{lemma}

\begin{proof}
For a smooth graph put
$g=(1-b^2)/(1+b^2)$, $f=b/(1+b^2)$ and
$\mu=(1-b^2)/(1+b^2)^2$. Then
$\mathcal F=(gp+2fJp,f|p|^2)$, $f'=\mu$ and
$g'+2f=-2b\mu$. Thus, with $\nabla_z$ and $\Delta_z$ denoting
the real gradient and Laplacian in the $z$ plane,
\begin{align*}
 \operatorname{div}\mathcal F
 &=\mu\big((1+b^2)\Delta_z r-2b p\cdot\nabla_z b
        +2Jp\cdot\nabla_z b+|p|^2 r_{ss}\big)\\
 &=4\mu(1+b^2)\mathcal L_\varphi
                   \left(1,\frac{2r_z}{1+ib}\right)\ge0 .
\end{align*}
Here $\mathcal L$ uses the complex Hessian without a factor
of four. The sign of the third term follows from
$\varphi_{z\bar w}=i r_{zs}/2$.

For the passage to $C^1$, recall that $-\log\delta$ is
plurisubharmonic by the radius argument of
Section~\ref{te:section}. Convolve it with a nonnegative smooth
probability kernel of radius $\epsilon^2$ on the inner side,
where $\delta$ denotes the boundary distance. The level
$-\log\epsilon$ of the convolution is locally a smooth graph
and these graphs converge in $C^1$ on smaller neighbourhoods.
Indeed, each level point has
$|\delta-\epsilon|\le\epsilon^2$ by the Lipschitz bound on
distance. At almost every point of the convolution ball the
distance gradient equals the inward unit normal at a nearest
boundary point. Uniform continuity of the normal shows that
the gradient of the convolution, multiplied by $\epsilon$,
differs uniformly by $o(1)$ from the outward unit normal there.
The same reasoning gives a fixed sign of the transverse
derivative throughout $\epsilon/2<\delta<2\epsilon$.
Along each vertical segment in a smaller graph chart the
distance itself increases at a uniform positive rate near the
boundary, by the same normal bound, first on almost all
segments and then by continuity. The intermediate value theorem
and implicit differentiation give the asserted convergence.
The convolutions are plurisubharmonic, so the smooth inequality
passes to distributions. This proves the assertion also in local holomorphic
coordinates by using the transformed levels.

Finally $p=(1-ib)a$. Writing $\Delta$ for the difference between
the two data, the horizontal part of the left hand side of
\eqref{lhmonotonic} is $|\Delta a|^2-|\Delta(ba)|^2$.
Adding $\Delta(b|a|^2)\Delta b$ proves the identity.
\end{proof}

\begin{lemma}\label{lhenergy}
Let $R>0$ be small and $D=R^{1+\alpha}$.
On a fixed $z$ disc assume
\[
 \begin{gathered}
 |r|\le C_A D,\qquad |b|\le C_A R^\alpha,
 \qquad |p|\le C_A,\\
 |b(z,s)-b(z,s')|\le C_A|s-s'|^\alpha
 \qquad (|s|,|s'|\le AR)
 \end{gathered}
\]
for each fixed enlargement $A$ used below. On smaller $z$
discs and $|s|\le R$ one has, with $dV=dA_z\,ds$,
\begin{align}
  \int |a|^2\,dV&\le C R D^2,\qquad
  \int \operatorname{div}\mathcal F\le C R D ,
                                                        \label{lhmass}\\
  \int |a(z,s+h)-a(z,s)|^2\,dV
        &\le C R D |h|^{1+\alpha},\qquad |h|\le R .
                                                        \label{lhdiff}
\end{align}
The same estimates hold on any fixed enlargement in $s$, with
possibly different constants. No bound on mixed second
derivatives is used.
\end{lemma}

\begin{proof}
Let $\chi$ be a smooth cutoff in $z$ and let $\eta$ be a
nonnegative cutoff in $s$, equal to one for $|s|\le kR$ and
supported in $|s|<(k+1)R$, with $|\eta'|\le C/R$.
Use $\chi^2\eta(r+C_{k+1}D)\ge0$ against the measure
$\operatorname{div}\mathcal F$. This is allowed by $C^1$
approximation. Since $\mathcal F\cdot\nabla r=|a|^2$, the
horizontal term from differentiating $\chi$ costs at most
half the left hand side plus $C R D^2$. The vertical derivative
of the cutoff costs at most $C D R^{\alpha-1}$ times
$\int_{|s|<(k+1)R}\chi^2|a|^2\,dV$. Hence
\[
 E_k\le C R D^2+C R^{2\alpha} E_{k+1},
 \qquad E_k=\int_{|s|<kR}\chi^2 |a|^2\,dV .
\]
Iterate a fixed number $m>(1+\alpha)/\alpha$ of times, using
$E_{k+m}\le C R$. This proves the first assertion. Testing
the divergence against a cutoff and using this estimate gives
the mass bound $C(RD+R^\alpha D^2)\le C'RD$.

Write $\Delta_h$ for the forward difference in $s$, without
division by $h$, and take a smooth cutoff $\theta$ with
$|\nabla_z\theta|\le C$, $|\theta_s|\le C/R$ on a slightly
enlarged chart. Integration using \eqref{lhmonotonic} gives
\begin{align*}
 (1-b_0^2)\int\theta^2|\Delta_h a|^2\,dV
 &\le -\int \Delta_{-h}(\theta^2\Delta_h r)
                        \,d(\operatorname{div}\mathcal F)\\
 &\quad-2\int \theta\Delta_h r\,
                   \Delta_h\mathcal F\cdot\nabla\theta\,dV .
\end{align*}
The first integral in absolute value is at most
$C R D (|h|^{1+\alpha}+h^2R^{\alpha-1})\le C'RD|h|^{1+\alpha}$.
Indeed the second difference of $r$ in $s$ is bounded by
$C |h|^{1+\alpha}$ and $|\Delta_h r|\le C |h|R^\alpha$.
Put $A_0=|a(z,s)|+|a(z,s+h)|$. The horizontal and vertical
components of the flux satisfy
\[
 |\Delta_h\mathcal F_{\rm hor}|\le C(|\Delta_h a|+|h|^\alpha A_0),
 \qquad |\Delta_h\mathcal F_{\rm vert}|
     \le C(R^\alpha A_0 |\Delta_h a|+|h|^\alpha A_0^2).
\]
After absorbing half of the left hand side, the second integral
therefore costs at most
\[
 C R\big[h^2 R^{2\alpha}(1+R^{2\alpha-2}D^2)
      +|h|^{1+\alpha} R^\alpha(D+D^2/R)\big]
       \le C' R D |h|^{1+\alpha}.
\]
This proves \eqref{lhdiff}.
\end{proof}

\subsection*{A transverse extension}
Set $c_z(x)=r(z,-x)-ix$. For an even smooth probability density
$\psi$ supported in $(-1,1)$ put
\[
  \mathcal E q(x+iy)=\int q(x-yv)(\psi(v)+i\psi'(v))\,dv,
  \qquad w=\mathcal E c_z(x+iy).
\]
For fixed $z$ the latter change of coordinates is uniformly
bi-Lipschitz on smaller rectangles. In fact its differential
differs by $O(y^\alpha)$ from multiplication by $c'_z(x)$,
by subtraction of the affine Taylor polynomial. The interior
side corresponds to $y>0$ and depth is comparable to $y$.
The change including the variable $z$ is also bi-Lipschitz
since the $z$ derivatives are bounded. Define
\[
      \widehat\ell(z,w)=\mathcal E[\ell(z,-\cdot)](x+iy),
      \qquad E_1=\partial_{\bar w}\widehat\ell .
\]
The derivative is taken with $z$ fixed. The kernel for either
first derivative in $x,y$ annihilates constants, is supported
on $|s+x|\le y$ and is bounded by $C y^{-2}$. Consequently
\begin{equation}\label{lhpoint}
 |E_1(z,w)|^2
  \le \frac{C}{y^3}\int_{|h|\le y}
                  |\ell(z,-x+h)-\ell(z,-x)|^2\,dh .
\end{equation}
For fixed $z$ the extension reproduces affine holomorphic
functions of $w$, since $\mathcal E1=1$ and $\mathcal E c_z=w$.
Adding such boundary data does not change $E_1$.

\section{A velocity estimate on transverse layers}\label{lhvelocity}

A disc with large velocity projects, on a suitable scale, onto
a disc in the $z$ plane. The projection may have several sheets.
We show that their separation is bounded by the error in the graph
equation. The key observation is that one can apply Harnack's
inequality to the real part of a sum of squares.

For a single holomorphic function $H$ on $\D$ with
$|\re H|\le A+\kappa|H|$, $0\le\kappa\le\kappa_0<1/2$, we have
\[
 4A^2-\re(H^2)=4A^2+|H|^2-2(\re H)^2
                  \ge (1-4\kappa_0^2)|H|^2.
\]
Harnack's inequality for the left side and Cauchy's estimate give
\begin{equation}\label{lh:square}
 \sup_{|\zeta|\le r}|H(\zeta)|+|H'(0)|
        \le C_{r,\kappa_0}(A+|H(0)|),\qquad 0<r<1 .
\end{equation}

\begin{lemma}\label{lh:projection}
Consider a bounded holomorphic disc $f=(Z,W)$ in a smaller
$C^{1,\alpha}$ graph chart. Assume that on a fixed concentric
subdisc
\[
           |\re W-r(Z,\im W)|\le d_*,\qquad d_*\ge c t^M .
\]
Fix $\tau>0$ and an integer $n$ with $n\tau>M$, and put
\[
       A_t=\max_{1\le j\le n}|f_j|t^{j\tau},
       \qquad f(\zeta)=f(0)+\sum_{j\ge1} f_j\zeta^j.
\]
If $d_*/A_t\to0$ as $t\downarrow0$, then for all small $t$
there is a holomorphic graph $w=P_0(z)$ on
$|z-Z(0)|<c_0 A_t$ with
\begin{equation}\label{lhfastgraph}
 |P_0'|\le C,\qquad |\re P_0-r(z,\im P_0)|\le C d_* .
\end{equation}
For $|\zeta|\le2c_1t^\tau$, $Z(\zeta)$ belongs to the
concentric quarter disc and $|W(\zeta)-P_0(Z(\zeta))|\le Cd_*$.
The constants are uniform for families with the indicated
bounds and uniform decay of $d_*/A_t$.
\end{lemma}

\begin{proof}
Write $(z_0,w_0)=f(0)$ and $\lambda=t^\tau$. It suffices to
obtain the conclusions with fixed positive constants on a subsequence
of every sequence $t\downarrow0$. Indeed the estimate
$|Z(\lambda\zeta)-z_0|\le C A_t|\zeta|$ on $|\zeta|\le1/2$
follows from the series and the bound on the tail below. Thus one
can decrease $c_0$ arbitrarily provided $c_1$ is decreased accordingly.
A failure of uniformity would give a sequence failing for
$c_0\downarrow0$, $c_1=c_0^2$ and $C\uparrow\infty$.

Since $A_t=O(\lambda)$ and the Taylor tail after degree $n$ at
$\lambda\zeta$ is $o(d_*)$ on compact sets, a subsequence of
$(f(\lambda\zeta)-f(0))/A_t$ converges locally uniformly to a
nonconstant polynomial. Taylor's formula and $d_*/A_t\to0$ put the
limiting image in the real tangent plane at a limit of the centres,
translated to zero, hence in its complex tangent line. This line
projects injectively onto the first coordinate. Thus
\[
  Z_*(\zeta)=\frac{Z(\lambda\zeta)-z_0}{A_t}
                         \longrightarrow Z_\infty(\zeta)
\]
with $Z_\infty$ nonconstant and $Z_\infty(0)=0$.

Choose a circle centred at zero in the parameter disc such that the
only zero of $Z_\infty$ on or inside it is zero. For $|v|<r_*$,
$r_*>0$ fixed sufficiently small, $Z_*(\zeta)=v$ has $m$ solutions
inside the circle counted with multiplicity, where $m$ is the order
of that zero. Denote the corresponding values of $W(\lambda\zeta)$
by $W_j$ and set $P_0(z_0+A_t v)=m^{-1}\sum_j W_j$.
The sum and the sum of the squares are holomorphic in $v$, also at
critical values, by the residue formula with kernel
$Z_*'(\zeta)/(Z_*(\zeta)-v)$. Since $|P_0-w_0|\le C A_t$,
we have $|P_0'|\le C$ on the half disc.

Put $b_*=r_s(z_0,\im w_0)$,
$H_j=(1+i b_*)(W_j-P_0)$ and $S(v)=\max_j |H_j|$.
Subtract the graph equations for two lifts and average in the
second lift. All the points are within $C A_t$ of $(z_0,w_0)$,
so $|\re H_j|\le C(d_*+A_t^\alpha S(v))$.
As in \eqref{lh:square}, for $C_0$ large and $t$ small,
\[
 C_0d_*^2-\re\left(\frac1m\sum_j H_j^2\right)
 \ge \frac1m\sum_j|H_j|^2-C_1 A_t^{2\alpha} S(v)^2
 \ge \frac{S(v)^2}{2m}.
\]
Harnack's inequality gives $S(v)\le C(d_*+S(0))$ on
$|v|\le r_*/2$. A fixed parameter disc about zero inside our
circle projects into this half disc. On a smaller such disc the
derivative of
$(1+i b_*)(W(\lambda\zeta)-P_0(Z(\lambda\zeta)))$
is therefore bounded by $C(d_*+S(0))$. All the roots over zero
tend to zero, and the values there have mean zero. Hence
$S(0)\le o(1)(d_*+S(0))$, so $S(v)\le C d_*$ throughout the
half disc. Comparison with any lift gives \eqref{lhfastgraph}.
A sufficiently small fixed parameter disc projects into its
concentric quarter disc, proving the remaining assertion.
\end{proof}

Let $U\Subset\C^2$ be pseudoconvex with $C^{1,\alpha}$
boundary. Use a smaller graph chart, allowing a fixed
biholomorphic chart. Write
\[
 V(P)=\sup\{|f'(0)|: f\in\mathcal O(\mathbb D,U),\ f(0)=P\}.
\]
It is bounded by Cauchy's estimate and lower semicontinuous
by shrinking and translating discs. We measure $V$ in the
original domain and evaluate it at the point represented
by $(z,w)$ in the chart.

\begin{proposition}\label{lhglobal}
With $E_1$ as in Appendix~\ref{lhsection}, for each $\epsilon>0$
one has on the chart
\[
 \int_{t<y<2t}|E_1|^2 V^2\,dA_z\,dx\,dy
           \le C_\epsilon t^{1+\alpha-\epsilon}.
\]
If $r(z,0)=r_s(z,0)=0$ throughout the chart, then, for
$0<t\le R^{1+\alpha}$ and each fixed $A>0$,
\begin{equation}\label{lh:local}
 \int_{\substack{t<y<2t\\|x|\le AR}}
   |E_1|^2 V^2\,dA_z\,dx\,dy
           \le C_{A,\epsilon} R t^{1+\alpha-\epsilon}.
\end{equation}
\end{proposition}

\begin{proof}
A disc through a point of the layer has depth at most
$D=Ct(1+|\log t|)^N$ on the half disc for fixed $C,N$.
Indeed a positive function $B\asymp\delta_U^\eta$ with
$-B$ plurisubharmonic exists by
Harrington's theorem~\cite[Theorem~1.1]{Harrington}.
For a disc with centre at depth $d_0$, Cauchy's estimate
bounds $B\circ f$ below by $c d_0^\eta$ on a parameter
circle of radius $c'd_0$. Harmonic comparison with a logarithm
on the annulus up to radius one gives the lower bound
$c''d_0^\eta/(1+|\log d_0|)$ on the half disc. Apply this
also with the two parameters interchanged by a disc
automorphism to obtain the asserted upper bound.

Put $\rho=D^\beta$ and choose $0<\tau<\alpha/4$.
When $V<t^{1-\alpha/2}$ the bound $|E_1|\le C t^{\alpha-1}$
gives $|E_1|V\le C t^{\alpha/2}$, which suffices in both
estimates. Divide the remaining velocities into dyadic ranges
$B\le V<2B$. At each point $P=(z_0,w_0)$ of a range choose
a disc with speed at least $V(P)/2$. Its restriction to a
uniform smaller parameter disc stays in the chart by Cauchy's
estimate. In these coordinates its speed is at least $cB$ and
its graph error at most $D$, increasing the constant defining
$D$ if necessary. Taking $M=1$ and $n\tau>1$,
we have $A_t\ge c t^\tau B$ and $D/A_t\to0$ uniformly. Lemma~\ref{lh:projection} gives a graph
$P_0$ satisfying \eqref{lhfastgraph} and
$|P_0(z_0)-w_0|\le CD$.

Cover the first coordinate by squares of side $L=c't^\tau B$,
with $c'$ small enough that the graphs from points of each
square are defined on a disc containing a fixed large enlargement.
At the centre $z_*$ of the square group the graphs according
to the values of $\im P_0(z_*)$ in intervals of length $\rho$,
retaining one graph per group. There are at most $C/\rho$
groups per square.

In \eqref{lh:local} there are at most $C_A(1+R/\rho)$ groups.
Indeed $D\le C R$ and $|w_0|\le C_A R$, hence
$|P_0|\le C_A(R+L)$ on a fixed enlarged disc about $z_0$.
This suffices if $L\le R$. Otherwise $|r(z,s)|\le C|s|^{1+\alpha}$
gives $|\re P_0|\le C_A(D+L^\alpha|P_0|)$ there. Apply
\eqref{lh:square} after rescaling, with centre value $O_A(R)$,
to get $|P_0(z_*)|\le C_A R$.

Two graphs $P_1,P_2$ in a group differ by $O(\rho)$ throughout
the square. Indeed $H=P_1-P_2$ satisfies $|H(z_*)|\le C\rho$
by \eqref{lhfastgraph}. With $b_*=r_s(z_*,\im P_1(z_*))$
the graph equations and the slope bounds give
\[
 |\re((1+i b_*)H)|\le C\big(D+(\rho+L)^\alpha |H|\big)
\]
on an enlarged disc about $z_*$. Apply \eqref{lh:square} to
$(1+i b_*)H$, since $\rho+L\to0$ and $D\le\rho$.
Thus for all layer points assigned to a retained graph
$P_0$ we have $|x+\im P_0(z)|\le C\rho$, since the original
graph passes within $CD$ of the point and $w=c_z(x)+O(t)$.
All such points lie in a measurable enlarged region for the
retained graph. We can integrate on this region without a
measurable choice of the initial discs.

Use \eqref{mov:pull} for the holomorphic map
$\lambda\mapsto(z_*+C_0 L\lambda,P_0(z_*+C_0 L\lambda))$
on a disc covering the square with fixed margins. Here
$|Z'|^2dA_\lambda=dA_z$. Thus the integral of $|E_1|^2$
for each group is bounded by $C\rho D t^\alpha$.
There are $O(L^{-2})$ squares. Multiplying by $4B^2$
and summing over them and the groups costs at most
\[
 C t^{-2\tau} D t^\alpha
 \quad\text{or, in \eqref{lh:local},}\quad
 C_A t^{-2\tau} (R+\rho) D t^\alpha .
\]
In the latter case $\rho\le C R(1+|\log t|)^{N\beta}$.
There are $O(1+|\log t|)$ velocity ranges. Taking
$2\tau<\epsilon$ proves both estimates.
\end{proof}


\begin{thebibliography}{99}
\raggedright
\bibitem{BellCatlin}
S.~R.~Bell and D.~Catlin,
\href{https://doi.org/10.1215/S0012-7094-82-04924-9}{\emph{Boundary regularity of proper holomorphic mappings}},
Duke Math. J. \textbf{49} (1982), no.~2, 385--396.
\bibitem{BellLigocka}
S.~R.~Bell and E.~Ligocka,
\emph{A simplification and extension of Fefferman's theorem on biholomorphic mappings},
Invent. Math. \textbf{57} (1980), no.~3, 283--289.

\bibitem{Carleson} L.~Carleson, \emph{Interpolations by bounded
analytic functions and the corona problem}, Ann. of Math. (2)
\textbf{76} (1962), 547--559.
\bibitem{DF} K.~Diederich and J.~E.~Forn\ae ss,
\href{https://doi.org/10.1007/BF01425243}{\emph{Pseudoconvex domains: an example with nontrivial Nebenh\"ulle}},
Math. Ann. \textbf{225} (1977), 275--292.
\bibitem{Ed} A.~Edigarian, \emph{Boundary values of biholomorphisms
between smoothly bounded pseudoconvex domains},
Hexagon 2612.06131v1 (2026).
\bibitem{Proper} A.~Edigarian, \emph{Boundary extension of proper holomorphic mappings},
\href{https://hexagonmath.org/pdf/2612.11222v1}{Hexagon 2612.11222v1} (2026).
\bibitem{Fefferman}
C.~Fefferman,
\href{https://doi.org/10.1007/BF01406845}{\emph{The Bergman kernel and biholomorphic mappings of pseudoconvex domains}},
Invent. Math. \textbf{26} (1974), 1--65.
\bibitem{Fridman}
B.~L.~Fridman,
\href{https://doi.org/10.1090/S0002-9939-1983-0712627-8}{\emph{One example of the boundary behaviour of biholomorphic transformations}},
Proc. Amer. Math. Soc. \textbf{89} (1983), no.~2, 226--228.
\bibitem{Harrington} P.~S.~Harrington,
\href{https://doi.org/10.4310/MRL.2008.v15.n3.a8}{\emph{The order of plurisubharmonicity on pseudoconvex domains
with Lipschitz boundaries}}, Math. Res. Lett. \textbf{15}
(2008), 485--490.
\bibitem{Li} X.~Li, \emph{Smooth boundary extension of biholomorphisms
and continuous proper holomorphic maps},
Hexagon 2612.06479v1 (2026).
\bibitem{LP} N.~Lusin and J.~Priwaloff,
\emph{Sur l'unicit\'e et la multiplicit\'e des fonctions analytiques},
Ann. Sci. \'Ecole Norm. Sup. (3) \textbf{42} (1925), 143--191,
\href{https://www.numdam.org/item/ASENS_1925_3_42__143_0.pdf}{\S\S14--16}.
\bibitem{Sarkar} A.~D.~Sarkar, \emph{One-sided boundary extension of biholomorphisms},
\href{https://hexagonmath.org/2612.10997v1}{Hexagon 2612.10997v1} (2026).
\bibitem{ST} A.~Sasane and S.~Treil, \emph{Estimates in corona
theorems for some subalgebras of $H^\infty$},
\href{https://arxiv.org/abs/math/0702754}{arXiv:math/0702754},
Section~1.
\end{thebibliography}
\end{document}